\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{authblk}

\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\newcommand{\leanurl}{\url{https://github.com/rhaxod22/tetrahedron-minus-turan}}

\newcommand{\Km}{K_4^{-}}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cT}{\mathcal{T}}

\newcommand{\Hom}{\operatorname{Hom}^{+}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\dbr}[1]{[\![#1]\!]}
\newcommand{\tstar}{t^{*}}
\newcommand{\Hsix}{H_6}
\newcommand{\TK}{T_{\Km}}
\newcommand{\Tlink}{T_{\mathrm{link}}}
\newcommand{\Tlinkm}{T_{\mathrm{link}}^{-}}
\newcommand{\Tcol}{T_{6\mathrm{col}}}
\newcommand{\obj}{\mathrm{obj}}
\newcommand{\Ploc}{P_{\mathrm{loc}}}
\newcommand{\codeg}{\operatorname{codeg}}
\newcommand{\rin}{r_{\mathrm{in}}}
\newcommand{\rtp}{r_{\mathrm{tp}}}
\newcommand{\rtpalt}{r_{\mathrm{tp}}^{\mathrm{alt}}}
\newcommand{\Pch}{P_{\mathrm{ch}}}
\newcommand{\Mx}{\mathrm{Mx}}
\newcommand{\grem}{\gamma_{\mathrm{rem}}}
\newcommand{\Dfive}{D_5}
\newcommand{\LimN}{\lim_{n\to\infty}}
\newcommand{\Limsup}{\limsup_{n\to\infty}}

\newcommand{\Uh}{U_{\mathrm{I}}}
\newcommand{\Uhexact}{\frac{316984062124983531394259582367}{1109194275199700726309615304704}}
\newcommand{\Uone}{U_{\mathrm{II}}}
\newcommand{\Uoneexact}{\frac{415962523234506925073369349550721941}{1455817486199607203281370087424000000}}
\newcommand{\Uprem}{U}
\newcommand{\Upremexact}{\frac{285724363}{10^{9}}}
\newcommand{\RH}{R}
\newcommand{\RHexact}{\frac{19}{10^{5}}}
\newcommand{\bzero}{b_0}
\newcommand{\bzeroexact}{\frac{57}{10^{5}}}
\newcommand{\scap}{s_{\mathrm{cap}}}
\newcommand{\scapval}{0.17278}
\newcommand{\bgood}{b}
\newcommand{\bgoodexact}{\frac{3}{10^{4}}}
\newcommand{\blo}{\ell}
\newcommand{\bhi}{h}
\newcommand{\bloval}{0.16345}
\newcommand{\bhival}{0.16988}
\newcommand{\mzero}{m_0}
\newcommand{\mzeroexact}{\frac{19119}{31250000}}
\newcommand{\Vm}{V_{\mathrm{m}}}
\newcommand{\Vmval}{0.08904}
\newcommand{\cslope}{c}
\newcommand{\cslopeval}{0.1595941564}
\newcommand{\sixcval}{0.957565}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title{The Tur\'an density of $\Km$}
\author[1,2]{Gyeongwon~Jeong}
\author[1,2]{Seonghun~Park}
\author[1,2]{Hongseok~Yang}
\affil[1]{School of Computing, KAIST, Daejeon, Korea}
\affil[2]{School of Computational Sciences, Korea Institute for Advanced Study (KIAS), Seoul, Korea}
\affil[ ]{E-mail addresses: \texttt{jgyw0910@kaist.ac.kr},
\texttt{hun57@kaist.ac.kr},
\texttt{hongseokyang@kias.re.kr}}
\date{December 10, 2026}

\begin{document}

\maketitle

\begin{abstract}
We prove that the Tur\'an density of $K_4^-$, the $3$-uniform hypergraph with three edges on four
vertices, is $2/7$. This is the smallest $3$-uniform hypergraph whose Tur\'an density is
positive. The lower bound comes from an iterated blow-up construction of Frankl and F\"uredi; we
prove the matching upper bound. The proof uses flag algebras for two kinds of objects:
$K_4^-$-free hypergraphs and the link graphs of their vertices. A first flag-algebra computation with
hypergraphs gives an upper bound that is close to $2/7$ but not equal to it. With this bound, we
show that an extremal hypergraph has approximately the top-level structure of the iterated
blow-up construction. Given this structure, the other flag-algebra computations with link graphs 
give the exact value.  The proof relies on five certificates, each of which is verified in exact integer arithmetic.
The whole proof, including the checks of the certificates, is also formalized in the proof
assistant Lean~4.

\end{abstract}

\begin{center}
\fbox{\parbox{0.93\textwidth}{\small
\textbf{Status of this version.} This is a preliminary draft. Its text was written by large
language model assistants under the direction of the authors but has not yet been checked line by
line by them. The main result, \cref{thm:main}, is formally verified in Lean~4, and the formalization is
public at \leanurl. The certificate data in the formats described in the appendices and the
programs that check them are not public yet, because of the size of the data. They will be
released with a version of this paper, which will follow soon.
Until then the formalization is the verification that a reader can reproduce.}}
\end{center}

\section{Introduction}\label{sec:intro}

For an $r$-uniform hypergraph $F$, the \emph{Tur\'an number} $\ex(n,F)$ is the largest number of
edges of an $r$-uniform hypergraph on $n$ vertices that contains no copy of $F$. The ratio
$\ex(n,F)/\binom nr$ is nonincreasing in $n$ \cite{KatonaNemetzSimonovits1964}, and its limit
\[
  \pi(F)=\LimN\frac{\ex(n,F)}{\binom nr}
\]
is the \emph{Tur\'an density} of $F$. For graphs, the theorem of Erd\H{o}s and Stone
\cite{ErdosStone1946}, in the form given by Erd\H{o}s and Simonovits \cite{ErdosSimonovits1966},
determines the Tur\'an density of every graph $F$ with at least one edge: it is
$1-\frac1{\chi(F)-1}$, where $\chi(F)$ is the chromatic number of $F$. For $r\ge3$ no result of
this kind is known. Erd\H{o}s \cite{Erdos1964} proved that $\pi(F)=0$ if $F$ is $r$-partite, but
the Tur\'an density has been determined for few $r$-uniform hypergraphs that are not $r$-partite.
The best known open case is the tetrahedron $K_4^{(3)}$, the complete $3$-uniform hypergraph on
four vertices, for which Tur\'an \cite{Turan1941} conjectured that $\pi(K_4^{(3)})=\frac59$. We
refer to the surveys \cite{Sidorenko1995,Keevash2011} for the history of these problems.

A \emph{$3$-graph} is a $3$-uniform hypergraph, and $\Km$ is the $3$-graph with three edges on
four vertices. It is the smallest $3$-graph with a positive Tur\'an density; the only other one
on four vertices is the tetrahedron. A $3$-graph is
\emph{$\Km$-free} if no four of its vertices span three or more edges, and we write $\ex(n)$ for
$\ex(n,\Km)$. These numbers belong to a family of extremal problems studied by Brown, Erd\H{o}s
and S\'os \cite{BrownErdosSos1973}.

Erd\H{o}s and S\'os \cite{ErdosSos1982} considered it very probable that $\ex(n)$ is asymptotic
to $\frac14\binom n3$. Frankl and F\"uredi \cite{FranklFuredi1984} showed that it is larger, by
the following construction. Let $\Hsix$ be the $3$-graph on six
vertices with ten edges in which every pair of vertices lies in exactly two edges
(\cref{sec:h6}). Divide $n$ vertices into six cells of nearly equal size, take as edges all
triples that meet three cells in the pattern of an edge of $\Hsix$, and repeat the construction
inside every cell, then inside the cells of every cell, and so on. The $3$-graphs obtained in
this way are the \emph{iterated blow-ups} of $\Hsix$. They are $\Km$-free, and their edge density
tends to $\frac27$.
According to \cite{FranklFuredi1984}, this lower bound was also found by Giraud. Mubayi
\cite[Conjecture~2]{Mubayi2003} conjectured that the construction is extremal for infinitely many
$n$, and in particular that $\pi(\Km)=\frac27$.

From above, de Caen \cite{deCaen1983} proved that $\pi(\Km)\le\frac13$. This bound was improved
to $0.32975$ by Talbot \cite{Talbot2007} and to $0.32908$ by Markstr\"om
and Talbot \cite{MarkstromTalbot2010}. Much better bounds came with the flag algebra method of
Razborov \cite{Razborov2007}; see
\cite{Razborov2013} for a survey of its applications. The method gave the bounds $0.2978$ (Razborov
\cite{Razborov2010}; see \cite[Section~3.6]{Razborov2013}), $0.2871$ (Baber and Talbot
\cite{BaberTalbot2011}) and $0.286889$ (Falgas-Ravry and Vaughan
\cite{FalgasRavryVaughan2013}), and recently Lidick\'y and Volec \cite{LidickyVolec2026}
reported the numerical bound $0.2865$. These bounds are close to $\frac27=0.285714\ldots$, but
they do not reach it. Very recently, Balogh, Lidick\'y, Pfender and Volec \cite{BLPV} proved
that $\pi(\Km)=\frac27$.

In this paper we prove the same result. The two works are independent, and the two proofs are
compared in the section \hyperref[sec:concurrent]{``Concurrent work''} after
\cref{sec:contraction}.

\begin{theorem}\label{thm:main}
  $\pi(\Km)=\dfrac27$.
\end{theorem}

The lower bound is given by the construction of Frankl and F\"uredi (\cref{prop:lower}), and the
content of the theorem is the upper bound. The difficulty is that the construction is iterated.
For iterated constructions the bounds of the plain flag algebra method are typically not sharp
\cite{LidickyMattesPfender2024}, and its computations grow quickly in size when one tries to
improve the bounds. In several problems with iterated extremal constructions, flag algebra computations
were combined with stability arguments or other arguments on the structure of the extremal
objects: for induced $5$-cycles in graphs \cite{BaloghHuLidickyPfender2016}, for rainbow
triangles \cite{BaloghHuLidickyPfenderVolecYoung2017}, and for tight cycles minus an edge
\cite{LidickyMattesPfender2024,BodnarLeonLiuPikhurko2024}. In \cite{LidickyMattesPfender2024} the
flag algebra method is also used to study the links of single vertices.

Our proof has the same general form. What it shows is that a first computation only has to come
close to $\frac27$: with such a bound one can show that an extremal $3$-graph is close to one
level of the construction, and for a $3$-graph that is close to the construction the remaining
gap can be closed by flag algebra computations at single vertices. Let $G$ be a large
$\Km$-free $3$-graph with the largest possible number of edges. First, a flag algebra
computation, which uses that $G$ is extremal, gives an upper bound on $\pi(\Km)$ that exceeds
$\frac27$ by about $10^{-5}$. Second, with this bound and one more computation we find a
partition of the vertex set of $G$ into six cells on which $G$ is close to one level of the
construction: the cells have nearly equal size, and few edges neither follow the pattern of
$\Hsix$ nor lie inside a cell. Third, for such a partition we compute in flag algebras of links.
The \emph{link} of a vertex $v$ of $G$ is the graph of the pairs that form an edge of $G$
together with $v$; with the partition, its vertices carry one of six colors. These computations
use that the partition is close to the construction, and the unknown number $\pi(\Km)$ enters
them as a parameter: it bounds the edge density inside every cell. They show that
$\pi(\Km)-\frac27$ is at most a multiple of itself with a factor less than $1$
(\cref{thm:lower,thm:upper}), and hence $\pi(\Km)=\frac27$. So the first bound only has to be
close enough to $\frac27$, and the exact value comes from the last step.

The proof is computer-assisted. It uses five \emph{certificates} (\cref{tab:certs}): finite
lists of rational numbers with a property that can be checked by a finite computation. For each
of them, the property that the proof uses is checked in exact integer arithmetic. The appendices
describe the data and the checks. The data and the programs that check them are not public yet;
\cref{app:availability} says what is available at present.

\Cref{thm:main} is also proved in the proof assistant Lean~4 \cite{Lean4}, with the library
Mathlib \cite{mathlib}. The
formalization contains both bounds and the checks of the five certificates. It is available at
\leanurl; \cref{app:availability} gives its final theorem, the axioms that it uses and what is
trusted.

\section{Preliminaries}\label{sec:prelim}

\subsection{\texorpdfstring{$3$}{3}-graphs}\label{sec:graphs}

A \emph{$3$-graph} $G$ consists of a finite vertex set $V(G)$ and a set $E(G)$ of $3$-element
subsets of $V(G)$, its \emph{edges}. We write $xyz$ for the triple $\{x,y,z\}$, $e(G):=|E(G)|$, and
$G[W]$ for the $3$-graph induced on $W\subseteq V(G)$. For a vertex $v$, the \emph{degree}
$\deg_G(v)$ is the number of edges containing $v$, and the \emph{link} of $v$ is the graph $L_G(v)$
on $V(G)\setminus\{v\}$ whose edges are the pairs $ab$ with $vab\in E(G)$. For distinct vertices
$u,v$, the \emph{codegree} $\codeg_G(u,v)$ is the number of edges containing both. We drop the
subscript $G$ when the $3$-graph is clear.

The $3$-graph $\Km$ has four vertices and three edges. A $3$-graph is \emph{$\Km$-free} if every
set of four of its vertices spans at most two edges. Let $\ex(n)$ be the maximum number of edges of
a $\Km$-free $3$-graph on $n$ vertices, and for $n\ge3$ let
\[
  t_n:=\frac{\ex(n)}{\binom n3}.
\]
A $\Km$-free $3$-graph on $n$ vertices with $\ex(n)$ edges is called \emph{extremal}.

\begin{lemma}[Katona, Nemetz and Simonovits \cite{KatonaNemetzSimonovits1964}]\label{lem:kns}
  For every $n\ge4$ we have $t_n\le t_{n-1}$. Hence the limit
  \[
    \pi:=\LimN t_n
  \]
  exists, and $t_n\ge\pi$ for every $n\ge3$.
\end{lemma}

The proof is an average: deleting a vertex of an extremal $3$-graph on $n$ vertices leaves a
$\Km$-free $3$-graph on $n-1$ vertices, and every edge survives for $n-3$ of the $n$ choices of the
vertex, so $(n-3)\ex(n)\le n\ex(n-1)$, which is $t_n\le t_{n-1}$.

The number $\pi=\pi(\Km)$ is the \emph{Tur\'an density} of $\Km$. Throughout the paper we write
\[
  \tstar:=\pi-\frac27 .
\]
By \cref{lem:kns} the sequence $(t_m-\pi)_{m\ge3}$ is nonnegative, nonincreasing, and tends to $0$.

\begin{lemma}\label{lem:trianglefree}
  Let $G$ be a $\Km$-free $3$-graph.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item The link of every vertex is a triangle-free graph.
    \item If $xab$ and $xac$ are edges with $b\ne c$, then neither $xbc$ nor $abc$ is an edge.
  \end{enumerate}
\end{lemma}

\begin{proof}
  If $ab$, $bc$, $ca$ are edges of the link of $v$, then $\{v,a,b,c\}$ spans the three edges $vab$,
  $vbc$, $vca$. This proves (i). In (ii), a third edge on $\{x,a,b,c\}$ would give three edges on
  four vertices.
\end{proof}

\subsection{Flag algebras}\label{sec:flag}

We use the flag algebras of Razborov \cite{Razborov2007} and follow the notation of that paper. This
subsection fixes the notation and quotes the results that we use. The results of
\cite{Razborov2007} are quoted without proof. We prove only three statements that are not taken
from that paper: the uniqueness of expansions in the theories used here,
\cref{lem:read}\ref{it:read-row}, which states a hypothesis in the finite form in which it is
verified later, and \cref{lem:square}, a form of the inequality for squares in a finite model.

\subsubsection*{Theories, types and flags}
Let $T$ be a universal first-order theory with equality in a finite language without constants or
function symbols. In this paper the models of $T$ are always finite combinatorial structures:
$3$-graphs, $3$-graphs with colored vertices, or colored graphs with one additional ternary
relation. For a model $M$ and $W\subseteq V(M)$, $M[W]$ is the induced submodel. A \emph{type}
$\sigma$ of size $k$ is a model of $T$ with vertex set $[k]:=\{1,\dots,k\}$. The type of size $0$ is
denoted by $0$. A \emph{$\sigma$-flag} is a pair $F=(M,\theta)$, where $M$ is a model of $T$ and
$\theta\colon[k]\to V(M)$ is an injective map that is an isomorphism from $\sigma$ onto
$M[\theta([k])]$; such a map $\theta$ is called an \emph{embedding} of $\sigma$ in $M$. The vertices
$\theta(1),\dots,\theta(k)$ are the \emph{labeled} vertices of $F$, and $|F|:=|V(M)|$. Two
$\sigma$-flags are isomorphic if there is an isomorphism of the models that commutes with the two
embeddings. We write $\cF^\sigma_\ell[T]$ for the set of $\sigma$-flags with $\ell$ vertices up to
isomorphism and $\cF^\sigma[T]:=\bigcup_\ell\cF^\sigma_\ell[T]$. A $0$-flag is a model.

A type $\sigma$ is \emph{non-degenerate} if $\cF^\sigma_\ell[T]\ne\emptyset$ for every $\ell\ge k$
\cite[Definition~2]{Razborov2007}. The results quoted below are stated in \cite{Razborov2007} for
non-degenerate types. In every theory used in this paper all types are non-degenerate: adding to a
flag a new unlabeled vertex that lies in no pair and no triple of a relation, with an arbitrary
color where the vertices are colored, gives a flag again.

For $\sigma$-flags $F_1,\dots,F_t$ and $G$ with
$|F_1|+\dots+|F_t|-(t-1)k\le|G|$, the number $p(F_1,\dots,F_t;G)$ is the probability that
pairwise disjoint sets $W_1,\dots,W_t$ of unlabeled vertices of $G$, chosen uniformly at random with
$|W_i|=|F_i|-k$, induce together with the labeled vertices $\sigma$-flags isomorphic to
$F_1,\dots,F_t$, respectively. For $t=1$ this is the \emph{density} $p(F;G)$ of $F$ in $G$.

\subsubsection*{The algebra}
Let $\R\cF^\sigma[T]$ be the space of formal finite real combinations of $\sigma$-flags and let
$\mathcal K^\sigma$ be its subspace spanned by the elements
$F-\sum_{F'\in\cF^\sigma_\ell[T]}p(F;F')\,F'$ with $|F|\le\ell$. The \emph{flag algebra} is
\[
  \cA^\sigma[T]:=\R\cF^\sigma[T]/\mathcal K^\sigma,
\]
with the product defined on flags by
$F_1\cdot F_2:=\sum_{F\in\cF^\sigma_\ell[T]}p(F_1,F_2;F)\,F$ for any $\ell\ge|F_1|+|F_2|-k$. For a
non-degenerate type it is a commutative and associative algebra whose unit is the flag
$1_\sigma:=(\sigma,\mathrm{id})$ \cite[Lemma~2.4]{Razborov2007}. We do not distinguish in notation
between an element of $\R\cF^\sigma[T]$ and its class.

For $f=\sum_ia_iF_i\in\R\cF^\sigma[T]$ and a $\sigma$-flag $G$ with $|G|\ge|F_i|$ for all $i$ put
$p(f;G):=\sum_ia_i\,p(F_i;G)$. By the chain rule \cite[Lemma~2.2]{Razborov2007},
\begin{equation}\label{eq:chain}
  p(F;G)=\sum_{F'\in\cF^\sigma_\ell[T]}p(F;F')\,p(F';G)\qquad(|F|\le\ell\le|G|).
\end{equation}
So $p(\cdot\,;G)$ vanishes on a generator $F-\sum_{F'\in\cF^\sigma_\ell[T]}p(F;F')\,F'$ of
$\mathcal K^\sigma$ when $|G|\ge\ell$, and for every $f\in\mathcal K^\sigma$ we have $p(f;G)=0$ for
all sufficiently large $\sigma$-flags $G$.

By the definition of $\mathcal K^\sigma$, every $f\in\cA^\sigma[T]$ has a representative in
$\R\cF^\sigma_\ell[T]$ for every sufficiently large $\ell$. In the theories of this paper the
representative is unique, for the following reason. Call an unlabeled vertex of a flag \emph{free}
if it lies in no pair and no triple of a relation and, where the vertices are colored, has
color~$0$. Let $m(F)$ be the number of free vertices of $F$, and let $F^{+d}$ be obtained from $F$
by adding $d$ free vertices; it is a flag, as noted above. Let $F,F'\in\cF^\sigma_\ell[T]$ with
$p(F';F^{+d})>0$, so that $F'$ is induced in $F^{+d}$ by the labeled vertices and a set $S$ of
unlabeled vertices. If all unlabeled vertices of $F$ outside $S$ are free, then $F'$ arises from
$F$ by exchanging free vertices for free vertices, and $F'\cong F$. Otherwise $S$ misses $j\ge1$
unlabeled vertices of $F$, at most $j-1$ of them free, and contains $j$ of the added vertices, so
$m(F')\ge m(F)+1$. Now let
$f=\sum_{F\in\cF^\sigma_\ell[T]}a_FF$ be nonzero, and choose $F$ with $a_F\ne0$ and $m(F)$ maximal.
Then $p(f;F^{+d})=a_F\,p(F;F^{+d})\ne0$ for every $d$, and hence $f\notin\mathcal K^\sigma$.

We call the representative of $f$ in $\R\cF^\sigma_\ell[T]$ the \emph{expansion of $f$ on $\ell$
vertices} and say that $f$ \emph{lives on $\ell$ vertices}. By uniqueness, the expansion on
$\ell'\ge\ell$ vertices is obtained from the expansion on $\ell$ vertices by replacing every flag
$F$ by $\sum_{F'\in\cF^\sigma_{\ell'}[T]}p(F;F')\,F'$. By \eqref{eq:chain}, $p(\cdot\,;G)$ then
takes the same value on all expansions of $f$ on at most $|G|$ vertices; this value is $p(f;G)$,
for $f\in\cA^\sigma[T]$ living on at most $|G|$ vertices. An element is \emph{nonnegative on flags} if one of its expansions has nonnegative
coefficients; then all its larger expansions have nonnegative coefficients.

\subsubsection*{Averaging}
For a $\sigma$-flag $F=(M,\theta)$ let $q_\sigma(F)$ be the probability that a uniformly random
injective map $\theta'\colon[k]\to V(M)$ is an embedding of $\sigma$ with $(M,\theta')$ isomorphic to
$F$. The \emph{averaging operator} is the linear map
\[
  \dbr{\cdot}_\sigma\colon\cA^\sigma[T]\to\cA^0[T],\qquad \dbr{F}_\sigma:=q_\sigma(F)\,M,
\]
which is well defined by \cite[Theorem~2.5(a)]{Razborov2007}. It is not multiplicative.

\begin{lemma}\label{lem:finite}
  Let $\sigma$ be a type of size $k$.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:avg} For every $f\in\cA^\sigma[T]$ living on $\ell$ vertices and every model $G$
      of $T$ with $n\ge\ell$ vertices,
      \[
        p(\dbr{f}_\sigma;G)=\E_\theta\bigl[p(f;(G,\theta))\bigr],
      \]
      where $\theta\colon[k]\to V(G)$ is a uniformly random injective map and $p(f;(G,\theta)):=0$
      if $\theta$ is not an embedding of $\sigma$.
    \item\label{it:prod} For $f_1,f_2\in\cA^\sigma[T]$ there is a constant $C=C(f_1,f_2)$ such that
      for every sufficiently large $\sigma$-flag $G$, with $n$ vertices,
      \[
        \bigl|p(f_1;G)\,p(f_2;G)-p(f_1f_2;G)\bigr|\le\frac Cn .
      \]
  \end{enumerate}
\end{lemma}

Both statements are in \cite{Razborov2007}, and both are linear in each argument, so that it
suffices to name the source for flags. Statement \ref{it:avg} for a flag $f$ is identity~(6) of
\cite{Razborov2007}, in the proof of Theorem~2.5 there, for the type $\sigma$ and the type $0$: the
sum in that identity is over the $\sigma$-flags $(G,\theta)$, and the coefficient of such a flag is
the probability that a uniformly random $\theta$ produces it. Statement \ref{it:prod} for two flags
$F_1,F_2$ is \cite[Lemma~2.3]{Razborov2007}, because $p(F_1\cdot F_2;G)=p(F_1,F_2;G)$ by the
definition of the product and \cite[Lemma~2.2]{Razborov2007}.

\subsubsection*{Limits}
Let $\Hom(\cA^\sigma[T],\R)$ be the set of algebra homomorphisms
$\phi\colon\cA^\sigma[T]\to\R$ with $\phi(F)\ge0$ for every $\sigma$-flag $F$. A sequence $(G_n)$
of models of $T$ with $|V(G_n)|\to\infty$ is \emph{convergent} if
$\LimN p(F;G_n)$ exists for every $F\in\cF^0[T]$.

\begin{lemma}[{\cite[Theorems~3.2 and~3.3(a)]{Razborov2007}}]\label{lem:limits}
  \leavevmode
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item Every sequence $(G_n)$ of models of $T$ with $|V(G_n)|\to\infty$ has a convergent
      subsequence.
    \item If $(G_n)$ is convergent, then $\phi(F):=\LimN p(F;G_n)$ extends linearly to an
      element $\phi\in\Hom(\cA^0[T],\R)$, the \emph{limit} of $(G_n)$. For every
      $f\in\cA^0[T]$ we have $\phi(f)=\LimN p(f;G_n)$.
  \end{enumerate}
\end{lemma}

In \cite{Razborov2007} the numbers of vertices of the members of a sequence increase strictly. A
sequence with $|V(G_n)|\to\infty$ has a subsequence with this property, and if the sequence is
convergent, the subsequence has the same limits; so the two statements apply as they are written
here.

The next lemma is the way in which all inequalities of this paper are read at a limit.

\begin{lemma}[reading inequalities at a limit]\label{lem:read}
  Let $(G_n)$ be a convergent sequence of models of $T$ with limit $\phi$, and let $\sigma$ be a
  type.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:read-row} Let $h\in\cA^\sigma[T]$ and let $\varepsilon_n\ge0$ with
      $\varepsilon_n\to0$ be such that
      $p(h;(G_n,\theta))\ge-\varepsilon_n$ for every embedding $\theta$ of $\sigma$ in $G_n$ and
      every sufficiently large $n$. Then $\phi(\dbr{f\,h}_\sigma)\ge0$ for every
      $f\in\cA^\sigma[T]$ that is nonnegative on flags. If moreover
      $|p(h;(G_n,\theta))|\le\varepsilon_n$ for all these $\theta$ and $n$, then
      $\phi(\dbr{f\,h}_\sigma)=0$ for every $f\in\cA^\sigma[T]$.
    \item\label{it:read-psd} Let $x=(x_1,\dots,x_m)$ be a vector of elements of $\cA^\sigma[T]$ and
      let $Q$ be a real positive semidefinite $m\times m$ matrix. Then
      $\phi(\dbr{x^{\mathsf T}Qx}_\sigma)\ge0$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \ref{it:read-row} Fix an expansion of $f$ with nonnegative coefficients; then
  $0\le p(f;(G_n,\theta))\le C_f$ for a constant $C_f$. Let $m_n:=|V(G_n)|$. By
  \cref{lem:finite}\ref{it:prod},
  \[
    p(f\,h;(G_n,\theta))\ge p(f;(G_n,\theta))\,p(h;(G_n,\theta))-\frac C{m_n}
    \ge-C_f\,\varepsilon_n-\frac C{m_n}
  \]
  for every embedding $\theta$. Averaging over $\theta$ with
  \cref{lem:finite}\ref{it:avg} gives $p(\dbr{f\,h}_\sigma;G_n)\ge-C_f\varepsilon_n-C/m_n$, and the
  left side tends to $\phi(\dbr{f\,h}_\sigma)$. In the second case every $f$ is a difference of two
  elements that are nonnegative on flags, and the first case applies to $h$ and to $-h$.

  \ref{it:read-psd} This is a case of \cite[Theorem~3.1(a)]{Razborov2007}, by which
  $\phi(\dbr g_\sigma)\ge0$ for every $g\in\cA^\sigma[T]$ on which all elements of
  $\Hom(\cA^\sigma[T],\R)$ are nonnegative. Indeed, $Q=\sum_iw_iw_i^{\mathsf T}$ for finitely many
  real vectors $w_i$, so $x^{\mathsf T}Qx=\sum_i(w_i^{\mathsf T}x)^2$ is a sum of squares in
  $\cA^\sigma[T]$, and a homomorphism is nonnegative on squares.
\end{proof}

Two later arguments estimate a square in a finite model and not at a limit
(\cref{lem:Lambda}\ref{it:Lam-psd} and \cref{lem:weighted}). They use the following consequence of
\cref{lem:finite}.

\begin{lemma}[squares in a finite model]\label{lem:square}
  Let $\sigma$ be a type, let $x=(x_1,\dots,x_m)$ be a vector of elements of $\cA^\sigma[T]$ and let
  $Q$ be a real positive semidefinite $m\times m$ matrix. Then there is a constant $C$ such that
  \[
    p\bigl(\dbr{x^{\mathsf T}Qx}_\sigma;G\bigr)\ge-\frac Cn
  \]
  for every sufficiently large model $G$ of $T$, with $n$ vertices.
\end{lemma}

\begin{proof}
  Let $\theta$ be an embedding of $\sigma$ in $G$ and put $y_i:=p(x_i;(G,\theta))$. By
  \cref{lem:finite}\ref{it:prod}, applied to each pair $x_i,x_j$,
  \[
    p\bigl(x^{\mathsf T}Qx;(G,\theta)\bigr)=\sum_{i,j}Q_{ij}\,p\bigl(x_ix_j;(G,\theta)\bigr)
    \ge\sum_{i,j}Q_{ij}\,y_iy_j-\frac Cn\ge-\frac Cn
  \]
  with $C:=\sum_{i,j}|Q_{ij}|\,C(x_i,x_j)$; the last step holds because $Q$ is positive
  semidefinite. By \cref{lem:finite}\ref{it:avg}, $p(\dbr{x^{\mathsf T}Qx}_\sigma;G)$ is a mean of
  these numbers and of zeros.
\end{proof}

\subsubsection*{Interpretations}
We use two simple cases of the interpretations of \cite[Section~2.3]{Razborov2007}. Let $T_1$ and
$T_2$ be theories as above and let $\sigma$ be a type of $T_2$ of size $k$. Suppose that to every
relation symbol of $T_1$ a quantifier-free formula is assigned, in the language of $T_2$ with $k$
additional constants, such that for every $\sigma$-flag $(M,\theta)$ of $T_2$ these formulas, with
the constants read as $\theta(1),\dots,\theta(k)$, define a model of $T_1$ on $V(M)$. This is an
open interpretation of $T_1$ in the theory of the $\sigma$-flags of $T_2$ in the sense of
\cite[Definitions~3 and~4]{Razborov2007}, in which the formula $U$ of these definitions is
identically true and the type on the side of $T_1$ is $0$. In Definition~4 of
\cite{Razborov2007} the labeled vertices that are not in the image of the interpretation are
removed from the interpreted model; with the type $0$ on the side of $T_1$ these are all labeled
vertices. Accordingly we write $I(M,\theta)$ for the model of $T_1$ that the formulas define on
$V(M)$, restricted to the unlabeled vertices $V(M)\setminus\theta([k])$; it is the model
$I'(F)$ of that definition for $F=(M,\theta)$.

\begin{lemma}[{\cite[Theorem~2.6]{Razborov2007}}]\label{lem:interp}
  In this situation, for $F\in\cF^0_\ell[T_1]$ let $\pi^I(F)$ be the sum of all
  $F'\in\cF^\sigma_{\ell+k}[T_2]$ with $I(F')\cong F$. Then $\pi^I$ extends to an algebra homomorphism
  $\pi^I\colon\cA^0[T_1]\to\cA^\sigma[T_2]$, and for every $f\in\cA^0[T_1]$ and every sufficiently large
  $\sigma$-flag $(M,\theta)$ of $T_2$,
  \[
    p\bigl(f;I(M,\theta)\bigr)=p\bigl(\pi^I(f);(M,\theta)\bigr).
  \]
\end{lemma}

The homomorphism is the map $\pi^{(U,I)}$ of \cite[Theorem~2.6]{Razborov2007}, which sends a
model $F$ of $T_1$ with $\ell$ vertices to the sum of the $\sigma$-flags $F'$ with $\ell+k$ vertices
and $I'(F')\cong F$. Since $U$ is identically true, the element $u$ of that theorem is the sum of
all $\sigma$-flags with $k+1$ vertices, which is $1_\sigma$, and no localization occurs. The
identity for densities holds because the formulas are quantifier-free: for a set $W$ of unlabeled
vertices of $M$, the model that $I(M,\theta)$ induces on $W$ is $I$ of the $\sigma$-flag that
$(M,\theta)$ induces on $\theta([k])\cup W$. So for a model $F$ of $T_1$ with $\ell$ vertices both
sides are the probability that a uniformly random set $W$ of $\ell$ unlabeled vertices gives a
model isomorphic to $F$, and the general case follows by linearity.

\subsection{The \texorpdfstring{$3$}{3}-graph \texorpdfstring{$\Hsix$}{H6} and its iterated blow-up}
\label{sec:h6}

Let $\Z_5:=\{1,2,3,4,5\}$ with addition modulo $5$. The $3$-graph $\Hsix$ has the vertex set
$\{0\}\cup\Z_5$ and the ten edges
\begin{equation}\label{eq:h6}
  \{0,j,j+1\}\quad\text{and}\quad\{j,j+1,j+3\}\qquad(j\in\Z_5).
\end{equation}
We think of $1,2,3,4,5$ as the corners of a pentagon in this cyclic order, with $0$ at its center
(\cref{fig:h6}). Five edges consist of $0$ and a side of the pentagon, and five edges consist of a
side of the pentagon and the corner opposite to it. We call $j,j'\in\Z_5$ \emph{adjacent} if
$j'=j\pm1$.

\begin{figure}[t]
  \centering
  \begin{tikzpicture}[hv/.style={circle,draw,fill=white,inner sep=0pt,minimum size=4.4mm,font=\scriptsize}]
    \foreach \x/\a/\b/\c/\lab in {0/0/1/2/{$\{0,1,2\}$}, 4.2/1/2/4/{$\{1,2,4\}$}} {
      \begin{scope}[shift={(\x,0)}]
        \coordinate (q0) at (0,0);
        \coordinate (q1) at (90:1.15);
        \coordinate (q2) at (18:1.15);
        \coordinate (q3) at (-54:1.15);
        \coordinate (q4) at (-126:1.15);
        \coordinate (q5) at (162:1.15);
        \draw[gray!60,densely dashed] (q1)--(q2)--(q3)--(q4)--(q5)--cycle;
        \filldraw[fill=gray!30,draw=black,thick] (q\a)--(q\b)--(q\c)--cycle;
        \foreach \k in {0,...,5} {\node[hv] at (q\k) {\k};}
        \node[font=\small] at (0,-1.65) {\lab};
      \end{scope}}
  \end{tikzpicture}
  \caption{The two kinds of edges of $\Hsix$: the center with a side of the pentagon, and a side
    with the opposite corner. The other eight edges are the rotations of these two.}
  \label{fig:h6}
\end{figure}

\begin{proposition}\label{prop:h6}
  The $3$-graph $\Hsix$ has the following properties.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:h6-pairs} Every pair of vertices lies in exactly two edges, and every vertex lies
      in exactly five edges. The two edges through $\{0,j\}$ are $\{0,j,j\pm1\}$, the two edges
      through $\{j,j+1\}$ are $\{0,j,j+1\}$ and $\{j,j+1,j+3\}$, and the two edges through
      $\{j,j+2\}$ are $\{j,j+2,j+3\}$ and $\{j,j+2,j-1\}$.
    \item\label{it:h6-four} Every set of four vertices spans exactly two edges. In particular
      $\Hsix$ is $\Km$-free.
    \item\label{it:h6-link} The link of every vertex is a cycle of length five on the other five
      vertices. The link of $0$ is the pentagon $1,2,3,4,5$.
    \item\label{it:h6-aut} The automorphism group $\Aut(\Hsix)$ has order $60$ and is transitive on
      the vertices and on the edges. The stabilizer of the vertex $0$ has order $10$ and acts on
      $\Z_5$ as the dihedral group $\Dfive$ of the pentagon, generated by $j\mapsto j+1$ and
      $j\mapsto-j$.
    \item\label{it:h6-compl} The complement of an edge is not an edge.
  \end{enumerate}
\end{proposition}

\begin{proof}
  \ref{it:h6-pairs} The listed triples are edges by \eqref{eq:h6}: for the last claim take the edges
  $\{i,i+1,i+3\}$ with $i=j+2$ and with $i=j-1$. Counting incidences, the ten edges contain $30$ pairs
  with multiplicity, there are $15$ pairs, and each lies in at least two edges; so each lies in
  exactly two. A vertex lies in five pairs with each other vertex counted twice, so in
  $5\cdot2/2=5$ edges.

  \ref{it:h6-four} A set $S$ of four vertices contains six pairs, and by \ref{it:h6-pairs} these lie in
  $12$ incidences with edges. An edge inside $S$ accounts for three of them, and an edge with exactly
  two vertices in $S$ for one. If $S$ contains $s$ edges, the number of edges meeting $S$ in exactly
  two vertices is $12-3s$. The complement of $S$ is a pair, which lies in two edges; these meet $S$ in
  one vertex. No edge is disjoint from $S$. Hence $s+(12-3s)+2=10$, that is, $s=2$.

  \ref{it:h6-link} The link of $0$ has the edges $\{j,j+1\}$, and \ref{it:h6-aut} below gives the claim for
  the other vertices.

  \ref{it:h6-aut} The maps $j\mapsto j+1$ and $j\mapsto-j$ of $\Z_5$, extended by $0\mapsto0$, preserve
  \eqref{eq:h6}, so the stabilizer of $0$ contains $\Dfive$. Conversely an automorphism fixing $0$
  preserves the link of $0$, which is the pentagon, so it acts on $\Z_5$ as an element of the
  automorphism group $\Dfive$ of the pentagon. Thus the stabilizer of $0$ is $\Dfive$, of order $10$.
  The permutation that exchanges $0$ with $1$ and $3$ with $4$ and fixes $2$ and $5$ maps the ten
  triples of \eqref{eq:h6} to
  \[
    \{0,1,2\},\{1,2,4\},\{1,3,4\},\{1,3,5\},\{0,1,5\},\quad
    \{0,2,3\},\{2,4,5\},\{0,3,4\},\{2,3,5\},\{0,4,5\},
  \]
  which are again the ten edges. So the orbit of $0$ contains $1$ and hence, by the rotations, all six
  vertices. The group has order $6\cdot10=60$. The rotations map $\{0,1,2\}$ to all edges through
  $0$, and by vertex transitivity every edge is the image of an edge through $0$; so the group is
  transitive on edges.

  \ref{it:h6-compl} The complement of $\{0,j,j+1\}$ is $\{j+2,j+3,j+4\}$, three consecutive corners,
  which is not of the form $\{i,i+1,i+3\}$. So no edge through $0$ has an edge as its complement, and
  the complement of an edge avoiding $0$ contains $0$.
\end{proof}

\begin{definition}[template]\label{def:template}
  Let $V$ be a finite set. A \emph{partition} of $V$ in this paper is always a sequence
  $P=(X_0,X_1,\dots,X_5)$ of six pairwise disjoint sets with union $V$, indexed by the vertices of
  $\Hsix$; the sets $X_c$ are its \emph{cells}, and cells may be empty. A triple of vertices is a
  \emph{template triple} of $P$ if its three vertices lie in three different cells $X_i,X_j,X_k$
  with $ijk\in E(\Hsix)$. The set of template triples is $\cT(P)$. A $3$-graph $G$ on $V$ is a
  \emph{blow-up of $\Hsix$ on $P$} if the edges of $G$ that are not contained in a cell are exactly
  the template triples of $P$.
\end{definition}

\begin{lemma}\label{lem:blowup-free}
  Let $G$ be a blow-up of $\Hsix$ on a partition $P=(X_0,\dots,X_5)$ of $V(G)$. If $G[X_c]$ is
  $\Km$-free for every $c$, then $G$ is $\Km$-free.
\end{lemma}

\begin{proof}
  Let $S$ be a set of four vertices. We count the edges inside $S$ according to how $S$ meets the
  cells.
  If the four vertices lie in four different cells, the edges in $S$ correspond to the edges of
  $\Hsix$ on these four cells, and there are exactly two by \cref{prop:h6}\ref{it:h6-four}.
  If two vertices $a,a'$ lie in one cell and $b,c$ lie in two other cells, then no triple containing
  $a$ and $a'$ is an edge, and $abc$ and $a'bc$ are both template triples or both not; so $S$ spans
  $0$ or $2$ edges.
  If $S$ has two vertices in each of two cells, every triple in $S$ has two vertices in one cell and
  one in another, so $S$ spans no edge.
  If three vertices lie in one cell and the fourth in another, only the triple inside the cell can
  be an edge.
  If $S$ lies in one cell $X_c$, it spans at most two edges because $G[X_c]$ is $\Km$-free.
\end{proof}

\begin{definition}[iterated blow-up]\label{def:iterated}
  The \emph{iterated blow-up} $B(n)$ of $\Hsix$ on $n$ vertices is defined recursively. For
  $n\le2$ it has no edges. For $n\ge3$, partition the vertex set into six cells with sizes
  $\lfloor n/6\rfloor$ or $\lceil n/6\rceil$, let $B(n)$ be a blow-up of $\Hsix$ on this partition,
  and let each cell $X_c$ induce a copy of $B(|X_c|)$.
\end{definition}

The construction is due to Frankl and F\"uredi \cite[Section~2]{FranklFuredi1984}, who showed that
it gives the lower bound of the next proposition. Their $3$-graph $S(6)$ on the vertices
$1,\dots,6$ is $\Hsix$: the map $6\mapsto0$, $3\mapsto1$, $4\mapsto2$, $1\mapsto3$, $5\mapsto4$,
$2\mapsto5$ sends its ten edges to the triples of \eqref{eq:h6}. The $3$-graph $B(n)$ depends on
which cells receive the larger size, which is immaterial here.

\begin{proposition}[Frankl and F\"uredi {\cite[Section~2 and Theorem~3]{FranklFuredi1984}}]\label{prop:lower}
  The $3$-graphs $B(n)$ are $\Km$-free and
  \[
    \LimN\frac{e(B(n))}{\binom n3}=\frac27 .
  \]
  Consequently $\pi\ge\frac27$, that is, $\tstar\ge0$.
\end{proposition}

Both statements can also be seen directly for the $3$-graphs $B(n)$ of \cref{def:iterated}. That
$B(n)$ is $\Km$-free follows from \cref{lem:blowup-free} by induction on $n$. For the limit, the
definition gives
\[
  e(B(n))=\sum_{ijk\in E(\Hsix)}|X_i||X_j||X_k|+\sum_{c=0}^5e\bigl(B(|X_c|)\bigr),
\]
where $\Hsix$ has ten edges and $|X_c|=n/6+O(1)$. By induction on $n$ this yields
$|e(B(n))-n^3/21|\le Kn^2$ for a suitable constant $K$, because
$\frac{10}{6^3}+\frac{6}{21\cdot6^3}=\frac1{21}$. Hence $e(B(n))/\binom n3\to\frac6{21}=\frac27$.

\section{Limits of extremal sequences}\label{sec:limits}

This section collects what the proofs use about extremal $3$-graphs before any partition appears:
two finite properties, on the edges inside a set of vertices (\cref{lem:heredity}) and on the
degrees (\cref{lem:degree}), and the conditions that these properties impose on the limit of a
sequence of extremal $3$-graphs (\cref{prop:extremal-limit}). The two finite properties are used
directly in many later proofs. The conditions at a limit are the rows of the certificates in the flag
algebra of $\Km$-free $3$-graphs: the two starting certificates of \cref{sec:start} and the
$\Hsix$ certificate of \cref{sec:good}.

\subsection{Extremal sequences}\label{sec:extremal}

\begin{definition}\label{def:extremal-seq}
  An \emph{extremal sequence} is a sequence $(G_n)_{n\in N}$, where $N$ is an infinite set of
  positive integers and $G_n$ is an extremal $\Km$-free $3$-graph on $n$ vertices. Limits and
  asymptotic notation along an extremal sequence refer to $n\to\infty$ with $n\in N$.
\end{definition}

We write $\TK$ for the theory of $\Km$-free $3$-graphs, and $\cA^\sigma$, $\cF^\sigma_\ell$ for
$\cA^\sigma[\TK]$, $\cF^\sigma_\ell[\TK]$. By \cref{lem:limits} every extremal sequence has a
convergent subsequence. Two finite properties of extremal $3$-graphs are behind everything that
follows.

\begin{lemma}[heredity]\label{lem:heredity}
  For $n\ge3$ let $\varepsilon(n):=\max_{3\le m\le n}\,(t_m-\pi)\binom m3$. Then
  $\varepsilon(n)=o(n^3)$, and every $\Km$-free $3$-graph $H$ with $m\le n$ vertices satisfies
  \[
    e(H)\le\pi\binom m3+\varepsilon(n).
  \]
  In particular this holds for $H=G[W]$ whenever $G$ is a $\Km$-free $3$-graph on $n$ vertices and
  $W\subseteq V(G)$.
\end{lemma}

\begin{proof}
  If $m\le2$, then $e(H)=0$. Otherwise $e(H)\le t_m\binom m3=\pi\binom m3+(t_m-\pi)\binom m3$,
  which is the inequality. To bound $\varepsilon(n)$, fix an integer $M\ge3$. The terms with
  $m\le M$ are at most $\binom M3$, and the terms with $M<m\le n$ are at most
  $(t_{M+1}-\pi)\binom n3$ because $(t_m)$ is nonincreasing. Hence
  $\Limsup\varepsilon(n)/n^3\le(t_{M+1}-\pi)/6$ for every $M$, and $t_{M+1}\to\pi$ as $M\to\infty$.
\end{proof}

\begin{lemma}[degree window]\label{lem:degree}
  Let $G$ be an extremal $3$-graph on $n\ge4$ vertices. Then for all distinct vertices $u,v$,
  \[
    \deg(v)-\deg(u)\le\codeg(u,v)\le n-2 ,
  \]
  and the \emph{link density} $d(v):=\deg(v)/\binom{n-1}2$ of every vertex $v$ satisfies
  \[
    |d(v)-t_n|\le\frac2{n-1},\qquad\text{so that}\qquad
    \frac27-\frac2{n-1}\le d(v)\le t_n+\frac2{n-1}.
  \]
\end{lemma}

\begin{proof}
  Delete $u$ from $G$ and add a new vertex $v'$ whose link is the link of $v$ in $G-u$; call the
  result $G'$. No edge of $G'$ contains both $v$ and $v'$. We claim that $G'$ is $\Km$-free. A set
  $S$ of four vertices of $G'$ that avoids $v'$ is a set of four vertices of $G$. If $S$ contains
  $v'$ and not $v$, replacing $v'$ by $v$ gives a set of four vertices of $G$ spanning the same
  number of edges. If $S=\{v,v',a,b\}$, only $vab$ and $v'ab$ can be edges. In each case $S$ spans at
  most two edges. Since $G$ is extremal,
  \[
    e(G)\ge e(G')=e(G)-\deg(u)+\bigl(\deg(v)-\codeg(u,v)\bigr),
  \]
  which is the first inequality; the second is clear.

  Sum $\deg(v)-\deg(u)\le n-2$ over the $n-1$ vertices $u\ne v$. Since
  $\sum_{u\ne v}\deg(u)=3e(G)-\deg(v)$, this gives $n\deg(v)-3e(G)\le(n-1)(n-2)$, hence
  $\deg(v)-3e(G)/n\le n-2$. Exchanging the roles of $u$ and $v$ gives
  $3e(G)/n-\deg(v)\le n-2$ in the same way. Now divide by $\binom{n-1}2$ and use
  $3e(G)/\bigl(n\binom{n-1}2\bigr)=e(G)/\binom n3=t_n$ and $(n-2)/\binom{n-1}2=2/(n-1)$. The last two
  bounds follow from $\frac27\le\pi\le t_n$ (\cref{prop:lower,lem:kns}).
\end{proof}

\subsection{The conditions at an extremal limit}\label{sec:conditions}

Let $\rho\in\cF^0_3$ be the $3$-graph with three vertices and one edge, so that
$p(\rho;G)=e(G)/\binom n3$ for a $3$-graph $G$ on $n$ vertices. Let $\sigma$ be a type of size
$k\ge1$ and $i\in[k]$. We write
\[
  \delta_i\in\cA^\sigma
\]
for the sum of all $\sigma$-flags with $k+2$ vertices in which the labeled vertex $i$ and the two
unlabeled vertices form an edge. For the type $1$ of size one we write $\delta:=\delta_1$; it is
the edge with one labeled vertex. Next, let $\tau$ be a type of size $k$ and let
$F\in\cF^\tau_{k+1}$. In a $\tau$-flag $(G,\theta)$ we say that an unlabeled vertex $x$ \emph{has
pattern $F$} if $(G[\theta([k])\cup\{x\}],\theta)\cong F$. The product $F^3=F\cdot F\cdot F$ is the
sum of all $\tau$-flags with $k+3$ vertices whose three unlabeled vertices have pattern $F$. We
write
\[
  E_F\in\cA^\tau
\]
for the sum of those among them in which the three unlabeled vertices form an edge.

\begin{proposition}[conditions at an extremal limit]\label{prop:extremal-limit}
  Let $\phi\in\Hom(\cA^0,\R)$ be the limit of a convergent extremal sequence, and let $\pi'\ge\pi$ be a
  real number. Then the following hold.
  \begin{enumerate}[label=\textup{(E\arabic*)}]
    \item\label{it:E-edge} \emph{Edge density.} $\phi(\rho)=\pi$.
    \item\label{it:E-degree} \emph{Degrees.} For every type $\sigma$ of size $k\ge1$, every $i\in[k]$
      and every $f\in\cA^\sigma$ that is nonnegative on flags,
      \[
        \phi\bigl(\dbr{f\,(\delta_i-\tfrac27)}_\sigma\bigr)\ge0
        \qquad\text{and}\qquad
        \phi\bigl(\dbr{f\,(\pi'-\delta_i)}_\sigma\bigr)\ge0 .
      \]
      Moreover $\phi\bigl(\dbr{f\,(\delta_i-\pi)}_\sigma\bigr)=0$ for every $f\in\cA^\sigma$.
    \item\label{it:E-heredity} \emph{Heredity.} For every type $\tau$ of size $k$, every
      $F\in\cF^\tau_{k+1}$ and every $f\in\cA^\tau$ that is nonnegative on flags,
      \[
        \phi\bigl(\dbr{f\,(\pi'\,F^3-E_F)}_\tau\bigr)\ge0 .
      \]
    \item\label{it:E-psd} \emph{Squares.} For every type $\sigma$, every vector $x$ of elements of
      $\cA^\sigma$ and every positive semidefinite matrix $Q$ of the same size,
      $\phi\bigl(\dbr{x^{\mathsf T}Qx}_\sigma\bigr)\ge0$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  Let $(G_n)$ be the extremal sequence.
  \ref{it:E-edge} $p(\rho;G_n)=t_n\to\pi$.

  \ref{it:E-degree} Let $\theta$ be an embedding of $\sigma$ in $G_n$ and $v:=\theta(i)$. The number
  $p(\delta_i;(G_n,\theta))$ is the number of edges $vab$ with $a,b\notin\theta([k])$ divided by
  $\binom{n-k}2$. At most $(k-1)(n-2)$ edges contain $v$ and another labeled vertex, so
  \[
    \bigl|p(\delta_i;(G_n,\theta))-d(v)\bigr|\le\frac{C_k}n
  \]
  with a constant $C_k$ depending only on $k$. By \cref{lem:degree}, $|d(v)-t_n|\le2/(n-1)\le4/n$.
  Hence
  \[
    \bigl|p(\delta_i;(G_n,\theta))-\pi\bigr|\le\varepsilon_n:=(t_n-\pi)+\frac{C_k+4}n
    \qquad(n\ge4),
  \]
  and $\varepsilon_n\to0$. Since $\frac27\le\pi\le\pi'$, the elements $h=\delta_i-\frac27$,
  $h=\pi'-\delta_i$ and $h=\pm(\delta_i-\pi)$ of $\cA^\sigma$ all satisfy
  $p(h;(G_n,\theta))\ge-\varepsilon_n$, which is the hypothesis of
  \cref{lem:read}\ref{it:read-row}; constants are multiples of $1_\sigma$.

  \ref{it:E-heredity} Let $\theta$ be an embedding of $\tau$ in $G_n$, let $W$ be the set of unlabeled
  vertices with pattern $F$ and $w:=|W|$. Three distinct uniformly random unlabeled vertices all lie in
  $W$ with probability $\binom w3/\binom{n-k}3$, so
  \[
    p\bigl(F^3;(G_n,\theta)\bigr)=\frac{\binom w3}{\binom{n-k}3},\qquad
    p\bigl(E_F;(G_n,\theta)\bigr)=\frac{e(G_n[W])}{\binom{n-k}3}.
  \]
  By \cref{lem:heredity}, $e(G_n[W])\le\pi\binom w3+\varepsilon(n)\le \pi'\binom w3+\varepsilon(n)$. Hence
  $p(\pi'\,F^3-E_F;(G_n,\theta))\ge-\varepsilon(n)/\binom{n-k}3$, which tends to $0$, and
  \cref{lem:read}\ref{it:read-row} applies.

  \ref{it:E-psd} This is \cref{lem:read}\ref{it:read-psd}.
\end{proof}

\begin{remark}\label{rem:differential}
  Condition \ref{it:E-degree} says that at an extremal limit every vertex has the same degree
  density. This is what Razborov's differential method \cite[Section~4.3]{Razborov2007} gives for
  the deletion and duplication of vertices, and \cref{lem:degree} is its finite form. Conditions
  \ref{it:E-degree} and \ref{it:E-heredity} are stated with a constant $\pi'\ge\pi$ because the
  certificates of the next sections are computed with an explicit rational number in the place of
  the unknown $\pi$.
\end{remark}

\section{The starting bound
\texorpdfstring{$\pi<\frac27+1.0077\cdot10^{-5}$}{}}\label{sec:start}

The proof of \cref{thm:main} needs a first upper bound on $\pi$ that is close to $\frac27$. Let
\begin{align*}
  \Uh&:=\Uhexact,\\
  \Uone&:=\Uoneexact .
\end{align*}
Rounded up, $\Uh<\frac27+6.4382\cdot10^{-5}$ and $\Uone<\frac27+1.0077\cdot10^{-5}$.

\begin{theorem}[starting bound]\label{thm:start}
  $\pi\le\Uh$ and $\pi\le\Uone$. In particular
  \[
    \tstar=\pi-\frac27<1.0077\cdot10^{-5}.
  \]
\end{theorem}

The theorem is proved in \cref{sec:two-certs}. The proof uses two flag algebra certificates on seven
vertices, whose rows are the conditions of \cref{prop:extremal-limit}, and it needs no earlier
upper bound on $\pi$ (\cref{sec:seven}). The starting bound is used in two places, in both through
the constant $\Uprem$ of \cref{rem:premise}: in the proof that large extremal $3$-graphs have good
partitions (\cref{sec:good}), and in the vertex certificate (\cref{sec:vertex-cert}).
\Cref{rem:where-start} comes back to its role.

\subsection{Certificates on seven vertices}\label{sec:seven}

The set $\cF^0_7$ of $\Km$-free $3$-graphs on seven vertices has $8{,}157$ elements
(\cref{app:start}), and
$1=\sum_{g\in\cF^0_7}g$ in $\cA^0$. A starting certificate is an identity in $\cA^0$, expanded on
seven vertices, between $\rho$ plus a combination of elements that are nonnegative at every extremal
limit, and a combination of the elements of $\cF^0_7$. We now list the elements that are used.

\subsubsection*{Degree rows}
The set $\cF^1_5$ of $\Km$-free $3$-graphs on five vertices with one labeled vertex has $24$
elements; they are the rootings of the $11$ elements of $\cF^0_5$. For $f\in\cF^1_5$ let $f|_0$ be the
underlying $3$-graph and let $o_f$ be the number of vertices $x$ of $f|_0$ for which $(f|_0,x)\cong f$,
so that $\dbr f_1=\frac{o_f}5\,f|_0$. For $f\in\cF^1_5$ and a real number $\pi'$ put
\[
  D^-_f:=\dbr{f\,(\delta-\tfrac27)}_1,\qquad D^+_f(\pi'):=\dbr{f\,(\pi'-\delta)}_1 .
\]
Both live on seven vertices, since $f\,\delta$ does. For two different $f,f'\in\cF^1_5$ with
$f|_0=f'|_0$ put
\[
  K_{f,f'}:=\dbr{(o_{f'}\,f-o_f\,f')\,\delta}_1 .
\]
We fix a set $\mathcal K$ of $13$ such pairs $(f,f')$, one for each rooting beyond the first of each
of the $11$ graphs.

\subsubsection*{Heredity rows}
For a type $\tau$ of size four, $F\in\cF^\tau_5$ and a real number $\pi'$ put
\[
  H_{\tau,F}(\pi'):=\dbr{\pi'\,F^3-E_F}_\tau ,
\]
which lives on seven vertices. A flag $F\in\cF^\tau_5$ is determined by $\tau$ and by the set of
pairs $\{i,j\}\subseteq[4]$ for which the unlabeled vertex forms an edge with the labeled vertices $i$
and $j$.

\subsubsection*{Squares}
Let $\mathcal B$ be the set of the $22$ pairs $(\sigma,\ell)$ of \cref{tab:blocks}, where $\sigma$ is
a type of size $s$ and $2\ell-s\le7$. For $b=(\sigma,\ell)\in\mathcal B$ let $x_b$ be the vector of
all elements of $\cF^\sigma_\ell$, of length $d_b$. For a positive semidefinite $d_b\times d_b$ matrix
$Q_b$, the element $\dbr{x_b^{\mathsf T}Q_bx_b}_\sigma$ lives on $2\ell-s\le7$ vertices.

\begin{table}[t]
  \centering
  \caption{The $22$ pairs $(\sigma,\ell)$ of the squares in the starting certificates: $s$ is the
    size of the type, $\ell$ the number of vertices of the flags and $d_b=|\cF^\sigma_\ell|$. A type
    of size five is named by the smallest integer $\sum_{j:\,e_j\in E}2^j$ over its labelings, where
    $e_0,\dots,e_9$ are the triples of $[5]$ in lexicographic order.}
  \label{tab:blocks}
  \small
  \begin{tabular}{@{}cclll@{}}
    \toprule
    $s$ & $\ell$ & $2\ell-s$ & types $\sigma$ & $d_b$\\
    \midrule
    1 & 3 & 5 & one vertex & 2\\
    3 & 4 & 5 & $0$ or $1$ edge & 7, 4\\
    0 & 3 & 6 & empty type & 2\\
    2 & 4 & 6 & two vertices & 8\\
    4 & 5 & 6 & $0$, $1$ or $2$ edges & 41, 26, 18\\
    1 & 4 & 7 & one vertex & 5\\
    3 & 5 & 7 & $0$ or $1$ edge & 95, 47\\
    5 & 6 & 7 & $0,1,3,7,12,13$ & 388, 262, 191, 148, 173, 135\\
      &   &   & $30,76,86,116,236$ & 101, 124, 95, 94, 72\\
    \bottomrule
  \end{tabular}
\end{table}

\begin{lemma}\label{lem:rows7}
  Let $\phi$ be the limit of a convergent extremal sequence and let $\pi'\ge\pi$. Then
  \begin{gather*}
    \phi(K_{f,f'})=0,\qquad\phi(D^-_f)\ge0,\qquad\phi(D^+_f(\pi'))\ge0,\\
    \phi(H_{\tau,F}(\pi'))\ge0,\qquad\phi\bigl(\dbr{x_b^{\mathsf T}Q_bx_b}_\sigma\bigr)\ge0
  \end{gather*}
  for all the elements defined above.
\end{lemma}

\begin{proof}
  The last four statements are \ref{it:E-degree}, \ref{it:E-heredity} (with $f=1_\tau$) and
  \ref{it:E-psd} of \cref{prop:extremal-limit}. For the first, write
  \[
    K_{f,f'}=\dbr{(o_{f'}f-o_ff')(\delta-\pi)}_1+\pi\bigl(o_{f'}\dbr f_1-o_f\dbr{f'}_1\bigr).
  \]
  The first term vanishes at $\phi$ by the last statement of \ref{it:E-degree}. The second term is
  zero in $\cA^0$, because $o_{f'}\dbr f_1=\frac{o_fo_{f'}}5f|_0=o_f\dbr{f'}_1$.
\end{proof}

\begin{definition}[starting certificate]\label{def:start-cert}
  A \emph{starting certificate} $\mathcal C$ consists of real numbers $\mu_{f,f'}$ for
  $(f,f')\in\mathcal K$, a finite set $\mathcal H$ of pairs $(\tau,F)$ as above with numbers
  $\beta_{\tau,F}\ge0$, numbers $\delta^-_f,\delta^+_f\ge0$ for $f\in\cF^1_5$, and positive
  semidefinite matrices $Q_b$ for $b\in\mathcal B$. For a real number $\pi'$ let
  \begin{equation}\label{eq:start-cert}
    \mathcal C(\pi'):=\rho+\sum_{(f,f')\in\mathcal K}\mu_{f,f'}K_{f,f'}
    +\sum_{(\tau,F)\in\mathcal H}\beta_{\tau,F}H_{\tau,F}(\pi')
    +\sum_{f\in\cF^1_5}\bigl(\delta^-_fD^-_f+\delta^+_fD^+_f(\pi')\bigr)
    +\sum_{b\in\mathcal B}\dbr{x_b^{\mathsf T}Q_bx_b}_{\sigma_b}
  \end{equation}
  and let
  \[
    \mathcal C(\pi')=\sum_{g\in\cF^0_7}\lambda_g(\pi')\,g
  \]
  be its expansion on seven vertices. Only the rows $H_{\tau,F}(\pi')$ and $D^+_f(\pi')$ depend on $\pi'$,
  and they are affine in $\pi'$. Hence there are numbers $a_g,b_g$ with
  \begin{equation}\label{eq:affine}
    \lambda_g(\pi')=a_g+b_g\,\pi'\qquad(g\in\cF^0_7).
  \end{equation}
  Here $b_g$ is the coefficient of $g$ in the expansion of
  $\sum\beta_{\tau,F}\dbr{F^3}_\tau+\sum_f\delta^+_f\dbr f_1$, so $b_g\ge0$.
\end{definition}

\begin{theorem}[certificate criterion]\label{thm:criterion}
  For every starting certificate and every real number $\pi'\ge\pi$,
  \[
    \pi\le\max_{g\in\cF^0_7}\lambda_g(\pi').
  \]
  In particular $\pi\le\max_g\,(a_g+b_g\,\pi)$.
\end{theorem}

\begin{proof}
  Choose an extremal $3$-graph for every $n$, pass to a convergent subsequence
  (\cref{lem:limits}) and let $\phi$ be its limit. Apply $\phi$ to \eqref{eq:start-cert}. By
  \ref{it:E-edge} and \cref{lem:rows7}, and since $\beta$, $\delta^\pm$ are nonnegative,
  $\phi(\mathcal C(\pi'))\ge\phi(\rho)=\pi$. On the other hand $\phi(g)\ge0$ for every
  $g\in\cF^0_7$ and $\sum_g\phi(g)=\phi(1)=1$, so
  $\phi(\mathcal C(\pi'))=\sum_g\lambda_g(\pi')\,\phi(g)\le\max_g\lambda_g(\pi')$.
\end{proof}

A certificate is computed with a fixed rational number in the place of $\pi'$, and
\cref{thm:criterion} with that number bounds $\pi$ only if the number is already known to be at
least $\pi$. The next lemma removes this assumption by using \cref{thm:criterion} at the point
$\pi'=\pi$ itself. It is elementary and concerns any finite family of affine functions.

\begin{lemma}[one-point and two-point readings]\label{lem:readings}
  Let $(a_g,b_g)_{g\in\mathcal G}$ be a finite family of pairs of real numbers, and let $x$ be a real
  number with
  \begin{equation}\label{eq:selfbound}
    x\le\max_{g\in\mathcal G}\,(a_g+b_g\,x).
  \end{equation}
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:one-point} \emph{One-point reading.} Let $u$ be a real number such that
      $b_g<1$ and $a_g+b_g\,u\le u$ for every $g\in\mathcal G$. Then $x\le u$.
    \item\label{it:two-point} \emph{Two-point reading.} Let $u\le w$ be real numbers such that
      $x\le w$, and such that $a_g+b_g\,u\le u$ and $a_g+b_g\,w<w$ for every $g\in\mathcal G$. Then
      $x\le u$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \ref{it:one-point} Suppose that $x>u$. For every $g$,
  \[
    a_g+b_g\,x=(a_g+b_g\,u)+b_g\,(x-u)\le u+b_g\,(x-u)<u+(x-u)=x,
  \]
  because $b_g<1$ and $x-u>0$. As $\mathcal G$ is finite, $\max_g(a_g+b_g\,x)<x$, which
  contradicts \eqref{eq:selfbound}.

  \ref{it:two-point} Suppose that $u<x\le w$, and write $x=(1-s)\,u+s\,w$ with $0<s\le1$. For
  every $g$,
  \[
    a_g+b_g\,x=(1-s)(a_g+b_g\,u)+s\,(a_g+b_g\,w)<(1-s)\,u+s\,w=x,
  \]
  where the inequality is strict because $s>0$ and $a_g+b_g\,w<w$. Again
  $\max_g(a_g+b_g\,x)<x$, a contradiction.
\end{proof}

By \cref{thm:criterion}, $x=\pi$ satisfies \eqref{eq:selfbound} for the numbers $a_g,b_g$ of
every starting certificate. The one-point reading needs no earlier bound on $\pi$, and its best
value is $u=\max_ga_g/(1-b_g)$. The two-point reading allows $b_g\ge1$ at the price of an earlier
bound $w$.

\subsection{The two starting certificates and the proof of
\texorpdfstring{\cref{thm:start}}{the starting bound}}\label{sec:two-certs}

Recall the numbers $\Uh$ and $\Uone$ of \cref{thm:start}.

\begin{proposition}[the first starting certificate; computer check]\label{prop:cert-one}
  There is a starting certificate $\mathcal C_{\mathrm I}$ with $\delta^-_f=\delta^+_f=0$ for all
  $f$ and with $|\mathcal H|=24$, whose numbers \eqref{eq:affine} satisfy
  \[
    b_g<1\quad\text{and}\quad a_g+b_g\,\Uh\le\Uh\qquad\text{for every }g\in\cF^0_7 .
  \]
\end{proposition}

\begin{proposition}[the second starting certificate; computer check]\label{prop:cert-two}
  There is a starting certificate $\mathcal C_{\mathrm{II}}$ with $|\mathcal H|=24$ whose numbers
  \eqref{eq:affine} satisfy
  \[
    a_g+b_g\,\Uone\le\Uone\quad\text{and}\quad a_g+b_g\,\Uh<\Uh\qquad\text{for every }g\in\cF^0_7 .
  \]
\end{proposition}

The two certificates and the exact computations that prove
\cref{prop:cert-one,prop:cert-two} are described in \cref{app:start}. In both, every multiplier is
an integer multiple of $2^{-40}$ and every matrix $Q_b$ is given as a sum of terms
$\gamma\,vv^{\mathsf T}$ with $\gamma\ge0$ and a rational vector $v$, so it is positive semidefinite
by its form. The numbers $a_g,b_g$ are rational with a common denominator, and the inequalities are
checked in integer arithmetic on all $8{,}157$ elements of $\cF^0_7$. For $\mathcal C_{\mathrm I}$
the value $\Uh$ is $\max_ga_g/(1-b_g)$. In $\mathcal C_{\mathrm{II}}$ there are $21$ elements $g$
with $b_g>1$, so the one-point reading does not apply to it.

\begin{proof}[Proof of \cref{thm:start}]
  By \cref{thm:criterion} with $\pi'=\pi$, the number $x=\pi$ satisfies \eqref{eq:selfbound} for the
  numbers $a_g,b_g$ of $\mathcal C_{\mathrm I}$, and \cref{prop:cert-one} with
  \cref{lem:readings}\ref{it:one-point} gives $\pi\le\Uh$. Then $x=\pi$, $w=\Uh$ and $u=\Uone$
  satisfy the hypotheses of \cref{lem:readings}\ref{it:two-point} for the numbers of
  $\mathcal C_{\mathrm{II}}$ by \cref{thm:criterion} and \cref{prop:cert-two}; note that
  $\Uone\le\Uh$. Hence $\pi\le\Uone$.
\end{proof}

\begin{remark}[the premise constant]\label{rem:premise}
  The $\Hsix$ certificate of \cref{sec:good} and the vertex certificate of \cref{sec:vertex} were
  computed with the rational number
  \[
    \Uprem:=\Upremexact
  \]
  in the place of $\pi$ in their rows. We have $\Uone\le\Uprem$, with
  $\Uprem-\Uone>4.4\cdot10^{-10}$, so $\pi\le\Uprem$ by \cref{thm:start}. Every row that contains
  the premise constant is valid for every $\pi'\ge\pi$: this is how \ref{it:E-degree} and
  \ref{it:E-heredity} of \cref{prop:extremal-limit} are stated, and the rows of
  \cref{sec:vertex} have the same property. So these certificates may be applied with
  $\pi'=\Uprem$. Note that
  \[
    \frac27\le\pi\le\Uprem<\frac27+1.0078\cdot10^{-5}.
  \]
\end{remark}

\section{Partitions and link algebras}\label{sec:links}

The proof compares an extremal $3$-graph with a blow-up of $\Hsix$ on a partition of its vertex
set. This section introduces the objects of this comparison; it contains no certificate. All later
sections use it. \Cref{sec:partitions} defines partitions, their extra edges and missing triples,
and good partitions. \Cref{sec:theories} defines the theories of the links of single vertices,
whose flag algebras carry all certificates after \cref{sec:good}. \Cref{sec:elements} lists
elements of these algebras together with what they count at a vertex. \Cref{sec:mean} defines the
mean of such an element over all vertices, in the limit; the two bounds that give \cref{thm:main}
(\cref{thm:lower,thm:upper}) are statements on this mean.

\subsection{Partitions of an extremal \texorpdfstring{$3$}{3}-graph}\label{sec:partitions}

Let $G$ be a $3$-graph on $n$ vertices and let $P=(X_0,\dots,X_5)$ be a partition of $V(G)$
(\cref{def:template}). For a vertex $x$ we write $c(x)$ for the index of its cell. A triple is an
\emph{inner triple} if its three vertices lie in one cell. Thus every triple is a template triple, an
inner triple, or neither. We put
\begin{align*}
  E^+(P)&:=\{e\in E(G):\ e\text{ is neither a template triple nor an inner triple}\},\\
  E^-(P)&:=\cT(P)\setminus E(G),
\end{align*}
and call the elements of $E^+(P)$ \emph{extra edges} and those of $E^-(P)$ \emph{missing triples}.
An extra edge has two vertices in one cell and the third in another, or its vertices lie in three
cells whose indices do not form an edge of $\Hsix$. Counting the edges of $G$ by kind gives
\begin{equation}\label{eq:edge-count}
  e(G)=|\cT(P)|-|E^-(P)|+\sum_{c=0}^5e(G[X_c])+|E^+(P)| .
\end{equation}
The \emph{relative cell sizes} are $x_c:=|X_c|/n$, and $x(P):=(x_0,\dots,x_5)$. We normalize
\[
  d^+(P):=\frac{6\,|E^+(P)|}{n^3},\qquad d^-(P):=\frac{6\,|E^-(P)|}{n^3},
\]
and for a vertex $v$ we let $d^+(v)$ and $d^-(v)$ be the numbers of extra edges and of missing
triples containing $v$, divided by $\binom{n-1}2$.

For a vertex $v$ and an index $j$, let $P^{v\to j}$ be the partition obtained from $P$ by moving $v$
to the cell $X_j$, and let $d^+(v;j)$ be the number of extra edges of $P^{v\to j}$ that contain $v$,
divided by $\binom{n-1}2$. Thus $d^+(v;c(v))=d^+(v)$. Whether a triple is a template triple, an inner
triple or neither depends only on the cells of its vertices, so moving $v$ changes this only for
triples through $v$, and
\begin{equation}\label{eq:move}
  |E^+(P^{v\to j})|-|E^+(P)|=\bigl(d^+(v;j)-d^+(v)\bigr)\binom{n-1}2 .
\end{equation}
The partition $P$ is \emph{locally minimal} if $|E^+(P^{v\to j})|\ge|E^+(P)|$ for every vertex $v$ and
every index $j$, that is, if the cell of every vertex $v$ minimizes $d^+(v;\cdot)$.

\begin{definition}[good partition]\label{def:good}
  Let
  \[
    \blo:=\bloval,\qquad\bhi:=\bhival,\qquad\bgood:=\bgoodexact .
  \]
  A partition $P$ of the vertex set of a $3$-graph $G$ on $n$ vertices is \emph{in the box} if
  $\blo\,n\le|X_c|\le\bhi\,n$ for every $c$. It is \emph{good} if
  \begin{enumerate}[label=\textup{(G\arabic*)}]
    \item\label{it:good-box} $P$ is in the box,
    \item\label{it:good-extra} $d^+(P)\le\bgood$, that is, $|E^+(P)|\le\frac{\bgood}6\,n^3$, and
    \item\label{it:good-local} $P$ is locally minimal.
  \end{enumerate}
\end{definition}

Note that $\frac16$ lies in $[\blo,\bhi]$, and that the three conditions are preserved when the
cells are relabeled by an automorphism of $\Hsix$. The first consequence of extremality compares $G$
with the blow-up of $\Hsix$ on $P$ whose cells are filled optimally.

\begin{lemma}[cell replacement]\label{lem:cell-replace}
  Let $G$ be an extremal $3$-graph and let $P=(X_0,\dots,X_5)$ be a partition of $V(G)$. Then
  \[
    \sum_{c=0}^5\bigl(\ex(|X_c|)-e(G[X_c])\bigr)\le|E^+(P)|-|E^-(P)| .
  \]
  In particular $|E^-(P)|\le|E^+(P)|$, that is, $d^-(P)\le d^+(P)$.
\end{lemma}

\begin{proof}
  Let $G''$ be the blow-up of $\Hsix$ on $P$ in which every cell $X_c$ induces an extremal
  $3$-graph on $|X_c|$ vertices. By \cref{lem:blowup-free}, $G''$ is $\Km$-free, so
  $e(G'')\le e(G)$. Here $e(G'')=|\cT(P)|+\sum_c\ex(|X_c|)$, and $e(G)$ is given by
  \eqref{eq:edge-count}. The second statement follows because every $G[X_c]$ is $\Km$-free, so each
  term of the sum is nonnegative.
\end{proof}

The second consequence of extremality concerns the link of a single vertex. For a vertex $v$ of a
$\Km$-free $3$-graph $G$ and a set $L'$ of pairs of vertices other than $v$, let $G^{v\to L'}$ be the
$3$-graph obtained from $G$ by replacing the link of $v$ by $L'$: the triples $vab$ with $ab\in L'$
are edges, and all triples not containing $v$ are as in $G$. A \emph{cherry} is a pair of
intersecting pairs $ab,bc$ with $a\ne c$. The set $L'$ is \emph{admissible} (for $v$ in $G$) if it
contains no triangle and no cherry $ab,bc$ for which $abc$ is an edge of $G$.

\begin{proposition}[link rule and link maximality]\label{prop:link-rule}
  Let $G$ be a $\Km$-free $3$-graph, $v$ a vertex and $L'$ a set of pairs of vertices other than
  $v$. Then $G^{v\to L'}$ is $\Km$-free if and only if $L'$ is admissible. Consequently:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:link-rule} the link $L_G(v)$ is admissible;
    \item\label{it:link-max} if $G$ is extremal, then $|L'|\le\deg_G(v)$ for every admissible $L'$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  A set of four vertices that avoids $v$ spans the same edges in $G^{v\to L'}$ as in $G$. A set
  $\{v,a,b,c\}$ spans $|\{ab,bc,ca\}\cap L'|+\mathbf 1[abc\in E(G)]$ edges. This number is at least
  three exactly when $ab,bc,ca$ form a triangle of $L'$, or two of them lie in $L'$ and $abc$ is an
  edge of $G$. This proves the equivalence, and \ref{it:link-rule} is the case $L'=L_G(v)$. For
  \ref{it:link-max}, $e(G^{v\to L'})=e(G)-\deg_G(v)+|L'|\le e(G)$ by extremality.
\end{proof}

\subsection{The theories of colored \texorpdfstring{$3$}{3}-graphs and of links}\label{sec:theories}

\subsubsection*{Colored \texorpdfstring{$3$}{3}-graphs}
Let $\Tcol$ be the theory of $\Km$-free $3$-graphs whose vertices are colored with the six colors
$0,\dots,5$: its language has the ternary relation $E$ and unary predicates $P_0,\dots,P_5$, and its
axioms say that $E$ is the edge relation of a $\Km$-free $3$-graph and that every vertex has exactly
one color. A $\Km$-free $3$-graph $G$ with a partition $P$ is the model $(G,P)$ of $\Tcol$ in which
the vertices of $X_c$ have color $c$. For each color $c$ let $\sigma_c$ be the type of $\Tcol$ of size one whose
vertex has color $c$.

\subsubsection*{Links}
Let $\Tlink$ be the theory in the language with a binary relation $L$, unary predicates
$P_0,\dots,P_5$ and a ternary relation $E_0$, with the following axioms.
\begin{enumerate}[label=\textup{(L\arabic*)}]
  \item\label{it:L-graph} $L$ is the edge relation of a graph without triangles.
  \item\label{it:L-color} Every point has exactly one of the colors $0,\dots,5$.
  \item\label{it:L-E0} $E_0$ is the edge relation of a $\Km$-free $3$-graph, and all points of a
    triple in $E_0$ have color $0$.
  \item\label{it:L-cherry} A triple in $E_0$ contains at most one pair in $L$.
\end{enumerate}
All axioms are universal. Let $\Tlinkm$ be the theory in the language without $E_0$ whose axioms are
\ref{it:L-graph} and \ref{it:L-color}. Deleting $E_0$ turns a model of $\Tlink$ into a model of
$\Tlinkm$, and by \cref{lem:interp} (with the type $0$, each relation of $\Tlinkm$ being defined
by itself) this gives an algebra homomorphism
$\cA^0[\Tlinkm]\to\cA^0[\Tlink]$, which sends a model of $\Tlinkm$ to the sum of the models of $\Tlink$
that reduce to it. We identify an element of $\cA^0[\Tlinkm]$ with its image.

\begin{definition}[link structure]\label{def:link-structure}
  For each $c\in\{0,\dots,5\}$ fix an automorphism $\alpha_c$ of $\Hsix$ with $\alpha_c(c)=0$
  (\cref{prop:h6}\ref{it:h6-aut}). Let $G$ be a $\Km$-free $3$-graph with a partition $P$, let $v$ be a
  vertex, $c:=c(v)$, and let $\alpha$ be an automorphism of $\Hsix$ with $\alpha(c)=0$. The
  \emph{link structure} $M_v^\alpha$ is the following model of $\Tlink$ on $V(G)\setminus\{v\}$.
  \begin{itemize}
    \item $L(a,b)$ holds if and only if $vab\in E(G)$.
    \item A point of $X_i$ has color $\alpha(i)$. In particular the points of the cell of $v$ have
      color $0$.
    \item $E_0(a,b,d)$ holds if and only if $abd\in E(G)$ and $a,b,d\in X_c$.
  \end{itemize}
  We write $M_v:=M_v^{\alpha_c}$, and $M_v^-$ for the model of $\Tlinkm$ obtained by deleting $E_0$.
  For $r\in\cA^0[\Tlink]$ living on at most $n-1$ points we put
  \[
    r(v):=p(r;M_v).
  \]
\end{definition}

The axioms hold in $M_v^\alpha$: \ref{it:L-graph} by \cref{lem:trianglefree}, \ref{it:L-E0} because
$G[X_c]$ is $\Km$-free, and \ref{it:L-cherry} because a triple $abd\in E(G)$ with $vab,vbd\in E(G)$
would give three edges on $\{v,a,b,d\}$. When several partitions are in play we write $r(v;P)$.
For $r\in\cA^0[\Tlinkm]$ the value $r(v)$ depends only on $M_v^-$.

\subsubsection*{The action of \texorpdfstring{$\Dfive$}{D5} and pictures}
The stabilizer of $0$ in $\Aut(\Hsix)$ is the dihedral group $\Dfive$ acting on the colors
$1,\dots,5$ (\cref{prop:h6}\ref{it:h6-aut}). An element $g\in\Dfive$ acts on the models of $\Tlink$ by
renaming the colors, and hence on $\cA^0[\Tlink]$ and on the types and flags of $\Tlink$; we write
$g(r)$, $g(\sigma)$, $g(F)$. The automorphisms $\alpha$ admitted in \cref{def:link-structure} are the
maps $g\circ\alpha_c$ with $g\in\Dfive$, and
\begin{equation}\label{eq:rename}
  p\bigl(r;M_v^{g\circ\alpha_c}\bigr)=p\bigl(g^{-1}(r);M_v\bigr).
\end{equation}
Renaming the colors maps flags to flags and preserves all densities $p(F_1,\dots,F_t;G)$ and all
numbers $q_\sigma(F)$. So $g$ acts on $\cA^0[\Tlink]$ by an automorphism of algebras, it maps
$\cA^\sigma[\Tlink]$ isomorphically onto $\cA^{g(\sigma)}[\Tlink]$, and
\begin{equation}\label{eq:g-average}
  g\bigl(\dbr f_\sigma\bigr)=\dbr{g(f)}_{g(\sigma)}\qquad\text{for every type }\sigma
  \text{ and every }f\in\cA^\sigma[\Tlink].
\end{equation}
An element of $\cA^0[\Tlink]$ is \emph{invariant} if it is fixed by $\Dfive$; the invariant elements
form the subalgebra $\cA^0[\Tlink]^{\Dfive}$. The action preserves $\cA^0[\Tlinkm]$, and
$\cA^0[\Tlinkm]^{\Dfive}$ denotes the subalgebra of the invariant elements of $\cA^0[\Tlinkm]$. For an
invariant element $r$, the value $r(v)$ does not
depend on the choice of the automorphisms $\alpha_c$. An element that is defined from the colors only
through the conditions ``two colors are equal'', ``a color is $0$'' and ``three colors form an edge
of $\Hsix$'' is invariant.

\begin{definition}[pictures]\label{def:pictures}
  A \emph{picture} is an orbit of $\Dfive$ on the set $\cF^0_5[\Tlink]$ of models of $\Tlink$ with
  five points. We denote the set of pictures by $\Omega$, and we write $\omega$ also for the sum of
  the models in the orbit $\omega$, an invariant element of $\cA^0[\Tlink]$. The orbits of $\Dfive$ on
  $\cF^0_5[\Tlinkm]$ are the \emph{pictures without $E_0$}, and their set is $\Omega^-$.
\end{definition}

By enumeration, $|\Omega|=4{,}069$ and $|\Omega^-|=3{,}434$ (\cref{app:pictures}). In
$\cA^0[\Tlink]$ we have $1=\sum_{\omega\in\Omega}\omega$, and every invariant element living on five
points is a combination of pictures. For an invariant $r$ living on at most five points and a
picture $\omega$, the density $p(r;J)$ is the same for all models $J\in\omega$; we denote it by
$p(r;\omega)$, so that $r=\sum_\omega p(r;\omega)\,\omega$.

\subsubsection*{The link homomorphisms}
For a $\sigma_c$-flag $(M,\theta)$ of $\Tcol$ with labeled vertex $v=\theta(1)$ let $I_c(M,\theta)$ be
the model of $\Tlink$ on $V(M)\setminus\{v\}$ defined as in \cref{def:link-structure} with
$\alpha=\alpha_c$. Its relations are defined by quantifier-free formulas in the language of $\Tcol$
with a constant for $v$: $L(a,b)$ is $E(v,a,b)$, the color $j$ is the color $\alpha_c^{-1}(j)$ of
$\Tcol$, and $E_0(a,b,d)$ is $E(a,b,d)$ together with the statement that $a,b,d$ have color $c$. On
all of $V(M)$ these formulas define a model of $\Tlink$, in which $v$ has color $0$ and lies in no
pair of $L$: the axioms are verified as after \cref{def:link-structure}, and a triple of $E_0$
through $v$ contains no pair of $L$ through $v$. So \cref{lem:interp} applies and gives an algebra
homomorphism
\[
  \pi_c\colon\cA^0[\Tlink]\to\cA^{\sigma_c}[\Tcol],\qquad
  r(v)=p\bigl(\pi_c(r);((G,P),v)\bigr)\quad\text{for }v\in X_c .
\]
It is the link homomorphism of \cite[Example~10]{Razborov2007}, with colors and with the relation
$E_0$ added. Let
\[
  \Pi\colon\cA^0[\Tlink]\to\cA^0[\Tcol],\qquad\Pi(r):=\sum_{c=0}^5\dbr{\pi_c(r)}_{\sigma_c}.
\]
The map $\Pi$ is linear and not multiplicative. A uniformly random vertex $v$ is an embedding of
$\sigma_c$ exactly when $v\in X_c$, so \cref{lem:finite}\ref{it:avg} gives, for every $\Km$-free
$3$-graph $G$ on $n$ vertices with a partition $P$ and every $r\in\cA^0[\Tlink]$ living on at most
$n-1$ points,
\begin{equation}\label{eq:mean-link}
  \E_v\,r(v)=p\bigl(\Pi(r);(G,P)\bigr),
\end{equation}
where $\E_v$ is the mean over the vertices $v$ of $G$.

\subsection{Elements on two and three points}\label{sec:elements}

We define the elements of $\cA^0[\Tlinkm]$ that are used throughout. Recall that for
$j,k\in\{1,\dots,5\}$ the triple $\{0,j,k\}$ is an edge of $\Hsix$ exactly when $j$ and $k$ are
adjacent on the pentagon. Each of the following is the sum of the models on two points described in
\cref{tab:elements}.

\begin{table}[t]
  \centering
  \caption{Elements of $\cA^0[\Tlinkm]$ on two points. The colors $j,k$ are different from $0$.}
  \label{tab:elements}
  \small
  \begin{tabular}{@{}llll@{}}
    \toprule
    element & colors of the two points & relation $L$ & the triple $vab$ in $G$\\
    \midrule
    $\rtp$ & $j,k$ adjacent & holds & template triple, edge\\
    $\rin$ & $0,0$ & holds & inner edge\\
    $r_{0j}$ & $0,j$ & holds & extra edge\\
    $r_{jj}$ & $j,j$ & holds & extra edge\\
    $r_{jk}$ & $j\ne k$ not adjacent & holds & extra edge\\
    $d^-$ & $j,k$ adjacent & does not hold & missing triple\\
    \bottomrule
  \end{tabular}
\end{table}

The subscripts are part of the names; for instance $r_{jj}$ is the sum over all colors $j\ne0$.
Furthermore let
\[
  d:=\rtp+\rin+r_{0j}+r_{jj}+r_{jk},\qquad d^+:=r_{0j}+r_{jj}+r_{jk},\qquad
  \rtpalt:=\tfrac15\bigl(\rtp+2\,r_{0j}+2\,r_{jk}\bigr),
\]
and let $\Pch$ be the sum of the models on three points whose colors form an edge of $\Hsix$ and in
which exactly two of the three pairs are in $L$. All these elements are invariant. By the last column
of the table, for every vertex $v$ of a $\Km$-free $3$-graph with a partition, the values $d^+(v)$
and $d^-(v)$
of these elements are the numbers defined in \cref{sec:partitions}, $d(v)$ is the link density of
\cref{lem:degree}, and
\begin{equation}\label{eq:d-split}
  d(v)=\rtp(v)+\rin(v)+d^+(v).
\end{equation}

Let $v\in X_c$. A pair $ab$ is a \emph{template pair} of $v$ if $vab\in\cT(P)$. The number of
template pairs is $\sum_{\{j,k\}:\,cjk\in E(\Hsix)}|X_j||X_k|$; divided by $\binom{n-1}2$ it equals
$(\rtp+d^-)(v)$. Hence
\begin{equation}\label{eq:tp-theta}
  \rtp(v)+d^-(v)=\theta_c(x(P))+O(1/n),\qquad
  \theta_c(x):=2\sum_{\{j,k\}:\,cjk\in E(\Hsix)}x_jx_k,
\end{equation}
where the error term is bounded by $C/n$ with an absolute constant $C$.

For $j\in\{0,\dots,5\}$ let $\mathrm{tp}(v;j)$ be the number of pairs $ab\in L_G(v)$ for which $vab$ is
a template triple of $P^{v\to j}$, and let $\mathrm{in}(v;j)$ be the number of pairs $ab\in L_G(v)$
with $a,b\in X_j$. Since the degree of $v$ does not depend on the partition,
\begin{equation}\label{eq:extras-move}
  d^+(v;j)=d(v)-\frac{\mathrm{tp}(v;j)+\mathrm{in}(v;j)}{\binom{n-1}2}.
\end{equation}

\begin{lemma}\label{lem:tp-alt}
  For every vertex $v\in X_c$,
  \[
    \rtpalt(v)=\frac15\sum_{j\ne c}\frac{\mathrm{tp}(v;j)}{\binom{n-1}2},\qquad
    r_{jj}(v)=\sum_{j\ne c}\frac{\mathrm{in}(v;j)}{\binom{n-1}2}.
  \]
\end{lemma}

\begin{proof}
  Fix a pair $ab\in L_G(v)$ with $a\in X_i$, $b\in X_{i'}$ and count the indices $j\ne c$ for which
  $ab$ is counted in $\mathrm{tp}(v;j)$, that is, for which $\{j,i,i'\}$ is an edge of $\Hsix$. If
  $i=i'$ there is none. Otherwise $\{i,i'\}$ lies in exactly two edges of $\Hsix$
  (\cref{prop:h6}\ref{it:h6-pairs}). If $vab$ is a template triple of $P$, one of the two third
  vertices is $c$ and one index $j\ne c$ remains. If $i=c$ or $i'=c$, or if $\{c,i,i'\}$ is not an
  edge, neither third vertex is $c$ and there are two such indices. In the notation of
  \cref{tab:elements} these three cases are the pairs counted by $\rtp$, by $r_{0j}$ and by $r_{jk}$,
  which gives the first formula. The second formula holds because the pairs of $L_G(v)$ with both
  ends in a common cell other than $X_c$ are those counted by $r_{jj}$.
\end{proof}

Finally, for a sequence $J=(j_1,\dots,j_k)$ of colors with $k\le5$, let
\[
  \chi_J:=\sum_{F\in\cF^0_k[\Tlinkm]}q_J(F)\,F\in\cA^0[\Tlinkm],
\]
where $q_J(F)$ is the probability that a uniformly random ordering of the points of $F$ has the colors
$j_1,\dots,j_k$ in this order. So $\chi_J(v)$ is the probability that $k$ distinct random points of
$M_v$, taken in random order, have the colors $j_1,\dots,j_k$. For a polynomial
$f=\sum_Ja_J\,x_{j_1}\cdots x_{j_k}$ in $x_0,\dots,x_5$ of degree at most five we put
$\hat f:=\sum_Ja_J\,\chi_J$.

\subsection{The mean over the vertices}\label{sec:mean}

\Cref{sec:counting,sec:contraction} work with the mean of an element of the link
algebra over all vertices, in the limit.

\begin{definition}\label{def:Lambda}
  A \emph{partitioned extremal sequence} is a sequence $(G_n,P_n)_{n\in N}$, where $(G_n)_{n\in N}$
  is an extremal sequence and $P_n$ is a partition of $V(G_n)$. It is \emph{convergent} if the models
  $(G_n,P_n)$ of $\Tcol$ converge; its limit is then an element
  $\psi\in\Hom(\cA^0[\Tcol],\R)$. For such a sequence we define the linear functional
  \[
    \Lambda\colon\cA^0[\Tlink]\to\R,\qquad\Lambda(r):=\psi(\Pi(r)).
  \]
\end{definition}

By \cref{lem:limits} every partitioned extremal sequence has a convergent subsequence.

\begin{lemma}\label{lem:Lambda}
  Let $(G_n,P_n)_{n\in N}$ be a convergent partitioned extremal sequence with limit $\psi$.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:Lam-mean} For every $r\in\cA^0[\Tlink]$,
      $\Lambda(r)=\LimN\E_{v\in V(G_n)}\,r(v)$, where $r(v)$ is read in $(G_n,P_n)$.
    \item\label{it:Lam-pos} $\Lambda(1)=1$, and $\Lambda(F)\ge0$ for every model $F$ of $\Tlink$. In
      particular $\Lambda(\omega)\ge0$ for every picture $\omega$ and
      $\sum_{\omega\in\Omega}\Lambda(\omega)=1$.
    \item\label{it:Lam-row} Let $r\in\cA^0[\Tlink]$ and $\varepsilon_n\to0$ be such that
      $r(v)\ge-\varepsilon_n$ for every vertex $v$ of $G_n$ and every $n\in N$. Then
      $\Lambda(s\,r)\ge0$ for every $s\in\cA^0[\Tlink]$ that is nonnegative on flags.
    \item\label{it:Lam-psd} $\Lambda(\dbr{x^{\mathsf T}Qx}_\sigma)\ge0$ for every type $\sigma$ of
      $\Tlink$, every vector $x$ of elements of $\cA^\sigma[\Tlink]$ and every positive semidefinite
      matrix $Q$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \ref{it:Lam-mean} By \eqref{eq:mean-link}, $\E_v\,r(v)=p(\Pi(r);(G_n,P_n))$, which tends to
  $\psi(\Pi(r))$.

  \ref{it:Lam-pos} The element $\Pi(1)=\sum_c\dbr{1_{\sigma_c}}_{\sigma_c}$ is the sum of the six
  models of $\Tcol$ with one vertex, which is the unit of $\cA^0[\Tcol]$. Densities of models are
  nonnegative, so $\Lambda(F)\ge0$ by \ref{it:Lam-mean}, and $\sum_\omega\omega=1$.

  \ref{it:Lam-row} By \cref{lem:finite}\ref{it:prod}, $(s\,r)(v)\ge s(v)\,r(v)-C/n$ and
  $0\le s(v)\le C_s$, so $(s\,r)(v)\ge-C_s\varepsilon_n-C/n$ for every vertex $v$ of $G_n$. Take the
  mean over $v$ and the limit.

  \ref{it:Lam-psd} By \cref{lem:square}, applied to the link structures of the vertices, which have
  $n-1$ points, $\dbr{x^{\mathsf T}Qx}_\sigma(v)\ge-C/(n-1)$ for every vertex $v$ of $G_n$ and
  every sufficiently large $n$. Take the mean over $v$ and the limit.
\end{proof}

\section{Every large extremal \texorpdfstring{$3$}{3}-graph has a good
partition}\label{sec:good}

This section produces the partitions on which \cref{sec:vertex,sec:contraction} work.

\begin{theorem}[good partitions]\label{thm:good}
  There is an integer $n_0$ such that every extremal $3$-graph on $n\ge n_0$ vertices has a good
  partition in the sense of \cref{def:good}.
\end{theorem}

The theorem is the only result of this section that a later proof uses, namely the proof of
\cref{thm:main} at the end of \cref{sec:contraction}. The section uses the
starting bound, the conditions at an extremal limit (\cref{prop:extremal-limit}), the notions of
\cref{sec:partitions} and the formulas \eqref{eq:tp-theta} and \eqref{eq:extras-move}; it does not
use the link algebras. Conversely, \cref{sec:counting,sec:vertex} and the proof of
\cref{thm:upper} do not use \cref{thm:good}: they are statements on partitions in the box and on
good partitions, wherever such partitions exist. So this section and those sections can be read
in any order.

The partition is found as follows. A flag algebra certificate shows that an extremal $3$-graph
contains a copy of $\Hsix$ with respect to which almost all vertices behave like the vertices of a
blow-up (\cref{sec:good-copy}). The classes of these vertices, completed greedily, form a first
partition $P_0$ with few extra edges (\cref{sec:good-P0}). A partition with few extra edges and
without a very large cell has all cells close to $n/6$ (\cref{sec:good-box}), and this persists
while single vertices are moved to decrease the number of extra edges (\cref{sec:good-path}). The
partition at which this descent stops is good.

Throughout this section $\Uprem=\Upremexact$ is the premise constant of \cref{rem:premise}; recall
that $\pi\le\Uprem$ by \cref{thm:start}.

\subsection{The cell lower bound and the box theorem}\label{sec:good-box}

Let $\Delta:=\{x\in\R^6:\ x_c\ge0,\ \sum_cx_c=1\}$, write $y_+:=\max(y,0)$, and recall the function
$\theta_c$ of \eqref{eq:tp-theta}. For $x\in\Delta$ put
\[
  \mathcal L(x):=\sum_{c=0}^5x_c\Bigl(\frac27-\theta_c(x)-\Uprem\,x_c^2\Bigr)_+ .
\]
The idea behind this function is that a vertex $v$ of the cell $X_c$ has link density about
$\frac27$, that at most a fraction $\theta_c(x)$ of all pairs form template triples with $v$, and
that on average over $v\in X_c$ at most a fraction about $\pi x_c^2$ of all pairs form inner edges
with $v$; what is missing must consist of extra edges.

\begin{lemma}[cell lower bound]\label{lem:cell-lower}
  There is a sequence $\varepsilon_n\to0$ such that for every extremal $3$-graph $G$ on $n$ vertices
  and every partition $P$ of $V(G)$,
  \[
    \mathcal L(x(P))\le d^+(P)+\varepsilon_n .
  \]
\end{lemma}

\begin{proof}
  Let $x:=x(P)$, let $X_c$ be a nonempty cell and $m:=|X_c|$. For $v\in X_c$, \eqref{eq:extras-move}
  with $j=c$ reads
  \[
    d^+(v)\binom{n-1}2=\deg(v)-\mathrm{tp}(v;c)-\mathrm{in}(v;c).
  \]
  By \cref{lem:degree}, $\deg(v)\ge(\frac27-\frac2{n-1})\binom{n-1}2$. The number
  $\mathrm{tp}(v;c)$ is at most the number of template pairs of $v$, which is
  $(\theta_c(x)+O(1/n))\binom{n-1}2$ by \eqref{eq:tp-theta}. Finally
  $\sum_{v\in X_c}\mathrm{in}(v;c)=3\,e(G[X_c])\le3\,t_m\binom m3\le t_mm^3/2$ if $m\ge3$, and the sum
  is $0$ if $m\le2$; in the latter case we put $t_m:=\pi$ in what follows. Summing
  over $v\in X_c$, dividing by $m\binom{n-1}2$, and using $m^2/(2\binom{n-1}2)=x_c^2+O(1/n)$ gives
  \[
    \frac1m\sum_{v\in X_c}d^+(v)\ge\frac27-\theta_c(x)-t_m\,x_c^2-\frac Cn
    \ge\frac27-\theta_c(x)-\Uprem\,x_c^2-(t_m-\pi)\,x_c^2-\frac Cn,
  \]
  with an absolute constant $C$, because $\pi\le\Uprem$. The left side is nonnegative and
  $t_m\ge\pi$, so it is at least
  $\bigl(\frac27-\theta_c(x)-\Uprem x_c^2\bigr)_+-(t_m-\pi)\,x_c^2-C/n$. Multiply by $x_c=m/n$ and sum
  over the nonempty cells. Counting the pairs $(v,e)$ with $v\in e\in E^+(P)$ in two ways gives
  $\sum_vd^+(v)\binom{n-1}2=3|E^+(P)|$, so
  $\frac1n\sum_vd^+(v)=d^+(P)\frac{n^2}{(n-1)(n-2)}\le d^+(P)+\frac4n$ for $n\ge10$, as
  $d^+(P)\le1$. Hence, for $n\ge10$,
  \[
    \mathcal L(x)\le d^+(P)+\sum_cx_c^3\,\bigl(t_{|X_c|}-\pi\bigr)+\frac{C+4}n .
  \]
  A cell with $|X_c|\le\sqrt n$ contributes at most $n^{-3/2}$ to the sum, and a cell with
  $|X_c|>\sqrt n$ contributes at most $x_c^3\,(t_{\lceil\sqrt n\rceil}-\pi)$, since $(t_m)$ is
  nonincreasing; moreover $\sum_cx_c^3\le1$. So
  $\varepsilon_n:=6n^{-3/2}+(t_{\lceil\sqrt n\rceil}-\pi)+(C+4)/n$ for $n\ge10$ has the required
  property. For $n<10$ we put $\varepsilon_n:=1$, which suffices because $\mathcal L(x)\le\frac27$
  for every $x\in\Delta$.
\end{proof}

The analysis of $\mathcal L$ uses two facts about the cycle of length five. For $w\in\R^5$, indexed
by $\Z_5$, put $S(w):=\sum_{k\in\Z_5}w_kw_{k+1}$.

\begin{lemma}\label{lem:cycle}
  \leavevmode
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:MS} If $w\in\R^5$ has nonnegative coordinates, then
      $4\,S(w)\le\bigl(\sum_kw_k\bigr)^2$.
    \item\label{it:spec} For every $z\in\R^5$, $2\,S(z)\ge-\frac{1+\sqrt5}2\,|z|^2$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \ref{it:MS} This is the inequality of Motzkin and Straus \cite{MotzkinStraus1965} for the
  triangle-free graph $C_5$; we recall the argument. Let $i,j$ be nonadjacent corners with
  $w_i,w_j>0$. The product $w_iw_j$ does not occur in $S$, so $S$ is an affine function of $t$ along
  $w+t(e_i-e_j)$, and moving all the weight of one of the two corners to the other does not decrease
  $S$ for a suitable choice of the direction. The sum of the coordinates is unchanged and the number
  of positive coordinates decreases. After finitely many steps the positive coordinates are pairwise
  adjacent, so there are at most two of them, say $a$ and $b$, and $S=ab\le\frac14(a+b)^2$.

  \ref{it:spec} The quadratic form $2S(z)$ has the adjacency matrix of $C_5$, a circulant matrix with
  eigenvalues $2\cos(2\pi k/5)$, $k=0,\dots,4$. The smallest of them is
  $2\cos(4\pi/5)=-\frac{1+\sqrt5}2$.
\end{proof}

For a cell of relative size $s$ of a point $x\in\Delta$, let $y\in\R^5$ be the vector of the other
five coordinates, indexed along the cycle of length five that is the link of the index of the cell in
$\Hsix$ (\cref{prop:h6}\ref{it:h6-link}). Then $\theta_c(x)=2S(y)$, and the term of this cell in
$\mathcal L(x)$ is $s\,(g)_+$ with $g:=\frac27-2S(y)-\Uprem s^2$. We use the three polynomials
\begin{align*}
  F_1(s)&:=s\Bigl(-\frac3{14}+2s-(4+\Uprem)s^2\Bigr),\\
  F_2(s)&:=\frac27-\frac12(1-s)^2-\Uprem s^2,\\
  F_3(s)&:=s\Bigl(-\frac47+2s^2+\frac{4-\Uprem}5(1-s)^2\Bigr).
\end{align*}

\begin{lemma}[values of $F_1,F_2,F_3$]\label{lem:F-values}
  With $\blo=\bloval$, $\bhi=\bhival$ and $\scap:=\scapval$:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:F1} $F_1$ is concave on $[0.156,\infty)$, and $F_1(\bhi)>3.043\cdot10^{-4}$,
      $F_1(\scap)>5.758\cdot10^{-4}$, $F_1(0.28)>2.7\cdot10^{-3}$. Hence $F_1(s)>3.043\cdot10^{-4}$
      for $s\in[\bhi,0.28]$ and $F_1(s)>5.758\cdot10^{-4}$ for $s\in[\scap,0.28]$.
    \item\label{it:F2} $F_2$ is concave, $F_2(0.28)>4.11\cdot10^{-3}$ and $F_2(0.85)>0.068$. Hence
      $s\,F_2(s)>1.15\cdot10^{-3}$ for $s\in[0.28,0.85]$.
    \item\label{it:F3} $F_3$ is concave on $(-\infty,0.18]$, and $F_3(1-5\bhi)>1.48\cdot10^{-3}$,
      $F_3(\blo)>3.048\cdot10^{-4}$, where $1-5\bhi=0.1506$. Hence $F_3(s)>3.048\cdot10^{-4}$ for
      $s\in[0.1506,\blo]$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  The second derivatives are $F_1''(s)=4-6(4+\Uprem)s$, which is negative for
  $s>\frac{2}{3(4+\Uprem)}$, a number smaller than $0.156$; $F_2''(s)=-1-2\Uprem<0$; and
  $F_3''(s)=12s+\frac{4-\Uprem}5(6s-4)$, which is negative for
  $s<\frac{4(4-\Uprem)}{84-6\Uprem}$, a number larger than $0.18$. A concave function on an interval
  is at least the smaller of its two values at the end points. The seven values are rational numbers,
  since $\Uprem$, $\blo$, $\bhi$ and $\scap$ are; evaluated exactly, they are
  \[
    \begin{aligned}
      F_1(\bhi)&=3.04365\ldots\cdot10^{-4}, & F_1(\scap)&=5.75852\ldots\cdot10^{-4}, &
      F_1(0.28)&=2.71977\ldots\cdot10^{-3},\\
      F_2(0.28)&=4.11349\ldots\cdot10^{-3}, & F_2(0.85)&=6.80284\ldots\cdot10^{-2}, &&\\
      F_3(0.1506)&=1.48906\ldots\cdot10^{-3}, & F_3(\blo)&=3.04844\ldots\cdot10^{-4}. &&
    \end{aligned}
  \]
  For \ref{it:F2}, $s\,F_2(s)\ge0.28\cdot4.11\cdot10^{-3}>1.15\cdot10^{-3}$.
\end{proof}

\begin{lemma}[large cells]\label{lem:big}
  Let $x\in\Delta$ and let $s$ be its largest coordinate. If $\bhi\le s\le0.85$, then
  $\mathcal L(x)>3.043\cdot10^{-4}$. If $\scap\le s\le0.85$, then $\mathcal L(x)>5.758\cdot10^{-4}$.
\end{lemma}

\begin{proof}
  We have $\mathcal L(x)\ge s\,g$ for the largest cell, with $g$ and $y$ as above.

  Suppose first that $s\le0.28$. Put $w:=s\mathbf 1-y$. Then $w$ has nonnegative coordinates,
  $\sum_kw_k=5s-(1-s)=6s-1$, and $S(y)=5s^2-2s(6s-1)+S(w)$. By \cref{lem:cycle}\ref{it:MS},
  $S(w)\le\frac14(6s-1)^2$, so $S(y)\le2s^2-s+\frac14$ and $s\,g\ge F_1(s)$. Now apply
  \cref{lem:F-values}\ref{it:F1}.

  Suppose now that $0.28\le s\le0.85$. By \cref{lem:cycle}\ref{it:MS},
  $S(y)\le\frac14(1-s)^2$, so $g\ge F_2(s)$, and $s\,g>1.15\cdot10^{-3}$ by
  \cref{lem:F-values}\ref{it:F2}.
\end{proof}

\begin{theorem}[box theorem]\label{thm:box}
  Let $x\in\Delta$ be such that every coordinate of $x$ is at most $0.85$ and
  $\mathcal L(x)\le3.04\cdot10^{-4}$. Then $x\in[\blo,\bhi]^6$.
\end{theorem}

\begin{proof}
  By \cref{lem:big} every coordinate is smaller than $\bhi$, and hence larger than
  $1-5\bhi=0.1506$. Suppose that the smallest coordinate $s$ is smaller than $\blo$, and let
  $y_0,\dots,y_4$ be the other coordinates, indexed as above. Every $y_k$ is at least $s$, so
  \[
    \mathcal L(x)\ge\sum_ky_k\,(g_k)_+\ge s\sum_kg_k,
  \]
  where $g_k$ is the bracket of $\mathcal L$ at the cell of size $y_k$. Every pair of indices lies in
  two edges of $\Hsix$, so $\sum_c\theta_c(x)=4\sum_{j<k}x_jx_k=2\bigl(1-\sum_cx_c^2\bigr)$; and
  $\theta=2S(y)$ at the cell of size $s$. Therefore
  \[
    \sum_kg_k=\frac{10}7-2\bigl(1-s^2-|y|^2\bigr)+2S(y)-\Uprem|y|^2
    =-\frac47+2s^2+(2-\Uprem)|y|^2+2S(y).
  \]
  Put $u:=\frac{1-s}5$ and $z:=y-u\mathbf 1$, so that $\sum_kz_k=0$, $|y|^2=5u^2+|z|^2$ and
  $S(y)=5u^2+S(z)$. Then
  \[
    \sum_kg_k=-\frac47+2s^2+\frac{4-\Uprem}5(1-s)^2+(2-\Uprem)|z|^2+2S(z).
  \]
  By \cref{lem:cycle}\ref{it:spec} and $2-\Uprem>1.7>\frac{1+\sqrt5}2$, the last two terms have a
  nonnegative sum. Hence $\mathcal L(x)\ge F_3(s)$ with $0.1506<s<\blo$, and
  $F_3(s)>3.048\cdot10^{-4}$ by \cref{lem:F-values}\ref{it:F3}. This contradicts
  $\mathcal L(x)\le3.04\cdot10^{-4}$.
\end{proof}

\begin{remark}\label{rem:shell}
  The hypothesis on the largest coordinate cannot be dropped: for the point $x$ with $x_c=1$ for
  one $c$ we have $\mathcal L(x)=0$, since $\frac27-\Uprem<0$. It corresponds to the partition with
  all vertices in one cell, which has no extra edges. Nor can $0.85$ be replaced by an arbitrary
  number smaller than $1$: for $x=(0.9997,\,0.0003,\,0,\,0,\,0,\,0)$ we have
  $\mathcal L(x)<2.5\cdot10^{-4}$.
\end{remark}

\begin{corollary}[few extra edges force the box]\label{cor:box}
  There is $n_1$ such that for every extremal $3$-graph $G$ on $n\ge n_1$ vertices the following
  holds. If a partition $P$ of $V(G)$ satisfies $d^+(P)\le\bgood$ and every cell of $P$ has at most
  $0.85\,n$ vertices, then $P$ is in the box.
\end{corollary}

\begin{proof}
  Let $n_1$ be such that $\varepsilon_n\le4\cdot10^{-6}$ for $n\ge n_1$, with $\varepsilon_n$ as in
  \cref{lem:cell-lower}. Then $\mathcal L(x(P))\le\bgood+\varepsilon_n\le3.04\cdot10^{-4}$, and
  \cref{thm:box} applies.
\end{proof}

\subsection{Descending paths}\label{sec:good-path}

Let $G$ be a $3$-graph. A \emph{descending path} from a partition $Q_0$ of $V(G)$ is a sequence of
partitions $Q_0,Q_1,\dots,Q_T$ in which $Q_{t+1}$ arises from $Q_t$ by moving one vertex to another
cell so that $|E^+|$ strictly decreases, and in which $Q_T$ is locally minimal. Since $|E^+|$ is a
nonnegative integer, every sequence of such moves is finite, so descending paths exist from every
partition, and $d^+(Q_t)\le d^+(Q_0)$ for all $t$.

\begin{lemma}[path lemma]\label{lem:path}
  There is $n_2$ such that for every extremal $3$-graph $G$ on $n\ge n_2$ vertices the following
  holds. If a partition $Q_0$ of $V(G)$ satisfies $d^+(Q_0)\le\bgood$ and every cell of $Q_0$ has at
  most $0.85\,n$ vertices, then every partition on every descending path from $Q_0$ is in the box.
\end{lemma}

\begin{proof}
  Let $n_2\ge n_1$ be such that $\bhi+\frac1{n_2}\le0.85$. We show by induction on $t$ that $Q_t$ is
  in the box. For $t=0$ this is \cref{cor:box}. If $Q_t$ is in the box, then every cell of
  $Q_{t+1}$ has at most $\bhi n+1\le0.85\,n$ vertices, and $d^+(Q_{t+1})\le\bgood$, so
  \cref{cor:box} applies to $Q_{t+1}$.
\end{proof}

\subsection{A reference copy of \texorpdfstring{$\Hsix$}{H6}}\label{sec:good-copy}

Let $G$ be a $\Km$-free $3$-graph on $n$ vertices. A \emph{reference copy} is a sequence
$Z=(z_0,\dots,z_5)$ of distinct vertices such that $z_iz_jz_k\in E(G)$ if and only if
$ijk\in E(\Hsix)$; in other words, an embedding of the type $\Hsix$ in $G$, where we regard $\Hsix$
as a type of size six whose labels are $0,\dots,5$ instead of $1,\dots,6$. Fix a reference copy
$Z$.

\begin{definition}\label{def:fits}
  A vertex $v\notin Z$ \emph{fits the index $i$} if for all $j\ne k$,
  \[
    vz_jz_k\in E(G)\iff i\notin\{j,k\}\text{ and }ijk\in E(\Hsix).
  \]
  Let $C_i$ be the set of vertices that fit $i$, and let $V_{\mathrm{rem}}$ be the set of all
  vertices outside $C_0\cup\dots\cup C_5$, the \emph{remaining vertices}; it contains the vertices of
  $Z$. A pair $vw$ with $v\in C_i$, $w\in C_j$ and $i\ne j$ is \emph{clean} if for every index $l$,
  \[
    vwz_l\in E(G)\iff l\notin\{i,j\}\text{ and }ijl\in E(\Hsix),
  \]
  and \emph{dirty} otherwise. Let $D$ be the set of dirty pairs. We put
  \[
    \gamma_i:=\frac{|C_i|}n,\qquad\grem:=\frac{|V_{\mathrm{rem}}|}n,\qquad p_D:=\frac{2|D|}{n^2},
    \qquad\Psi(Z):=p_D+\frac{25}{64}\,\grem .
  \]
\end{definition}

So $v$ fits $i$ if it is related to the reference copy as a vertex in the cell of $z_i$ of a
blow-up would be. The sets $C_i$ are pairwise disjoint: for $i\ne j$ take $k$ with
$ijk\in E(\Hsix)$; a vertex that fits $i$ has $vz_iz_k\notin E(G)$, and a vertex that fits $j$ has
$vz_iz_k\in E(G)$. Whether a vertex fits some index, and whether a pair is dirty, depends only on
the set $\{z_0,\dots,z_5\}$ and not on the labeling, because the definitions are invariant under
$\Aut(\Hsix)$.

We now define an element of $\cA^{\Hsix}$ whose density bounds $\Psi(Z)$ from above, up to a small
error. Let
$\eta_1$ be the sum of all $F\in\cF^{\Hsix}_7$ whose unlabeled vertex fits no index. Call an
$\Hsix$-flag $F$ with eight vertices \emph{marked} if its two unlabeled vertices fit two different
indices and the $3$-graph of $F$ contains six vertices that induce a copy of $\Hsix$ with respect
to which the two remaining vertices fit two different indices and form a dirty pair. Let $\eta_2$ be
the sum of all marked $F\in\cF^{\Hsix}_8$, and let
\[
  \eta:=\eta_2+\frac{25}{64}\,\eta_1\in\cA^{\Hsix}.
\]
If the two unlabeled vertices of $F$ form a dirty pair with respect to the labeled copy, then $F$ is
marked. Hence, for every reference copy $Z$ in a $3$-graph $G$ on $n\ge8$ vertices,
\[
  p\bigl(\eta_1;(G,Z)\bigr)=\frac{|V_{\mathrm{rem}}|-6}{n-6}\ge\grem-\frac6n,\qquad
  p\bigl(\eta_2;(G,Z)\bigr)\ge\frac{|D|}{\binom{n-6}2}\ge p_D,
\]
and therefore
\begin{equation}\label{eq:Psi-eta}
  \Psi(Z)\le p\bigl(\eta;(G,Z)\bigr)+\frac3n .
\end{equation}

\begin{theorem}[the $\Hsix$ certificate; computer check]\label{thm:h6cert}
  Let $\RH:=\RHexact$. There is a rational number $\vartheta<-1.4\cdot10^{-8}$ such that for the
  limit $\phi$ of every convergent extremal sequence,
  \[
    \phi\bigl(12\,\dbr{\eta}_{\Hsix}-\RH\,\Hsix\bigr)\le\vartheta ,
  \]
  where $\Hsix$ also denotes the element of $\cF^0_6$.
\end{theorem}

\begin{proof}
  The certificate consists of the following data.
  \begin{itemize}
    \item A number $\nu\ge0$, and numbers $\mu_{f,f'}$, $\beta_{\tau,F}\ge0$ and
      $\delta^\pm_f\ge0$ as in \cref{def:start-cert}, with $24$ pairs $(\tau,F)$.
    \item Positive semidefinite matrices $Q_b$ for the $22$ pairs $b=(\sigma,\ell)$ of
      \cref{tab:blocks}.
    \item For each of $18$ further types $\sigma$, a list $x'_\sigma$ of $\sigma$-flags with
      $\ell=\frac12(|\sigma|+8)$ vertices and a positive semidefinite matrix $Q'_\sigma$ of the
      same size. Three of these types have size four, with flags on six vertices, and fifteen have
      size six, with flags on seven vertices; one of the latter is $\Hsix$. The list $x'_\sigma$
      need not contain all $\sigma$-flags with $\ell$ vertices.
    \item Finitely many \emph{degree rows on eight vertices}, each with a multiplier
      $\lambda\ge0$. These are elements
      \[
        \dbr{f\,(\delta_i-\tfrac27)}_\sigma\qquad\text{and}\qquad\dbr{f\,(\Uprem-\delta_i)}_\sigma
      \]
      as in \ref{it:E-degree} of \cref{prop:extremal-limit}, where $\sigma$ is one of the three
      types of size four and $f$ is a flag of the list $x'_\sigma$, and elements
      $\dbr{\delta_i-\tfrac27}_\sigma$, where $\sigma$ is one of the fifteen types of size six. All
      of them live on eight vertices.
  \end{itemize}
  Let $X\in\cA^0$ be the sum of
  \[
    12\,\dbr{\eta}_{\Hsix}-\RH\,\Hsix,\qquad\nu\,(\rho-\tfrac27),\qquad
    \sum\mu_{f,f'}K_{f,f'}+\sum\beta_{\tau,F}H_{\tau,F}(\Uprem)
    +\sum_f\bigl(\delta^-_fD^-_f+\delta^+_fD^+_f(\Uprem)\bigr),
  \]
  of the degree rows on eight vertices with their multipliers, and of the squares
  $\dbr{x_b^{\mathsf T}Q_bx_b}_{\sigma_b}$ and
  $\dbr{{x'_\sigma}^{\mathsf T}Q'_\sigma x'_\sigma}_{\sigma}$. Let
  $X=\sum_{J\in\cF^0_8}c_J\,J$ be its expansion on eight vertices. The computer check, described in
  \cref{app:h6}, establishes in exact rational arithmetic that
  \[
    c_J\le\vartheta\qquad\text{for every }J\in\cF^0_8,
  \]
  with $\vartheta=-1.40279\ldots\cdot10^{-8}$ given exactly in \cref{app:h6}.

  Now let $\phi$ be the limit of a convergent extremal sequence. By \cref{rem:premise} we may use
  \cref{prop:extremal-limit,lem:rows7} with $\pi'=\Uprem$. Thus $\phi(\rho-\frac27)=\tstar\ge0$, the
  rows $K_{f,f'}$ vanish at $\phi$, and all other rows and all squares are nonnegative at $\phi$.
  Since $\phi(J)\ge0$ and $\sum_{J\in\cF^0_8}\phi(J)=1$,
  \[
    \phi\bigl(12\,\dbr{\eta}_{\Hsix}-\RH\,\Hsix\bigr)\le\phi(X)=\sum_Jc_J\,\phi(J)\le\vartheta.
    \qedhere
  \]
\end{proof}

\begin{lemma}[choosing the reference copy]\label{lem:choice}
  Let $(G_n)_{n\in N}$ be an extremal sequence. For all sufficiently large $n\in N$, the $3$-graph
  $G_n$ has a reference copy $Z$ with
  \[
    \Psi(Z)<\RH,\qquad\text{so that}\qquad p_D<\RH\quad\text{and}\quad
    \grem<\tfrac{64}{25}\RH<4.87\cdot10^{-4}.
  \]
\end{lemma}

\begin{proof}
  Let $g:=12\,\dbr{\eta}_{\Hsix}-\RH\,\Hsix$, and let $\vartheta<0$ be the number of
  \cref{thm:h6cert}. We claim that $p(g;G_n)\le\vartheta/2$ for all sufficiently
  large $n\in N$. Otherwise there is an infinite set $N'\subseteq N$ with $p(g;G_n)>\vartheta/2$ for
  $n\in N'$; a convergent subsequence of $(G_n)_{n\in N'}$ has a limit $\phi$ with
  $\phi(g)\ge\vartheta/2>\vartheta$, which contradicts \cref{thm:h6cert}.

  A uniformly random injective map $\theta\colon\{0,\dots,5\}\to V(G_n)$ is a reference copy with
  probability $\frac{60}{720}\,p(\Hsix;G_n)$, because $|\Aut(\Hsix)|=60$. By
  \cref{lem:finite}\ref{it:avg},
  \[
    12\,p\bigl(\dbr{\eta}_{\Hsix};G_n\bigr)=p(\Hsix;G_n)\cdot\E_Z\bigl[p(\eta;(G_n,Z))\bigr],
  \]
  where $\E_Z$ is the mean over all reference copies $Z$ (and the right side is $0$ if there is
  none). Hence, for large $n$,
  \[
    p(\Hsix;G_n)\Bigl(\E_Z\bigl[p(\eta;(G_n,Z))\bigr]-\RH\Bigr)\le\frac\vartheta2<0 .
  \]
  So $p(\Hsix;G_n)>0$, and since $p(\Hsix;G_n)\le1$, some reference copy $Z$ has
  $p(\eta;(G_n,Z))\le\RH-|\vartheta|/2$. By \eqref{eq:Psi-eta},
  $\Psi(Z)\le\RH-|\vartheta|/2+3/n<\RH$ for large $n$.
  Both terms of $\Psi$ are nonnegative, which gives the bounds on $p_D$ and $\grem$.
\end{proof}

\subsection{The first partition}\label{sec:good-P0}

Let $(G_n)_{n\in N}$ be an extremal sequence, and for every sufficiently large $n\in N$ fix a
reference copy $Z$ of $G_n$ as in \cref{lem:choice}. We construct a partition $P_0$ of $V(G_n)$. Put
the vertices of $C_i$ into the cell $X_i$; they are not moved during the construction. Put every
remaining vertex into an arbitrary cell. Then, as long as some remaining vertex $v$ does not lie in a
cell minimizing $d^+(v;\cdot)$, move it to a cell that does. By \eqref{eq:move} every move decreases
$|E^+|$, so the process stops. Let $P_0=(X_0,\dots,X_5)$ be the resulting partition. In $P_0$ every
remaining vertex lies in a cell that minimizes $d^+(v;\cdot)$. Let
\[
  \xi:=\max_{v\in V_{\mathrm{rem}}}d^+(v).
\]

\begin{lemma}\label{lem:P0-extra}
  If $\gamma_c\le\bar\gamma$ for every $c$, then
  \[
    d^+(P_0)\le\min(3,9\bar\gamma)\,p_D+3\,\xi\,\grem
    \le\max\Bigl(\min(3,9\bar\gamma),\ \tfrac{64}{25}\cdot3\,\xi\Bigr)\RH .
  \]
\end{lemma}

\begin{proof}
  For distinct indices $i,j$ let $\tau(i,j)$ be the set of the two indices $l$ with
  $ijl\in E(\Hsix)$ (\cref{prop:h6}\ref{it:h6-pairs}) and let $\bar\tau(i,j)$ be the set of the two
  other indices outside $\{i,j\}$.

  We first consider the extra edges of $P_0$ without remaining vertices. They are of two kinds.
  \begin{itemize}
    \item Let $vv'w\in E(G_n)$ with $v,v'\in C_i$ and $w\in C_j$, $i\ne j$. If $vw$ and $v'w$ were
      both clean, then for $l\in\tau(i,j)$ the triples $vwz_l$ and $v'wz_l$ would be edges, and
      $\{v,v',w,z_l\}$ would span three edges. So one of $vw$, $v'w$ is dirty.
    \item Let $vwy\in E(G_n)$ with $v\in C_i$, $w\in C_j$, $y\in C_k$, where $i,j,k$ are distinct
      and $ijk\notin E(\Hsix)$. Suppose that two of the three pairs are clean, say $vw$ and $vy$.
      Since $k\notin\tau(i,j)$ and $j\notin\tau(i,k)$, both $\tau(i,j)$ and $\tau(i,k)$ are
      two-element subsets of the three indices outside $\{i,j,k\}$, so they have a common element
      $l$. Then $vwz_l$ and $vyz_l$ are edges and $\{v,w,y,z_l\}$ spans three edges. So at least
      two of the three pairs are dirty.
  \end{itemize}
  For a dirty pair $vw$ with $v\in C_i$, $w\in C_j$ let $m_1(vw)$ be the number of
  $y\in C_i\cup C_j$ with $vwy\in E(G_n)$ and $m_2(vw)$ the number of
  $y\in\bigcup_{l\in\bar\tau(i,j)}C_l$ with $vwy\in E(G_n)$. An edge of the first kind is counted in
  $m_1$ of one of its dirty pairs, and an edge of the second kind is counted in $m_2$ of each of its
  at least two dirty pairs, because its third vertex lies in $C_k$ with $k\in\bar\tau(i,j)$. So the
  number of these edges is at most $\sum_{vw\in D}\bigl(m_1(vw)+\frac12m_2(vw)\bigr)$. Moreover
  $m_1(vw)+\frac12m_2(vw)\le n\sum_ca_c\gamma_c$, where $a_c=1$ for $c\in\{i,j\}$, $a_c=\frac12$
  for $c\in\bar\tau(i,j)$ and $a_c=0$ otherwise. As $a_c\le1$, $\sum_c\gamma_c\le1$ and
  $\sum_ca_c=3$, we get $\sum_ca_c\gamma_c\le\min(1,3\bar\gamma)$. With $|D|=p_Dn^2/2$, these edges
  contribute at most $\frac6{n^3}\cdot\frac{p_Dn^2}2\cdot n\min(1,3\bar\gamma)=\min(3,9\bar\gamma)\,p_D$
  to $d^+(P_0)$.

  Every other extra edge contains a remaining vertex, and their number is at most
  $\sum_{v\in V_{\mathrm{rem}}}d^+(v)\binom{n-1}2\le\grem n\cdot\xi\,n^2/2$. They contribute at most
  $3\,\xi\,\grem$ to $d^+(P_0)$.

  For the second inequality write $\alpha:=\min(3,9\bar\gamma)$; then
  $\alpha\,p_D+3\xi\grem\le\max(\alpha,\frac{64}{25}\cdot3\xi)\,\Psi(Z)$, and $\Psi(Z)<\RH$.
\end{proof}

\begin{lemma}[bounds on $\xi$]\label{lem:crude}
  There is a sequence $\varepsilon'_n\to0$ such that, with $x:=x(P_0)$,
  \[
    \xi\le\frac23\,\Uprem+\frac1{12}\sum_cx_c^2+\varepsilon'_n\qquad\text{and}\qquad
    \xi\le\frac56\,\Uprem+\varepsilon'_n .
  \]
\end{lemma}

\begin{proof}
  Let $v\in V_{\mathrm{rem}}$ and let $\mathrm{same}(v)$ be the number of pairs of $L_{G_n}(v)$ with
  both points in one cell of $P_0$, divided by $\binom{n-1}2$. The sum of $\mathrm{tp}(v;j)$ over the
  six indices $j$ counts every pair of $L_{G_n}(v)$ with points in two different cells twice, because
  two indices lie in exactly two edges of $\Hsix$, and the sum of $\mathrm{in}(v;j)$ counts the
  pairs with both points in one cell once. Summing \eqref{eq:extras-move} over $j$ gives
  \[
    \sum_{j=0}^5d^+(v;j)=6\,d(v)-2\bigl(d(v)-\mathrm{same}(v)\bigr)-\mathrm{same}(v)
    =4\,d(v)+\mathrm{same}(v).
  \]
  The cell of $v$ minimizes $d^+(v;\cdot)$, so $d^+(v)$ is at most the mean of these six numbers:
  \[
    d^+(v)\le\frac23\,d(v)+\frac16\,\mathrm{same}(v).
  \]
  By \cref{lem:degree} and $\pi\le\Uprem$, $d(v)\le\Uprem+(t_n-\pi)+\frac2{n-1}$. The link of $v$ is
  triangle-free (\cref{lem:trianglefree}), so by Mantel's theorem \cite{Mantel1907} it has at most
  $|X_c|^2/4$ pairs inside each cell $X_c$; hence $\mathrm{same}(v)\le\frac12\sum_cx_c^2+O(1/n)$.
  This gives the first bound, and the second follows from $\mathrm{same}(v)\le d(v)$.
\end{proof}

\begin{proposition}[the first bound]\label{prop:b0}
  For all sufficiently large $n\in N$, $d^+(P_0)\le\bzero:=3\RH=\bzeroexact$.
\end{proposition}

\begin{proof}
  Apply \cref{lem:P0-extra} with $\bar\gamma=1$. By \cref{lem:crude},
  $\frac{64}{25}\cdot3\,\xi\le\frac{32}5\,\Uprem+8\varepsilon'_n<1.83+8\varepsilon'_n$, which is
  smaller than $3$ for large $n$.
\end{proof}

\begin{lemma}[no very large cell]\label{lem:cap}
  For all sufficiently large $n\in N$, every cell of $P_0$ has fewer than $0.85\,n$ vertices.
\end{lemma}

\begin{proof}
  Let $v,w\in C_c$ and $l\ne c$, and take $k$ with $clk\in E(\Hsix)$. Then $vz_lz_k$ and
  $wz_lz_k$ are edges, so $vwz_l$ is not an edge, because $\{v,w,z_l,z_k\}$ spans at most two edges.
  So the link of $z_l$ contains no pair inside $C_c$, and
  $d(z_l)\le1-\binom{|C_c|}2/\binom{n-1}2=1-\gamma_c^2+O(1/n)$. Together with
  $d(z_l)\ge\frac27-\frac2{n-1}$ (\cref{lem:degree}) this gives $\gamma_c^2\le\frac57+O(1/n)$, hence
  $\gamma_c<0.8452$ for large $n$. Finally $x_c\le\gamma_c+\grem<0.8452+4.87\cdot10^{-4}<0.85$ by
  \cref{lem:choice}.
\end{proof}

\begin{proposition}[the second bound]\label{prop:b1}
  For all sufficiently large $n\in N$, $d^+(P_0)\le\bgood=\bgoodexact$, and every cell of $P_0$ has
  fewer than $\scap\,n$ vertices.
\end{proposition}

\begin{proof}
  By \cref{lem:cell-lower} and \cref{prop:b0},
  $\mathcal L(x(P_0))\le\bzero+\varepsilon_n\le5.758\cdot10^{-4}$ for large $n$, since
  $\bzero=5.7\cdot10^{-4}$. By \cref{lem:cap,lem:big}, every cell of $P_0$ has fewer than
  $\scap\,n$ vertices. So $\gamma_c<\scap$ for every $c$ and $\sum_cx_c^2\le\max_cx_c<\scap$.
  \Cref{lem:crude} gives $\xi\le\frac23\Uprem+\frac{\scap}{12}+\varepsilon'_n$, and
  \cref{lem:P0-extra} with $\bar\gamma=\scap$ gives
  \[
    d^+(P_0)\le\max\Bigl(9\,\scap,\ \tfrac{64}{25}\cdot3\bigl(\tfrac23\Uprem+\tfrac{\scap}{12}\bigr)
    \Bigr)\RH+8\,\varepsilon'_n\RH .
  \]
  The two numbers in the maximum are $1.55502$ and $1.573487\ldots$, so the first term on the right
  is smaller than $2.9897\cdot10^{-4}$, and the right-hand side is at most $3\cdot10^{-4}$ for large
  $n$.
\end{proof}

The weight $\frac{25}{64}$ in $\Psi$ was chosen so that the two numbers in the last maximum are close
to each other.

\subsection{Proof of \texorpdfstring{\cref{thm:good}}{the theorem on good
partitions}}\label{sec:good-proof}

Suppose that the theorem fails. Then there is an extremal sequence $(G_n)_{n\in N}$ such that no
$G_n$ has a good partition. For large $n\in N$ let $P_0$ be the partition of
\cref{sec:good-P0}. By \cref{prop:b1,lem:cap}, $d^+(P_0)\le\bgood$ and every cell of $P_0$ has at
most $0.85\,n$ vertices. Let $\Ploc$ be the last partition of a descending path from $P_0$. By
\cref{lem:path} it is in the box; moreover $d^+(\Ploc)\le d^+(P_0)\le\bgood$, and $\Ploc$ is
locally minimal by the definition of a descending path. So $\Ploc$ is a good partition of $G_n$, a
contradiction. \qed

\begin{remark}\label{rem:good-margins}
  The comparisons of \cref{lem:F-values} and of \cref{prop:b0,prop:b1} are between rational
  numbers and were evaluated in exact arithmetic; a script that repeats them will be released with
  the data (\cref{app:availability}).
\end{remark}

\section{Counting edges: the lower bound
\texorpdfstring{$\frac16\tstar\le\Lambda(\obj)$}{}}\label{sec:counting}

By \eqref{eq:edge-count} the edges of a $3$-graph with a partition are the template triples that
are edges, the inner edges and the extra edges. The first two kinds are counted exactly by elements
of the link algebra at single vertices. In this section we bound the number of extra edges from
above by the mean over the vertices of an element $f$ of the link algebra. The bound uses only
that the $3$-graph is $\Km$-free and that the partition is in the box. Together with the exact
count it gives the following theorem, in which
\begin{equation}\label{eq:obj}
  \obj:=\tfrac16\bigl(\rtp+\rin-\tfrac27\bigr)+f\in\cA^0[\Tlinkm]^{\Dfive}
\end{equation}
and $f$ is the element defined in \eqref{eq:f-def} below.

\begin{theorem}[lower bound]\label{thm:lower}
  Let $(G_n,P_n)_{n\in N}$ be a convergent partitioned extremal sequence such that $P_n$ is in the box
  for every $n\in N$, and let $\Lambda$ be its functional \textup{(\cref{def:Lambda})}. Then
  \[
    \frac{\tstar}6\le\Lambda(\obj).
  \]
\end{theorem}

The proof is at the end of the section. The theorem is one of the two bounds for $\Lambda(\obj)$
that give \cref{thm:main}; the other is the upper bound of \cref{thm:upper}. Of the earlier
sections, this one uses \cref{sec:links} only: it needs neither the starting bound nor the other
two properties of a good partition. Besides the theorem, two things are used later: the split pairs
of \cref{sec:counting-G} with \cref{lem:G}, and the flags of \cref{sec:counting-f}, both in
\cref{sec:mean-rows}.

Throughout the section, $G$ is a $\Km$-free $3$-graph on $n$ vertices and $P=(X_0,\dots,X_5)$ is a
partition of $V(G)$.

\subsection{Split pairs and missing completions}\label{sec:counting-G}

A pair $xy$ of vertices is a \emph{split pair} if $c(x)\ne c(y)$. For two different indices $i,j$
let $\tau(i,j)$ be the set of the two indices $k$ for which $\{i,j,k\}$ is an edge of $\Hsix$
(\cref{prop:h6}\ref{it:h6-pairs}). For a split pair $p=xy$ let
\[
  C(p):=\bigcup_{k\in\tau(c(x),c(y))}X_k,\qquad\gamma(p):=\frac{|C(p)|}n .
\]
Thus $C(p)$ is the set of the vertices $w$ for which $p\cup\{w\}$ is a template triple. Its elements
are the \emph{completions} of $p$, and a completion $w$ is \emph{missing} if
$p\cup\{w\}\in E^-(P)$. Recall from \cref{sec:partitions} that an extra edge either \emph{meets two
cells}, with two vertices in one cell and the third in another, or \emph{meets three cells} whose
indices do not form an edge of $\Hsix$.

\begin{lemma}\label{lem:G}
  Let $e$ be an extra edge.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:G-two} Suppose that $e=uu'y$ meets two cells, with $c(u)=c(u')\ne c(y)$. Then
      $C(uy)=C(u'y)$, and every vertex of this set is a missing completion of $uy$ or of $u'y$.
    \item\label{it:G-three} Suppose that $e$ meets three cells. Let $R$ be the set of the three
      indices of the cells that $e$ does not meet and let $X_R:=\bigcup_{r\in R}X_r$. Then for each
      of the three pairs $p\subset e$ the set $C(p)$ is the union of two of the three cells
      $X_r$, $r\in R$, and every vertex of $X_R$ is a missing completion of at least one of the
      three pairs.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \ref{it:G-two} Both pairs join the cells $X_{c(u)}$ and $X_{c(y)}$, so they have the same set $C$
  of completions. Let $w\in C$. If both template triples $uyw$ and $u'yw$ were edges of $G$, then
  $\{u,u',y,w\}$ would span the three edges $uu'y$, $uyw$, $u'yw$, a copy of $\Km$. So one of the two
  triples is missing.

  \ref{it:G-three} Write $e=x_1x_2x_3$ with $x_a\in X_{i_a}$, so that $\{i_1,i_2,i_3\}$ is not an
  edge of $\Hsix$. Let $a\ne b$. The set $\tau(i_a,i_b)$ contains neither $i_a$ nor $i_b$, and it does
  not contain the third index of $e$, because $\{i_1,i_2,i_3\}$ is not an edge. Hence
  $\tau(i_a,i_b)\subseteq R$, which proves the statement on $C(x_ax_b)$. Let $r\in R$. The four
  indices $i_1,i_2,i_3,r$ span exactly two edges of $\Hsix$ (\cref{prop:h6}\ref{it:h6-four}), and
  $\{i_1,i_2,i_3\}$ is not one of them, so both contain $r$. Therefore $r$ lies in exactly two of
  the three sets $\tau(i_a,i_b)$. Now let $w\in X_r$, and let $p_1,p_2\subset e$ be the two pairs
  of which $w$ is a completion. If both template triples $p_1\cup\{w\}$ and $p_2\cup\{w\}$ were
  edges of $G$, then $e\cup\{w\}$ would span three edges. So $w$ is a missing completion of $p_1$ or
  of $p_2$.
\end{proof}

For an extra edge $e$ let $\mathcal N(e)$ be the set of the pairs $(p,w)$, where $p\subset e$ is a
split pair and $w$ is a missing completion of $p$. Let
\[
  \zeta:=\frac{2\bhi}{2\bhi+\blo}=\frac{33976}{50321},
\]
and put $\zeta(e):=1$ if $e$ meets two cells and $\zeta(e):=\zeta$ if $e$ meets three cells.

\begin{corollary}\label{cor:weights}
  Let $P$ be in the box. Then for every extra edge $e$,
  \[
    \zeta(e)\sum_{(p,w)\in\mathcal N(e)}\frac1{|C(p)|}\ge1 .
  \]
\end{corollary}

\begin{proof}
  If $e$ meets two cells, then by \cref{lem:G}\ref{it:G-two} its two split pairs have the same set
  $C$ of completions and $|\mathcal N(e)|\ge|C|$, so the sum is at least $|C|\cdot\frac1{|C|}=1$.
  Let $e$ meet three cells. By \cref{lem:G}\ref{it:G-three}, for every $w\in X_R$ there is a pair
  $(p,w)\in\mathcal N(e)$, and for each of them $|X_R|=|C(p)|+|X_q|$, where $X_q$ is the third cell
  of $X_R$. Since $|C(p)|\le2\bhi n$ and $|X_q|\ge\blo n$, and since $g/(g+s)$ is increasing in $g$
  and decreasing in $s$, we get $|C(p)|\le\zeta\,|X_R|$. So the sum is at least
  $|X_R|\cdot\frac1{\zeta|X_R|}=\frac1\zeta$.
\end{proof}

The weights $1/|C(p)|=1/(n\,\gamma(p))$ are not polynomials in $\gamma(p)$, and therefore not
densities of an element of a flag algebra. We replace them by a linear bound.

\begin{lemma}[chord bound]\label{lem:chord}
  Let
  \[
    a_0:=\frac1{2\blo}+\frac1{2\bhi},\qquad a_1:=\frac1{4\blo\bhi}.
  \]
  Then $\dfrac1\gamma\le a_0-a_1\gamma$ for every $\gamma\in[2\blo,2\bhi]$.
\end{lemma}

\begin{proof}
  $\displaystyle(a_0-a_1\gamma)-\frac1\gamma=\frac{(\gamma-2\blo)(2\bhi-\gamma)}{4\blo\bhi\,\gamma}\ge0$.
\end{proof}

If $P$ is in the box, then $\gamma(p)\in[2\blo,2\bhi]$ for every split pair $p$, because $C(p)$ is
the union of two cells. Summing \cref{cor:weights} over the extra edges and inserting
\cref{lem:chord}, we obtain for every partition $P$ in the box
\begin{equation}\label{eq:Eplus-linear}
  |E^+(P)|\le\frac1n\sum_{e\in E^+(P)}\zeta(e)\sum_{(p,w)\in\mathcal N(e)}
  \bigl(a_0-a_1\gamma(p)\bigr).
\end{equation}

\subsection{The element \texorpdfstring{$f$}{f}}\label{sec:counting-f}

For $j\in\{1,\dots,5\}$ let $\kappa_j$ be the type of $\Tlinkm$ of size one whose point has color
$j$. A $\kappa_j$-flag with two points is determined by the color $k$ of its unlabeled point and by
whether its two points are related by $L$. We define the following elements of
$\cA^{\kappa_j}[\Tlinkm]$, each a sum of such flags. Recall that $\{0,j,k\}$ is an edge of $\Hsix$
exactly when $j$ and $k$ are adjacent on the pentagon.
\begin{center}
  \small
  \begin{tabular}{@{}lll@{}}
    \toprule
    element & color $k$ of the unlabeled point & relation $L$\\
    \midrule
    $\Gamma_j$ & adjacent to $j$ & any\\
    $\Gamma^-_j$ & adjacent to $j$ & does not hold\\
    $A_j$ & $0$ & holds\\
    $B_j$ & different from $0$ and $j$, not adjacent to $j$ & holds\\
    $S_j$ & $j$ & holds\\
    \bottomrule
  \end{tabular}
\end{center}
With the constants $\zeta$, $a_0$, $a_1$ defined above let
\begin{equation}\label{eq:f-def}
  f:=\sum_{j=1}^5\dbr{\Gamma^-_j\,\bigl(A_j+\tfrac\zeta2\,B_j\bigr)\,
  \bigl(a_0-a_1\Gamma_j\bigr)}_{\kappa_j}\in\cA^0[\Tlinkm].
\end{equation}
The element $f$ lives on four points. An element $g\in\Dfive$ fixes the color $0$ and preserves
adjacency on the pentagon, so it maps the type $\kappa_j$ to $\kappa_{g(j)}$ and the elements
$\Gamma_j,\Gamma^-_j,A_j,B_j,S_j$ to the elements with index $g(j)$. Hence $g$ permutes the five
summands of \eqref{eq:f-def}, and $f$ is invariant. The elements $\rtp$ and $\rin$ are invariant as
well, so $\obj$ is an invariant element of $\cA^0[\Tlinkm]$ living on four points. The elements
$S_j$ are not used in this section; they enter in \cref{sec:mean-rows}.

We record what these elements mean in a link structure. Let $v\in X_c$, let $y$ be a point of $M_v$
of color $j\ne0$, and let $x$ be a third point, of color $k$. Then $vy$ is a split pair. Since
$\alpha_c$ is an automorphism of $\Hsix$ that maps $c$ to $0$, the triple $vyx$ is a template triple
if and only if $\{0,j,k\}$ is an edge of $\Hsix$. Hence the flag that $M^-_v$ induces on $\{y,x\}$,
with $y$ labeled, is a summand of
\begin{equation}\label{eq:flag-meaning}
  \begin{aligned}
    &\Gamma_j &&\text{if and only if } x\in C(vy),\\
    &\Gamma^-_j &&\text{if and only if } x\text{ is a missing completion of }vy,\\
    &A_j &&\text{if and only if } vyx\text{ is an extra edge and }x\in X_c,\\
    &B_j &&\text{if and only if } vyx\text{ is an extra edge that meets three cells},\\
    &S_j &&\text{if and only if } vyx\text{ is an extra edge and }x\in X_{c(y)}.
  \end{aligned}
\end{equation}

\begin{proposition}\label{prop:extra-bound}
  There is an absolute constant $C$ such that for every $\Km$-free $3$-graph $G$ on $n$ vertices and
  every partition $P$ of $V(G)$ in the box,
  \[
    \frac{|E^+(P)|}{n^3}\le\E_v\,f(v)+\frac Cn .
  \]
\end{proposition}

\begin{proof}
  We rewrite the right-hand side of \eqref{eq:Eplus-linear} as a sum over the vertices. Consider
  the term of an extra edge $e$ and a pair $(p,w)\in\mathcal N(e)$, and let $z$ be the vertex of $e$
  outside $p$. If $e$ meets two cells, then exactly one vertex of the split pair $p$ lies in the
  cell of $z$, and we assign the term to this vertex. If $e$ meets three cells, we assign half of the
  term to each of the two vertices of $p$. Then the terms assigned to a vertex $v$ add up to
  \begin{multline*}
    T_v:=\sum_{(y,w,z)}\mathbf 1[vyw\in E^-(P)]\;\mathbf 1[vyz\in E^+(P)]\\
    \cdot\Bigl(\mathbf 1[c(z)=c(v)]+\frac\zeta2\,\mathbf 1[c(z)\notin\{c(v),c(y)\}]\Bigr)
    \bigl(a_0-a_1\gamma(vy)\bigr),
  \end{multline*}
  where the sum is over the ordered triples $(y,w,z)$ of distinct vertices other than $v$ with
  $c(y)\ne c(v)$, so that $vy$ is a split pair and $\gamma(vy)$ is defined. Indeed, a nonzero
  term has $p=vy$, a missing completion $w$ of $p$, and the extra edge $e=vyz$; if $c(z)=c(v)$ the
  edge meets two cells and the term is assigned to $v$, if $c(z)=c(y)$ it is assigned to $y$ and
  does not appear in $T_v$, and otherwise $e$ meets three cells. So \eqref{eq:Eplus-linear} reads
  \begin{equation}\label{eq:Eplus-T}
    |E^+(P)|\le\frac1n\sum_vT_v .
  \end{equation}

  Fix a vertex $v$ and let $N:=n-1$ be the number of points of $M_v$. For a point $y$ of color
  $j\ne0$ let $\theta_y:=(M^-_v,y)$, a $\kappa_j$-flag with $N$ points. By \eqref{eq:flag-meaning},
  the number of vertices $w$ with $vyw\in E^-(P)$ is $(N-1)\,p(\Gamma^-_j;\theta_y)$, the sum over
  $z$ of the factor in large parentheses, restricted to $vyz\in E^+(P)$, is
  $(N-1)\,p(A_j+\frac\zeta2B_j;\theta_y)$, and $|C(vy)|=(N-1)\,p(\Gamma_j;\theta_y)$. No term of
  $T_v$ has $w=z$, since $vyw$ is not an edge and $vyz$ is an edge, and no term has a point $y$ of
  color $0$. Therefore
  \[
    T_v=(N-1)^2\sum_{y}p(\Gamma^-_j;\theta_y)\;p\bigl(A_j+\tfrac\zeta2B_j;\theta_y\bigr)
    \Bigl(a_0-a_1\,\frac{N-1}n\,p(\Gamma_j;\theta_y)\Bigr),
  \]
  where $y$ ranges over the points of $M_v$ whose color $j=j(y)$ is not $0$. By
  \cref{lem:finite}\ref{it:prod}, applied twice, and since all densities lie in $[0,1]$, the
  summand of $y$ differs from
  \[
    p\Bigl(\Gamma^-_j\bigl(A_j+\tfrac\zeta2B_j\bigr)\bigl(a_0-a_1\Gamma_j\bigr);\theta_y\Bigr)
  \]
  by at most $C_1/n$, where $C_1$ depends only on $\blo$ and $\bhi$. By
  \cref{lem:finite}\ref{it:avg}, the mean of the last expression over all points $y$ of $M_v$, with
  the value $0$ at the points of color $0$, is $f(v)$. Hence
  \[
    \Bigl|\frac{T_v}{N(N-1)^2}-f(v)\Bigr|\le\frac{C_1}n .
  \]
  The values $f(v)$ are bounded by a constant, and $N(N-1)^2/n^3=1+O(1/n)$, so
  $|T_v/n^3-f(v)|\le C/n$. Dividing \eqref{eq:Eplus-T} by $n^3$ gives the claim.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:lower}}{the lower bound}}\label{sec:counting-proof}

Let $n\in N$ and write $G=G_n$, $P=P_n$. By \cref{tab:elements}, the number of pairs $(v,e)$ of a
vertex $v$ and an edge $e\ni v$ that is a template triple or an inner triple is
$\sum_v(\rtp+\rin)(v)\binom{n-1}2$. Every such edge is counted at its three vertices, and
$n\binom{n-1}2=3\binom n3$, so
\[
  |\cT(P)|-|E^-(P)|+\sum_{c=0}^5e(G[X_c])=\binom n3\,\E_v\,(\rtp+\rin)(v).
\]
With \eqref{eq:edge-count} and $e(G)=t_n\binom n3$ this gives
\[
  \bigl(t_n-\tfrac27\bigr)\binom n3
  =\binom n3\,\E_v\bigl(\rtp+\rin-\tfrac27\bigr)(v)+|E^+(P)| .
\]
We divide by $n^3$ and apply \cref{prop:extra-bound}, which is possible because $P$ is in the box:
\[
  \frac{\binom n3}{n^3}\bigl(t_n-\tfrac27\bigr)
  \le\frac{\binom n3}{n^3}\,\E_v\bigl(\rtp+\rin-\tfrac27\bigr)(v)+\E_v\,f(v)+\frac Cn .
\]
Now let $n\to\infty$ in $N$. We have $\binom n3/n^3\to\frac16$ and $t_n\to\pi$, and by
\cref{lem:Lambda}\ref{it:Lam-mean} the two means converge to
$\Lambda(\rtp+\rin-\frac27)$ and to $\Lambda(f)$. Hence
$\frac16(\pi-\frac27)\le\frac16\Lambda(\rtp+\rin-\frac27)+\Lambda(f)=\Lambda(\obj)$. \qed

\begin{remark}\label{rem:lower-mean}
  \Cref{prop:extra-bound} says that $f-\frac16d^+$ is nonnegative in the mean over the vertices, up
  to $O(1/n)$. It is not nonnegative at every vertex: if all pairs of the link of $v$ join two points
  of the same color $j\ne0$, then $d^+(v)$ can be positive while $f(v)=0$, since neither $A_j$ nor
  $B_j$ counts such a pair.
\end{remark}

\section{Inequalities at every vertex of a good partition}\label{sec:vertex}

This section proves inequalities that hold at every single vertex $v$ of a good partition of an
extremal $3$-graph. Its main result is an explicit bound on the density $d^-(v)$ of the missing
triples at $v$: by \cref{cor:Vm},
\[
  \frac{d^-(v)}{2\bhi}\le0.089031+o(1)\qquad\text{for every vertex }v .
\]
The bound is read off from a certificate in the link algebra, the vertex certificate
(\cref{thm:vertex-cert}). This is an identity that expands a multiple of $d^-$, plus a nonnegative
combination of \emph{rows} and of squares, on the models with five points, and the means of the
coefficients of the expansion over the orbits of $\Dfive$ are small. A row is an element of the link algebra that is asymptotically
nonnegative at every vertex of the partitions under consideration. \Cref{sec:rows} makes this
notion precise and proves the theorem by which such an identity is read
(\cref{thm:read-vertex}). \Cref{sec:vertex-rows,sec:vertex-products} supply the rows, which come
from extremality and from the three properties of a good partition, and \cref{sec:vertex-cert}
contains the certificate.

The section uses the starting bound, through the row $B_{\mathrm{hi}}(\Uprem)$, and the
definition of a good partition; it does not use that good partitions exist (\cref{thm:good}). Its
results are used in \cref{sec:contraction}: the rows of
\cref{sec:vertex-rows,sec:vertex-products}, and the bound of \cref{cor:Vm} in the form of one more
row, are rows of the contraction certificate.

\subsection{Rows and the reading of a certificate}\label{sec:rows}

\begin{definition}[valid elements]\label{def:valid}
  A \emph{pointed partition} is a triple $(G,P,v)$ of an extremal $3$-graph $G$, a partition $P$
  of $V(G)$ and a vertex $v$. Let $\mathcal W$ be a class of pointed partitions. An element
  $r\in\cA^0[\Tlink]$ is \emph{valid on
  $\mathcal W$} if there is a sequence $\varepsilon_n\to0$ such that
  \[
    p(r;M_v^\alpha)\ge-\varepsilon_n
  \]
  for every $(G,P,v)\in\mathcal W$ with $|V(G)|=n$ and every automorphism $\alpha$ of $\Hsix$ with
  $\alpha(c(v))=0$, for all $n$ so large that $r$ lives on at most $n-1$ points. We also call a
  valid element a \emph{row}, and the conditions defining $\mathcal W$ its \emph{hypotheses}.
\end{definition}

The densities $p(r;M)$ of a fixed element $r$ are bounded, so it suffices to prove the inequality
for all sufficiently large $n$; the numbers $\varepsilon_n$ for the remaining $n$ are then chosen
large enough. By \eqref{eq:rename}, if $r$ is valid on $\mathcal W$ then so is $g(r)$ for every $g\in\Dfive$, and
for an invariant $r$ the condition reads $r(v)\ge-\varepsilon_n$. The class of all pointed
partitions is denoted by $\mathcal W_{\mathrm{all}}$. The classes used below are defined by
conditions on the cell sizes, on $d^+(P)$, and on the minimality of cells with respect to
$d^+(v;\cdot)$. The smallest of them is $\mathcal W_{\mathrm{good}}$, the class of the pointed
partitions $(G,P,v)$ for which $P$ is a good partition of $G$ (\cref{def:good}). A good partition
is locally minimal, so for $(G,P,v)\in\mathcal W_{\mathrm{good}}$ the cell of $v$ minimizes
$d^+(v;\cdot)$.

\begin{lemma}[products]\label{lem:weighted}
  Let $r$ be valid on $\mathcal W$ and let $s\in\cA^0[\Tlink]$ be nonnegative on flags. Then $s\,r$ is
  valid on $\mathcal W$. Every element $\dbr{x^{\mathsf T}Qx}_\sigma$, where $\sigma$ is a type of
  $\Tlink$, $x$ a vector of elements of $\cA^\sigma[\Tlink]$ and $Q$ a positive semidefinite matrix, is
  valid on $\mathcal W_{\mathrm{all}}$.
\end{lemma}

\begin{proof}
  By \cref{lem:finite}\ref{it:prod}, $p(s\,r;M)\ge p(s;M)\,p(r;M)-C/n$ for every sufficiently large
  model $M$ of $\Tlink$, with $n-1$ points, and $0\le p(s;M)\le C_s$. The second statement is
  \cref{lem:square}, applied to the models $M_v^\alpha$, which have $n-1$ points.
\end{proof}

A certificate at single vertices bounds an invariant element of $\cA^0[\Tlinkm]$ at every vertex
of a class of pointed partitions. The next theorem says how it is read. For
$J\in\cF^0_5[\Tlinkm]$ let $\omega(J)\in\Omega^-$ denote its orbit.

\begin{theorem}[reading at single vertices]\label{thm:read-vertex}
  Let $\mathcal W$ be a class of pointed partitions as in \cref{def:valid}. Let
  $\eta\in\cA^0[\Tlinkm]$ be an invariant element, let $R_1,\dots,R_K\in\cA^0[\Tlinkm]$ be valid on
  $\mathcal W$, let $s_1,\dots,s_K\in\cA^0[\Tlinkm]$ be nonnegative on flags, let
  $\lambda_1,\dots,\lambda_K\ge0$, and for $s$ in a finite index set let $\sigma_s$ be a type of
  $\Tlinkm$, $x_s$ a vector of $\sigma_s$-flags and $Q_s$ a positive semidefinite matrix. Suppose that
  all these elements live on five points, and let
  \begin{equation}\label{eq:read-identity}
    \eta+\sum_{k=1}^K\lambda_k\,s_k\,R_k+\sum_s\dbr{x_s^{\mathsf T}Q_sx_s}_{\sigma_s}
    =\sum_{J\in\cF^0_5[\Tlinkm]}c_J\,J
  \end{equation}
  be the expansion on five points. For $\omega\in\Omega^-$ let $\bar c_\omega$ be the mean of $c_J$
  over $J\in\omega$, and let $\beta$ be a real number with $\bar c_\omega\le\beta$ for every
  $\omega\in\Omega^-$. Then there is a sequence $\varepsilon_n\to0$ such that
  \[
    \eta(v)\le\beta+\varepsilon_n
  \]
  for every $(G,P,v)\in\mathcal W$ with $|V(G)|=n$.
\end{theorem}

\begin{proof}
  Apply each $g\in\Dfive$ to \eqref{eq:read-identity} and take the mean of the ten identities. The
  element $\eta$ is unchanged. The term $s_kR_k$ becomes the mean of the elements $g(s_k)\,g(R_k)$,
  where $g(R_k)$ is valid on $\mathcal W$ and $g(s_k)$ is nonnegative on flags. A square becomes a
  mean of squares, since $g$ maps $\dbr{x^{\mathsf T}Qx}_\sigma$ to
  $\dbr{g(x)^{\mathsf T}Q\,g(x)}_{g(\sigma)}$ by \eqref{eq:g-average}. On the right, the coefficient of $J$ becomes
  $\bar c_{\omega(J)}$. So we may assume that $c_J\le\beta$ for every $J$.

  Suppose that the conclusion fails. Then there are $\varepsilon>0$, an infinite set $N$ of integers
  and pointed partitions $(G_n,P_n,v_n)\in\mathcal W$ with $|V(G_n)|=n$ and
  $\eta(v_n)>\beta+\varepsilon$ for $n\in N$. By \cref{lem:limits} we may pass to a subsequence along
  which the models $M_{v_n}^-$ of $\Tlinkm$ converge; let
  $\phi\in\Hom(\cA^0[\Tlinkm],\R)$ be the limit. Then $\phi(\eta)\ge\beta+\varepsilon$. We apply $\phi$
  to \eqref{eq:read-identity}. For every $k$ we have
  $\phi(R_k)=\LimN p(R_k;M_{v_n}^-)\ge0$ because $R_k$ is valid on $\mathcal W$, and
  $\phi(s_k)\ge0$; since $\phi$ is multiplicative, $\phi(s_kR_k)=\phi(s_k)\,\phi(R_k)\ge0$. Every
  square is nonnegative at $\phi$ by \cref{lem:read}\ref{it:read-psd}. On the right-hand side
  $\phi(J)\ge0$ and $\sum_J\phi(J)=1$. Hence
  \[
    \phi(\eta)\le\sum_Jc_J\,\phi(J)\le\beta,
  \]
  a contradiction.
\end{proof}

\begin{remark}\label{rem:read-vertex}
  The passage to the limit of the links of single vertices removes all error terms from the
  reading: the products need no estimate, since $\phi$ is multiplicative, and the squares need no
  finite version. The errors enter only through the validity of the rows, which is proved on finite
  graphs and uniformly over $\mathcal W$.
\end{remark}

\subsection{Rows from extremality and from the partition}\label{sec:vertex-rows}

Each row of this subsection needs only a part of what a good partition offers. The degree rows
hold for every partition (\cref{prop:rows-B}). The row for missing triples needs few extra edges
and no small cell (\cref{prop:LM}), the cherry bound needs few extra edges (\cref{prop:cherry}),
the row $\Mx$ needs that the cell of the vertex is minimizing (\cref{prop:Mx}), and the cell size
rows need bounds on the cell sizes (\cref{prop:rows-cell}). So all of them are valid on
$\mathcal W_{\mathrm{good}}$, with the constants of \cref{def:good}.

\begin{proposition}[degree rows]\label{prop:rows-B}
  For every real number $\pi'\ge\pi$ the elements
  \[
    B_{\mathrm{lo}}:=d-\tfrac27\qquad\text{and}\qquad B_{\mathrm{hi}}(\pi'):=\pi'-d
  \]
  are valid on $\mathcal W_{\mathrm{all}}$.
\end{proposition}

\begin{proof}
  By \cref{lem:degree}, $d(v)-\frac27\ge-\frac2{n-1}$ and
  $\pi'-d(v)\ge\pi-d(v)\ge-(t_n-\pi)-\frac2{n-1}$, and $t_n\to\pi$.
\end{proof}

\begin{proposition}[same-cell comparison]\label{prop:same-cell}
  Let $G$ be an extremal $3$-graph on $n\ge4$ vertices with a partition $P$, and let $u,v$ be
  vertices of the same cell, possibly equal. Then
  \[
    r_{0j}(v)+(r_{jj}+r_{jk}-d^-)(v)\ge(r_{jj}+r_{jk}-d^-)(u)-\frac Cn
  \]
  with an absolute constant $C$.
\end{proposition}

\begin{proof}
  Let $X_c$ be the common cell. For a vertex $w\in X_c$ split $L_G(w)$ into the sets
  $\mathrm{in}(w)$, $\mathrm{mix}(w)$ and $\mathrm{out}(w)$ of pairs with two, one and no points in
  $X_c$. Their sizes divided by $\binom{n-1}2$ are $\rin(w)$, $r_{0j}(w)$ and
  $(\rtp+r_{jj}+r_{jk})(w)$, and by \eqref{eq:tp-theta}
  \begin{equation}\label{eq:out}
    \frac{|\mathrm{out}(w)|}{\binom{n-1}2}=\theta_c(x(P))+(r_{jj}+r_{jk}-d^-)(w)+O(1/n).
  \end{equation}
  Let $L':=\mathrm{in}(v)\cup\mathrm{out}(u)$. No pair of $\mathrm{out}(u)$ contains $v$, since
  $v\in X_c$. We claim that $L'$ is admissible for $v$. A triangle or a cherry in $L'$ is connected,
  and no pair of $L'$ joins $X_c$ to its complement, so it lies in $\mathrm{in}(v)$ or in
  $\mathrm{out}(u)$. The set $\mathrm{in}(v)\subseteq L_G(v)$ contains no triangle and no cherry
  spanning an edge by \cref{prop:link-rule}\ref{it:link-rule}, and the same holds for
  $\mathrm{out}(u)\subseteq L_G(u)$. So $L'$ is admissible, and
  \cref{prop:link-rule}\ref{it:link-max} gives
  $|\mathrm{in}(v)|+|\mathrm{out}(u)|\le|\mathrm{in}(v)|+|\mathrm{mix}(v)|+|\mathrm{out}(v)|$. Divide
  by $\binom{n-1}2$ and insert \eqref{eq:out} for $w=u$ and $w=v$; the terms $\theta_c(x(P))$ cancel.
\end{proof}

\begin{proposition}[the row for missing triples]\label{prop:LM}
  Let $b'>0$ and $\ell'>0$ be real numbers and let $m\ge b'/(3\ell')$. Then the element
  \[
    \mathrm{LM}(m):=r_{0j}+r_{jj}+r_{jk}-d^-+m=d^+-d^-+m
  \]
  is valid on the class of pointed partitions $(G,P,v)$ with $d^+(P)\le b'$ and
  $|X_c|\ge\ell'\,|V(G)|$ for every cell $X_c$.
\end{proposition}

\begin{proof}
  Let $v\in X_c$. In \cref{prop:same-cell} drop the nonnegative terms $r_{jj}(u)$, $r_{jk}(u)$ and
  average over $u\in X_c$:
  \[
    (d^+-d^-)(v)\ge-\frac1{|X_c|}\sum_{u\in X_c}d^-(u)-\frac Cn .
  \]
  The three vertices of a missing triple lie in three different cells, so every missing triple
  contains at most one vertex of $X_c$, and
  $\sum_{u\in X_c}d^-(u)\binom{n-1}2\le|E^-(P)|=\frac{n^3}6\,d^-(P)$. With
  $|X_c|\ge\ell'n$ and $d^-(P)\le d^+(P)\le b'$ (\cref{lem:cell-replace}),
  \[
    \frac1{|X_c|}\sum_{u\in X_c}d^-(u)\le\frac{b'}{3\ell'}\cdot\frac{n^2}{(n-1)(n-2)}
    \le m+O(1/n).\qedhere
  \]
\end{proof}

\begin{proposition}[cherry bound]\label{prop:cherry}
  For every extremal $3$-graph $G$ on $n$ vertices with a partition $P$ and every vertex $v$,
  \[
    \Pch(v)\le d^-(P)\,\frac{n^3}{(n-1)(n-2)(n-3)} .
  \]
  In particular, for every $b'>0$ the element $b'-\Pch$ is valid on the class of pointed partitions
  with $d^+(P)\le b'$.
\end{proposition}

\begin{proof}
  The number $\Pch(v)\binom{n-1}3$ counts the template triples $ywu$ not containing $v$ such that
  exactly two of the pairs $yw,wu,yu$ lie in $L_G(v)$. By
  \cref{lem:trianglefree}, such a triple is not an edge of $G$, so it is a missing triple. Hence
  $\Pch(v)\binom{n-1}3\le|E^-(P)|=\frac{n^3}6d^-(P)$. The second statement follows from
  $d^-(P)\le d^+(P)$ (\cref{lem:cell-replace}).
\end{proof}

\begin{proposition}[the row of a minimizing cell]\label{prop:Mx}
  Let $(G,P,v)$ be a pointed partition such that the cell of $v$ minimizes $d^+(v;\cdot)$. Then
  \[
    \Mx(v)\ge0,\qquad\text{where}\qquad\Mx:=\rtp+\rin-\rtpalt-\tfrac15\,r_{jj} .
  \]
  In particular $\Mx$ is valid on the class of these pointed partitions.
\end{proposition}

\begin{proof}
  Let $c:=c(v)$. By \eqref{eq:extras-move} and the minimality,
  $\mathrm{tp}(v;c)+\mathrm{in}(v;c)\ge\mathrm{tp}(v;j)+\mathrm{in}(v;j)$ for every $j$. The left side
  is $(\rtp+\rin)(v)\binom{n-1}2$. Averaging over the five indices $j\ne c$ and using
  \cref{lem:tp-alt} gives the claim.
\end{proof}

\begin{proposition}[cell size rows]\label{prop:rows-cell}
  Let $0\le\ell'\le h'$ and let $f$ be a polynomial in $x_0,\dots,x_5$ of degree at most five that
  is nonnegative on $[\ell',h']^6$. Then $\hat f$ is valid on the class of pointed partitions
  $(G,P,v)$ with $x(P)\in[\ell',h']^6$.
\end{proposition}

\begin{proof}
  Let $\alpha$ be an automorphism with $\alpha(c(v))=0$ and $x'_j:=x_{\alpha^{-1}(j)}$, the relative
  size of the cell whose points have color $j$ in $M_v^\alpha$. Since $M_v^\alpha$ has $n-1$ points,
  $p(\chi_J;M_v^\alpha)=x'_{j_1}\cdots x'_{j_k}+O(1/n)$ and $p(\hat f;M_v^\alpha)=f(x')+O(1/n)$,
  where the error depends only on $f$ and $n$. The vector $x'$ is a permutation of $x(P)$, so
  $f(x')\ge0$.
\end{proof}

\subsection{Products with models and cell rows}\label{sec:vertex-products}

For $k\in\{2,3,4\}$ let $\mathcal M_k$ be the set of the orbits of $\Dfive$ on $\cF^0_k[\Tlinkm]$.
By enumeration,
\[
  |\mathcal M_2|=10,\qquad|\mathcal M_3|=46,\qquad|\mathcal M_4|=355
\]
(\cref{app:pictures}). As for pictures, we write $\varrho\in\mathcal M_k$ also for the sum of the
models in the orbit $\varrho$, an invariant element that is nonnegative on flags. If $R$ is an
invariant element that is valid on a class $\mathcal W$, then so is $\varrho R$, by
\cref{lem:weighted}.

For a color $j$ let $\chi_j$ be the model with one point, of color $j$; in the notation of
\cref{sec:elements} it is $\chi_J$ for the sequence $J=(j)$. For a model $F$ of $\Tlinkm$ with four
points and a color $j$ let
\[
  C^{\mathrm{lo}}_{F,j}:=\sum_{(F',j')\in[F,j]}F'\,\bigl(\chi_{j'}-\blo\bigr),\qquad
  C^{\mathrm{hi}}_{F,j}:=\sum_{(F',j')\in[F,j]}F'\,\bigl(\bhi-\chi_{j'}\bigr),
\]
where $[F,j]$ is the orbit of the pair $(F,j)$ under $\Dfive$, that is, the set of the pairs
$(g(F),g(j))$ with $g\in\Dfive$. These elements are invariant and live on five points. There are
$1{,}822$ orbits $[F,j]$. Furthermore let
\[
  \mathrm{Cm}:=\hat q,\qquad
  q(x_0,\dots,x_5):=\sum_{i=1}^5\bigl(x_i-\tfrac16\bigr)^2(x_i-\blo)(\bhi-x_i),
\]
in the notation of \cref{sec:elements}.

\begin{lemma}[cell rows]\label{lem:cell-rows}
  The elements $C^{\mathrm{lo}}_{F,j}$, $C^{\mathrm{hi}}_{F,j}$ and $\mathrm{Cm}$ are valid on the
  class of the pointed partitions $(G,P,v)$ with $P$ in the box.
\end{lemma}

\begin{proof}
  The polynomials $x_j-\blo$, $\bhi-x_j$ and $q$ have degree at most five and are nonnegative on
  $[\blo,\bhi]^6$. By \cref{prop:rows-cell} the elements $\chi_j-\blo$, $\bhi-\chi_j$ and
  $\mathrm{Cm}$ are valid on this class. Validity is preserved by the elements of $\Dfive$, by
  products with models (\cref{lem:weighted}) and by sums.
\end{proof}

\subsection{The vertex certificate}\label{sec:vertex-cert}

The vertex certificate bounds the density $d^-(v)$ of the missing triples at every single vertex of
a good partition. Its rows are listed in \cref{tab:vertex-rows}. Recall the premise constant
$\Uprem$ of \cref{rem:premise}, and let
\[
  \mzero:=\mzeroexact .
\]

\begin{table}[t]
  \centering
  \caption{The rows of the vertex certificate. Here $\varrho$ ranges over $\mathcal M_3$ and
  $(F,j)$ over the $1{,}822$ orbits of \cref{sec:vertex-products}.}
  \label{tab:vertex-rows}
  \small
  \begin{tabular}{@{}lll@{}}
    \toprule
    rows & number & valid on $\mathcal W_{\mathrm{good}}$ by\\
    \midrule
    $B_{\mathrm{lo}}$, $B_{\mathrm{hi}}(\Uprem)$ & $2$ & \cref{prop:rows-B}\\
    $\varrho\,B_{\mathrm{lo}}$, $\varrho\,B_{\mathrm{hi}}(\Uprem)$ & $46+46$ & \cref{prop:rows-B}\\
    $\Mx$, $\varrho\,\Mx$ & $1+46$ & \cref{prop:Mx}\\
    $C^{\mathrm{lo}}_{F,j}$, $C^{\mathrm{hi}}_{F,j}$ & $1{,}822+1{,}822$ & \cref{lem:cell-rows}\\
    $\mathrm{LM}(\mzero)$ & $1$ & \cref{prop:LM}\\
    $\bgood-\Pch$ & $1$ & \cref{prop:cherry}\\
    \midrule
    total & $3{,}787$ &\\
    \bottomrule
  \end{tabular}
\end{table}

\begin{theorem}[vertex certificate]\label{thm:vertex-cert}
  Let
  \begin{align*}
    \eta_{\mathrm V}&:=\frac{10000}{3393}\,d^-\in\cA^0[\Tlinkm],\\
    \beta_{\mathrm V}&:=\frac{48604193407076185727126481182519222404870367}
    {545191170146156900995702114568110080000000000}<0.0891508 .
  \end{align*}
  There are nonnegative rational numbers $\lambda_k$, one for each of the $3{,}787$ rows $R_k$ of
  \cref{tab:vertex-rows}, and positive semidefinite rational matrices $Q_s$, one for each of $59$
  pairs $(\sigma_s,x_s)$ of a type $\sigma_s$ of $\Tlinkm$ and a vector $x_s$ of $\sigma_s$-flags,
  such that the coefficients $c_J$ of the expansion on five points
  \[
    \eta_{\mathrm V}+\sum_k\lambda_kR_k+\sum_s\dbr{x_s^{\mathsf T}Q_sx_s}_{\sigma_s}
    =\sum_{J\in\cF^0_5[\Tlinkm]}c_J\,J
  \]
  have means $\bar c_\omega\le\beta_{\mathrm V}$ over every picture $\omega\in\Omega^-$.
\end{theorem}

\begin{proof}
  The numbers $\lambda_k$ and the matrices $Q_s$ are the data of the certificate
  (\cref{app:link-certs}; for its availability see \cref{app:availability}). The types $\sigma_s$ are one labeling of each model of $\Tlinkm$ with
  at most three points, up to $\Dfive$; there are $1+2+10+46=59$ of them. The vector $x_s$ lists all
  $\sigma_s$-flags with $\lfloor(5+|\sigma_s|)/2\rfloor$ points. Each matrix $Q_s$ is given as a sum
  of matrices $w\,yy^{\mathsf T}$ with integers $w\ge0$ and integer vectors $y$, divided by a power
  of two, so it is positive semidefinite. The $3{,}434$ inequalities
  $\bar c_\omega\le\beta_{\mathrm V}$ were verified in exact rational arithmetic by two
  independently written programs. The second program enumerates the pictures and evaluates every
  row from its definition in this paper; it finds $\max_\omega\bar c_\omega=\beta_{\mathrm V}$. The
  format of the data and the verification are described in \cref{app:link-certs}.
\end{proof}

\begin{corollary}[missing triples at a vertex]\label{cor:Vm}
  There is a sequence $\varepsilon_n\to0$ such that
  \[
    \frac{d^-(v)}{2\bhi}\le0.089031+\varepsilon_n
  \]
  for every good partition $P$ of an extremal $3$-graph $G$ on $n$ vertices and every vertex $v$.
  Consequently the element
  \[
    \mathrm V:=\Vm-\frac{d^-}{2\bhi},\qquad\Vm:=\Vmval,
  \]
  is valid on $\mathcal W_{\mathrm{good}}$.
\end{corollary}

\begin{proof}
  Every row of \cref{tab:vertex-rows} is valid on $\mathcal W_{\mathrm{good}}$, or a sum of products
  of an element valid on $\mathcal W_{\mathrm{good}}$ with a model:
  \begin{itemize}
    \item $B_{\mathrm{lo}}$ and $B_{\mathrm{hi}}(\Uprem)$ by \cref{prop:rows-B}, since
      $\Uprem\ge\pi$ (\cref{rem:premise});
    \item $\Mx$ by \cref{prop:Mx}, since the cell of $v$ minimizes $d^+(v;\cdot)$;
    \item the cell rows by \cref{lem:cell-rows}, since $P$ is in the box;
    \item $\mathrm{LM}(\mzero)$ by \cref{prop:LM} with $b'=\bgood$ and $\ell'=\blo$, since
      $d^+(P)\le\bgood$, every cell has at least $\blo n$ vertices, and
      $\mzero\ge\bgood/(3\blo)=2/3269$;
    \item $\bgood-\Pch$ by \cref{prop:cherry}, since $d^+(P)\le\bgood$.
  \end{itemize}
  The element $\eta_{\mathrm V}$ is invariant. So \cref{thm:read-vertex}, applied to the identity of
  \cref{thm:vertex-cert} with $\mathcal W=\mathcal W_{\mathrm{good}}$, gives
  $\eta_{\mathrm V}(v)\le\beta_{\mathrm V}+\varepsilon_n$. Hence
  \[
    \frac{d^-(v)}{2\bhi}\le\frac{3393}{20000\,\bhi}\,\bigl(\beta_{\mathrm V}+\varepsilon_n\bigr)
    <0.0890301+\varepsilon_n .\qedhere
  \]
\end{proof}

\begin{remark}\label{rem:vertex-cert}
  The local minimality of a good partition enters the proof of \cref{thm:main} only here, through
  the row $\Mx$. The factor $10000/3393$ in $\eta_{\mathrm V}$ has no significance; it is the
  normalization with which the certificate was computed.
\end{remark}

\section{The contraction certificate: the upper bound
\texorpdfstring{$\Lambda(\obj)\le\cslope\,\tstar$}{} and the proof of
\texorpdfstring{\cref{thm:main}}{the main theorem}}\label{sec:contraction}

\Cref{thm:lower} bounds the mean of the element $\obj$ from below by $\frac16\tstar$. This section
bounds it from above by a smaller multiple of $\tstar$, for good partitions. Let
\[
  \cslope:=\cslopeval,\qquad\text{so that}\qquad6\cslope<\sixcval<1 .
\]

\begin{theorem}[upper bound]\label{thm:upper}
  Let $(G_n,P_n)_{n\in N}$ be a convergent partitioned extremal sequence such that every $P_n$ is a
  good partition, and let $\Lambda$ be its functional. Then
  \[
    \Lambda(\obj)\le\cslope\,\tstar .
  \]
\end{theorem}

With \cref{thm:good,thm:lower} this gives \cref{thm:main}: for a sequence of good partitions the
two bounds read $\frac16\tstar\le\Lambda(\obj)\le\cslope\,\tstar$, and $6\cslope<1$. The proof is
written out in \cref{sec:proof-main}.

\Cref{thm:upper} is read off from one identity in the link algebra, the contraction certificate
(\cref{thm:contraction}). For every real number $t$ this identity expands the element
\[
  \obj+\sum_k\lambda_k\,R_k(t)+\sum_s\dbr{x_s^{\mathsf T}Q_sx_s}_{\sigma_s}
\]
on the models with five points. Here the $R_k(t)$ are rows, the matrices $Q_s$ are positive
semidefinite, and the coefficients of the expansion, averaged over each picture, are at most
$\cslope\,t$ when $t\ge0$. Applying $\Lambda$ at $t=\tstar$ gives the theorem, provided that
$\Lambda(R_k(\tstar))\ge0$ for every row with a multiplier $\lambda_k\ge0$ and
$\Lambda(R_k(\tstar))=0$ for the other rows. So the work of this section is to supply the rows.
The parameter $t$ stands for the unknown number $\tstar$: some rows contain $\frac27+t$ in the
place of $\pi$.

The rows are of three kinds, listed in \cref{tab:rows}. The rows of the first kind are valid at
every vertex of a good partition. Most of them come from \cref{sec:vertex}, among them the row
$\mathrm V$ of \cref{cor:Vm}, and the heredity rows are added in \cref{sec:heredity-rows}. The
rows of the second kind are nonnegative only in the mean over the vertices, and those of the third
kind vanish in the mean. They come from counting in the whole $3$-graph, with the notions of
\cref{sec:counting}, and are treated in \cref{sec:mean-rows}. \Cref{sec:contraction-rows} collects
all rows and proves what $\Lambda$ does on them, and \cref{sec:contraction-cert} contains the
certificate and the proof of \cref{thm:upper}.

\subsection{Heredity rows}\label{sec:heredity-rows}

The heredity rows are the analogues in the link algebra of the rows $H_{\tau,F}(\pi')$ of
\cref{sec:seven}. They use the relation $E_0$. Let $\kappa$ be a type of $\Tlink$ of size
$s\le2$, and let $S$ be a set of $\kappa$-flags with $s+1$ points whose unlabeled point has color
$0$. Let
\[
  N_S:=\Bigl(\sum_{F\in S}F\Bigr)^3\in\cA^\kappa[\Tlink],
\]
which is the sum of the $\kappa$-flags with $s+3$ points in which each unlabeled point induces,
together with the labeled points, a flag of $S$. Let $E_S$ be the sum of those among these flags
whose three unlabeled points form a triple of $E_0$. For a real number $\pi'$ let
\[
  J_{\kappa,S}(\pi'):=\dbr{\pi'\,N_S-E_S}_\kappa\in\cA^0[\Tlink].
\]

\begin{proposition}[heredity rows]\label{prop:J-rows}
  For every real number $\pi'\ge\pi$ and all $\kappa,S$ as above, the element
  $J_{\kappa,S}(\pi')$ is valid on $\mathcal W_{\mathrm{all}}$.
\end{proposition}

\begin{proof}
  Let $(G,P,v)$ be a pointed partition, $n:=|V(G)|$, let $\alpha$ be an automorphism of $\Hsix$ with
  $\alpha(c(v))=0$, and $M:=M_v^\alpha$. Let $\theta$ be an embedding of $\kappa$ in $M$, and let $W$
  be the set of the points $x$ outside the image of $\theta$ for which the $\kappa$-flag induced on
  the image of $\theta$ and $x$ lies in $S$. The points of $W$ have color $0$, so
  $W\subseteq X_{c(v)}$, and a triple in $W$ is in $E_0$ exactly when it is an edge of $G$. Hence
  \[
    p\bigl(N_S;(M,\theta)\bigr)=\frac{\binom{|W|}3}{\binom{n-1-s}3},\qquad
    p\bigl(E_S;(M,\theta)\bigr)=\frac{e(G[W])}{\binom{n-1-s}3}.
  \]
  By \cref{lem:heredity} and $\pi\le\pi'$, $e(G[W])\le\pi'\binom{|W|}3+\varepsilon(n)$ with
  $\varepsilon(n)=o(n^3)$, so
  \[
    p\bigl(\pi'\,N_S-E_S;(M,\theta)\bigr)\ge-\frac{\varepsilon(n)}{\binom{n-3}3}.
  \]
  By \cref{lem:finite}\ref{it:avg}, $p(J_{\kappa,S}(\pi');M)$ is a mean of these numbers and of
  zeros, so it is at least $-\varepsilon(n)/\binom{n-3}3$, which tends to $0$ and depends only on
  $n$.
\end{proof}

The set of the pairs $(\kappa,S)$ is permuted by $\Dfive$, and
$g(J_{\kappa,S}(\pi'))=J_{g(\kappa),g(S)}(\pi')$ by \eqref{eq:g-average}.
The contraction certificate uses the following invariant combinations, which are valid on
$\mathcal W_{\mathrm{all}}$ for $\pi'\ge\pi$ by \cref{prop:J-rows}.
\begin{itemize}
  \item $J_0(\pi'):=J_{0,S}(\pi')$ for the type $0$ and the set $S$ consisting of the model with one
    point of color $0$. It says that the edge density inside the cell of $v$ is at most $\pi'$.
  \item For a type $\kappa$ of size two and $q\in\{0,1\}$, the sum of $J_{\kappa',S'}(\pi')$ over the
    orbit of the pair $(\kappa,S)$ under $\Dfive$, where $S$ is the set of the flags whose unlabeled
    point has color $0$ and is related by $L$ to the first labeled point if $q=1$, and is not
    related to it if $q=0$.
  \item For a type $\kappa$ of size two and a single flag $F$, the sum of $J_{\kappa',\{F'\}}(\pi')$
    over the orbit of the pair $(\kappa,F)$ under $\Dfive$.
\end{itemize}
We call these combinations the \emph{heredity rows}.

\subsection{Rows that hold in the mean}\label{sec:mean-rows}

The remaining rows are not valid at single vertices. An invariant element $r\in\cA^0[\Tlink]$
living on $k$ points is \emph{nonnegative in the mean} if there is a constant $C$, depending only
on $r$, such that
\[
  \E_v\,r(v)\ge-\frac Cn
\]
for every $\Km$-free $3$-graph $G$ on $n\ge k+1$ vertices and every partition $P$ of $V(G)$ in the
box, and it \emph{vanishes in the mean} if $|\E_v\,r(v)|\le C/n$ for all these $G$ and $P$. By
\cref{lem:Lambda}\ref{it:Lam-mean}, the functional $\Lambda$ of a convergent partitioned extremal
sequence with partitions in the box then satisfies $\Lambda(r)\ge0$, respectively $\Lambda(r)=0$.

\subsubsection*{Elements defined by events}
Let $k\le5$. A \emph{$k$-point event} is a property $\mathfrak E$ of sequences
$(y_1,\dots,y_k)$ of distinct points of a model of $\Tlink$ that depends only on the model induced
on these points together with their order. The element
\[
  r_{\mathfrak E}:=\sum_{F\in\cF^0_k[\Tlink]}\Pr\bigl[\mathfrak E\text{ holds for a uniformly random
  ordering of the points of }F\bigr]\cdot F
\]
has the property that $p(r_{\mathfrak E};M)$ is the probability that $\mathfrak E$ holds for a
uniformly random sequence of $k$ distinct points of $M$, for every model $M$ with at least $k$
points. Indeed, such a sequence is a uniformly random $k$-set in a uniformly random order. If
$\mathfrak E$ is preserved by $\Dfive$, then $r_{\mathfrak E}$ is invariant. The elements $\chi_J$ of
\cref{sec:elements} are of this form.

We use the following names for pairs $xy$ of points of a model of $\Tlink$, which extend
\cref{tab:elements}. The pair is a \emph{template pair} if the colors of $x$ and $y$ are different
from $0$ and adjacent on the pentagon, a \emph{missing pair} if it is a template pair and not in
$L$, and an \emph{extra pair of the second kind} if it is in $L$ and the colors of $x$ and $y$ are
different from $0$, different from each other and not adjacent. In a link structure $M_v$ these are
the pairs $xy$ for which $vxy$ is a template triple, a missing triple, and an extra edge that meets
three cells, respectively.

\subsubsection*{Counting identities}
With the flags of \cref{sec:counting-f} let
\begin{gather*}
  r_{3\mathrm a}:=\sum_{j=1}^5\dbr{\Gamma^-_jA_j}_{\kappa_j},\qquad
  r_{3\mathrm b}:=\sum_{j=1}^5\dbr{\Gamma^-_jB_j}_{\kappa_j},\qquad
  r_{3\mathrm s}:=\sum_{j=1}^5\dbr{\Gamma^-_jS_j}_{\kappa_j},\\
  r_{4\mathrm a}:=\sum_{j=1}^5\dbr{(\Gamma^-_j)^2A_j}_{\kappa_j},\qquad
  r_{4\mathrm s}:=\sum_{j=1}^5\dbr{(\Gamma^-_j)^2S_j}_{\kappa_j}.
\end{gather*}
By \eqref{eq:flag-meaning} and \cref{lem:finite}\ref{it:avg}, $r_{3\mathrm a}(v)$ is the
probability, for a random sequence $(y,w,z)$ of distinct points of $M_v$, that $w$ is a missing
completion of $vy$ and $vyz$ is an extra edge with $z$ in the cell of $v$; for $r_{3\mathrm s}$ the
vertex $z$ lies in the cell of $y$ instead, for $r_{3\mathrm b}$ the edge $vyz$ meets three cells,
and $r_{4\mathrm a}$, $r_{4\mathrm s}$ are the analogues with two missing completions $w,w'$ of
$vy$. For $1\le j\le5$ let
\[
  \mu_j:=\chi_{(0,\dots,0)},\qquad\mu'_j:=\sum_{i=1}^5\chi_{(i,\dots,i)},
\]
with $j$ entries in each sequence: $\mu_j(v)$ is the probability that $j$ random points lie in the
cell of $v$, and $\mu'_j(v)$ the probability that they lie in one cell other than that of $v$.

Finally, a model $F$ of $\Tlink$ all of whose points have color $0$ has a \emph{cone}: the
$3$-graph on $V(F)\cup\{o\}$ with root $o$ whose edges are the triples $oxy$ with $xy\in L$ and the
triples of $E_0$. The model is determined by its cone. For a $3$-graph $U$ with $m+1$ vertices,
$m\in\{3,4,5\}$, and a vertex $u$ of $U$, let $X_{U,u}$ be the model of $\Tlink$ with $m$ points of
color $0$ whose cone is isomorphic to $U$ rooted at $u$, if such a model exists, and let
$\mathrm{cnt}(U,u)$ be the number of vertices $u'$ of $U$ for which $U$ rooted at $u'$ is isomorphic
to $U$ rooted at $u$. If $v$ is a vertex of a $\Km$-free $3$-graph with a partition and $Y$ is a set
of $m$
points of $M_v$ in the cell of $v$, then the cone of $M_v[Y]$ is $G[Y\cup\{v\}]$ rooted at $v$.

\begin{proposition}[counting identities]\label{prop:G-rows}
  The following elements vanish in the mean; for the first three, $\E_v\,r(v)=0$ holds exactly, for
  every $\Km$-free $3$-graph with a partition.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item\label{it:G4} $\mathrm G_4:=r_{3\mathrm a}-r_{3\mathrm s}$;
    \item\label{it:G5} $\mathrm G_5:=r_{4\mathrm a}-r_{4\mathrm s}$;
    \item\label{it:X} $\mathrm X_{U,u,u'}:=\dfrac{X_{U,u}}{\mathrm{cnt}(U,u)}
      -\dfrac{X_{U,u'}}{\mathrm{cnt}(U,u')}$ for a $3$-graph $U$ with four, five or six vertices and
      two of its vertices $u,u'$ for which $X_{U,u}$ and $X_{U,u'}$ exist;
    \item\label{it:Cs} $\mathrm{Cs}_j:=\mu_j-\mu_{j+1}-\mu'_{j+1}$ for $j\in\{3,4\}$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  Let $G$ be a $\Km$-free $3$-graph on $n$ vertices with a partition $P$.

  \ref{it:G4} Let $\mathcal Q$ be the set of the sequences $(v,y,w,z)$ of distinct vertices with
  $vyw\in E^-(P)$, $vyz\in E^+(P)$ and $c(z)=c(v)$. Then
  $r_{3\mathrm a}(v)\,(n-1)(n-2)(n-3)$ is the number of the elements of $\mathcal Q$ with first entry
  $v$. The map $(v,y,w,z)\mapsto(y,v,w,z)$ is a bijection from $\mathcal Q$ onto the set of the
  sequences $(v',y',w,z)$ with $v'y'w\in E^-(P)$, $v'y'z\in E^+(P)$ and $c(z)=c(y')$, and
  $r_{3\mathrm s}(v')\,(n-1)(n-2)(n-3)$ is the number of these with first entry $v'$. Summing over
  the first entry gives $\sum_vr_{3\mathrm a}(v)=\sum_vr_{3\mathrm s}(v)$.

  \ref{it:G5} The same argument applies to the sequences $(v,y,w,w',z)$.

  \ref{it:X} Let $m+1$ be the number of vertices of $U$, and let $N_U$ be the number of
  $(m+1)$-sets $Y'$ contained in one cell with $G[Y']\cong U$. For a vertex $v$,
  $X_{U,u}(v)\binom{n-1}m$ is the number of $m$-sets $Y$ in the cell of $v$, not containing $v$, for
  which $G[Y\cup\{v\}]$ rooted at $v$ is isomorphic to $U$ rooted at $u$. Every set $Y'$ counted by
  $N_U$ arises as $Y\cup\{v\}$ for exactly $\mathrm{cnt}(U,u)$ vertices $v\in Y'$. Hence
  $\sum_vX_{U,u}(v)\binom{n-1}m=\mathrm{cnt}(U,u)\,N_U$, and the same holds for $u'$.

  \ref{it:Cs} Let $x_c=|X_c|/n$. Since a vertex lies in $X_c$ with probability $x_c$,
  $\E_v\,\mu_j(v)=\sum_cx_c^{j+1}+O(1/n)$, and
  $\E_v\,(\mu_{j+1}+\mu'_{j+1})(v)=\sum_cx_c^{j+1}+O(1/n)$, because
  $(\mu_{j+1}+\mu'_{j+1})(v)$ is the probability that $j+1$ random points other than $v$ lie in one
  cell. The error terms are bounded by $C/n$ with an absolute constant $C$.
\end{proof}

\subsubsection*{The rows \texorpdfstring{$\mathrm K$}{K} and \texorpdfstring{$\mathrm{KB}$}{KB}}
These two rows express, for all pairs of a missing triple and of an extra edge at once, the
inequality behind \cref{cor:weights}. Let
\[
  \Phi_3:=\sum_{j=1}^5\dbr{(\Gamma^-_j)^2}_{\kappa_j},\qquad
  \Phi_{\mathrm b}:=\sum_{j=1}^5\dbr{(\Gamma^-_j)^2B_j}_{\kappa_j},
\]
and let $\Phi_4$ and $\Phi'_{\mathrm b}$ be the elements of the following $4$-point events for a
sequence $(a,b,y,y')$:
\begin{itemize}
  \item $\Phi_4$: the pairs $ab$, $ay$ and $by'$ are missing pairs;
  \item $\Phi'_{\mathrm b}$: the pair $ab$ is an extra pair of the second kind, and $ay$ and $by'$
    are missing pairs.
\end{itemize}
Thus $\Phi_3$ is the element of the event that $ab$ and $ay$ are missing pairs, and
$\Phi_{\mathrm b}$ that of the event that $ab$ and $ay$ are missing pairs and $ay'$ is an extra pair
of the second kind. All four elements are invariant elements of $\cA^0[\Tlinkm]$.

\begin{proposition}[the rows $\mathrm K$ and $\mathrm{KB}$]\label{prop:K-rows}
  The elements
  \[
    \mathrm K:=\frac{\Phi_4}{8\blo^2}-\frac{\Phi_3}{4\bhi}+\frac{d^-}6,\qquad
    \mathrm{KB}:=\frac{\Phi_{\mathrm b}+2\,\Phi'_{\mathrm b}}{9\blo^2}-\frac{r_{3\mathrm b}}{3\bhi}
  \]
  are nonnegative in the mean.
\end{proposition}

\begin{proof}
  Let $G$ be a $\Km$-free $3$-graph on $n$ vertices and $P$ a partition in the box. For a split
  pair $p$ let $m(p)$ be the number of its missing completions. Below, $C$ denotes absolute
  constants. The values of $\mathrm K$ and $\mathrm{KB}$ at a vertex are bounded by an absolute
  constant, so it suffices to consider $n\ge n'$ for a suitable absolute constant $n'$.

  \emph{The row $\mathrm K$.} Every event in the definitions of $\Phi_4$, $\Phi_3$ and $d^-$ at a
  vertex $v$ contains the missing triple $T=vab$, so we count by $T$. Let $p_1,p_2,p_3$ be the
  three pairs of $T$; they are split pairs. Put $m_i:=m(p_i)\ge1$ and
  $s_i:=m_i/|C(p_i)|\in[0,1]$. A sequence $(v,a,b)$ with $\{v,a,b\}=T$ can be chosen in six ways.
  The number of the vertices $y\ne b$ for which $ay$ is a missing pair of $v$ is $m(va)-1$. The sets
  $C(va)$ and $C(vb)$ are disjoint: a common cell $X_k$ would give three edges
  $\{c(v),c(a),c(b)\}$, $\{c(v),c(a),k\}$, $\{c(v),c(b),k\}$ of $\Hsix$ on four indices,
  contradicting \cref{prop:h6}\ref{it:h6-four}. So the choices of $y$ and $y'$ in $\Phi_4$ are
  independent, and
  \begin{align*}
    \sum_v\Phi_4(v)\,(n-1)(n-2)(n-3)(n-4)&=\sum_T2\sum_{i<j}(m_i-1)(m_j-1),\\
    \sum_v\Phi_3(v)\,(n-1)(n-2)(n-3)&=\sum_T2\sum_i(m_i-1),\\
    \sum_vd^-(v)\,(n-1)(n-2)&=\sum_T6 ,
  \end{align*}
  where $T$ ranges over $E^-(P)$. Hence
  \[
    (n-1)(n-2)\sum_v\mathrm K(v)=\sum_T\biggl(\frac{\sum_{i<j}(m_i-1)(m_j-1)}{4\blo^2(n-3)(n-4)}
    -\frac{\sum_i(m_i-1)}{2\bhi(n-3)}+1\biggr).
  \]
  Since $1\le m_i\le n$, we have $(m_i-1)(m_j-1)/((n-3)(n-4))\ge m_im_j/n^2-2/n$ and
  $(m_i-1)/(n-3)\le m_i/n+3/(n-3)$. Since $P$ is in the box, $2\blo n\le|C(p_i)|\le2\bhi n$, so
  $m_im_j\ge4\blo^2n^2s_is_j$ and $m_i\le2\bhi n\,s_i$. Therefore the term of $T$ is at least
  \[
    \sum_{i<j}s_is_j-\sum_is_i+1-\frac Cn=(1-s_1)(1-s_2)(1-s_3)+s_1s_2s_3-\frac Cn\ge-\frac Cn .
  \]
  As $|E^-(P)|\le n^3$, this gives $\E_v\,\mathrm K(v)\ge-C/n$.

  \emph{The row $\mathrm{KB}$.} Every event in the definitions of $\Phi_{\mathrm b}$,
  $\Phi'_{\mathrm b}$ and $r_{3\mathrm b}$ at $v$ contains an extra edge $e\ni v$ that meets three
  cells, so we count by $e$. Let $p_1,p_2,p_3$ be the pairs of $e$, $m_i:=m(p_i)$ and
  $s:=m_1+m_2+m_3$. By \cref{lem:G}\ref{it:G-three}, $s\ge|X_R|\ge3\blo n$. Counting the sequences as
  before, and noting that in $\Phi'_{\mathrm b}$ the two missing completions $y$ of $va$ and $y'$ of
  $vb$ must be different, which excludes at most $n$ pairs $(y,y')$, we get
  \begin{align*}
    \sum_v\Phi_{\mathrm b}(v)\,(n-1)(n-2)(n-3)(n-4)&=\sum_e2\sum_im_i(m_i-1),\\
    \sum_v\Phi'_{\mathrm b}(v)\,(n-1)(n-2)(n-3)(n-4)&\ge\sum_e\Bigl(2\sum_{i<j}m_im_j-6n\Bigr),\\
    \sum_vr_{3\mathrm b}(v)\,(n-1)(n-2)(n-3)&=\sum_e2s ,
  \end{align*}
  where $e$ ranges over the extra edges that meet three cells. Hence
  \[
    (n-1)(n-2)(n-3)\sum_v\mathrm{KB}(v)\ge\sum_e\biggl(\frac{2s^2-2s-12n}{9\blo^2(n-4)}
    -\frac{2s}{3\bhi}\biggr)
    \ge\sum_e\biggl(\frac{2s}3\Bigl(\frac s{3\blo^2n}-\frac1\bhi\Bigr)-C\biggr).
  \]
  Here we used that $2s^2-2s-12n\ge0$ for large $n$ and that $s\le3n$. Since $s\ge3\blo n$ and
  $\blo\le\bhi$, the first term in the last sum is at least
  $\frac{2s}3\bigl(\frac1\blo-\frac1\bhi\bigr)\ge0$. As $|E^+(P)|\le n^3$, this gives
  $\E_v\,\mathrm{KB}(v)\ge-C/n$.
\end{proof}

\subsection{The rows of the contraction certificate}\label{sec:contraction-rows}

\Cref{tab:rows} lists the rows of the contraction certificate. Two families of rows depend on a
real parameter $t$: they contain the number $\frac27+t$ in the place of $\pi$.

\begin{table}[t]
  \centering
  \caption{The rows of the contraction certificate. Here $\varrho_k$ stands for an element of
  $\mathcal M_k$. The first group is valid on $\mathcal W_{\mathrm{good}}$ for $t=\tstar$, the second
  is nonnegative in the mean, and the third vanishes in the mean.}
  \label{tab:rows}
  \small
  \begin{tabular}{@{}llll@{}}
    \toprule
    rows & number & source & depends on $t$\\
    \midrule
    $B_{\mathrm{lo}}$, $\varrho_3B_{\mathrm{lo}}$ & $1+46$ & \cref{prop:rows-B} & no\\
    $B_{\mathrm{hi}}(\frac27+t)$, $\varrho_3B_{\mathrm{hi}}(\frac27+t)$ & $1+46$ &
      \cref{prop:rows-B} & yes\\
    $C^{\mathrm{lo}}_{F,j}$, $C^{\mathrm{hi}}_{F,j}$ & $1{,}700+1{,}700$ & \cref{lem:cell-rows} & no\\
    $\mathrm{Cm}$ & $1$ & \cref{lem:cell-rows} & no\\
    $\varrho_2\,(\bgood-\Pch)$ & $4$ & \cref{prop:cherry} & no\\
    $\varrho_3\,\mathrm V$ & $33$ & \cref{cor:Vm} & no\\
    $\varrho_3\,\mathrm{LM}(\mzero)$ & $33$ & \cref{prop:LM} & no\\
    heredity rows at $\pi'=\frac27+t$ & $34$ & \cref{prop:J-rows} & yes\\
    $\varrho_2\,J_0(\frac27+t)$ & $10$ & \cref{prop:J-rows} & yes\\
    \midrule
    $\mathrm K$, $\mathrm{KB}$ & $2$ & \cref{prop:K-rows} & no\\
    \midrule
    $\mathrm G_4$, $\mathrm G_5$ & $2$ & \cref{prop:G-rows} & no\\
    $\mathrm{Cs}_3$, $\mathrm{Cs}_4$ & $2$ & \cref{prop:G-rows} & no\\
    $\mathrm X_{U,u,u'}$ & $233$ & \cref{prop:G-rows} & no\\
    \midrule
    total & $3{,}848$ & &\\
    \bottomrule
  \end{tabular}
\end{table}

The $34$ heredity rows are $J_0$, $13$ rows of the second kind and $20$ rows of the third kind in
the list of \cref{sec:heredity-rows}. The complete list of the rows, with the models
$\varrho_k$, the pairs $(F,j)$, the types and flags of the heredity rows and the rooted $3$-graphs
of the rows $\mathrm X_{U,u,u'}$, is part of the data of the certificate (\cref{app:link-certs}).
All rows are invariant and live on at most five points.

\begin{proposition}[the rows at a limit]\label{prop:rows}
  Let $(G_n,P_n)_{n\in N}$ be a convergent partitioned extremal sequence such that every $P_n$ is a
  good partition, and let $\Lambda$ be its functional. Let $t=\tstar$. Then $\Lambda(R)\ge0$ for
  every row $R$ of the first two groups of \cref{tab:rows}, and $\Lambda(R)=0$ for every row of the
  third group.
\end{proposition}

\begin{proof}
  For $t=\tstar$ we have $\frac27+t=\pi$. For every vertex $v$ of $G_n$ the pointed partition
  $(G_n,P_n,v)$ lies in $\mathcal W_{\mathrm{good}}$.

  \emph{First group.} Each row has the form $s\,R_0$, or is a sum of at most ten elements of this
  form,
  where $s$ is nonnegative on flags and $R_0$ is valid on $\mathcal W_{\mathrm{good}}$:
  \begin{itemize}
    \item $B_{\mathrm{lo}}$ and $B_{\mathrm{hi}}(\pi)$ by \cref{prop:rows-B};
    \item $\chi_j-\blo$ and $\bhi-\chi_j$ by \cref{prop:rows-cell} and $\mathrm{Cm}$ by
      \cref{lem:cell-rows}, since $P_n$ is in the box;
    \item $\bgood-\Pch$ by \cref{prop:cherry}, since $d^+(P_n)\le\bgood$;
    \item $\mathrm V$ by \cref{cor:Vm};
    \item $\mathrm{LM}(\mzero)$ by \cref{prop:LM}, as in the proof of \cref{cor:Vm};
    \item the heredity rows and $J_0(\pi)$ by \cref{prop:J-rows}.
  \end{itemize}
  So there is a sequence $\varepsilon_n\to0$ with $R_0(v)\ge-\varepsilon_n$ for every vertex $v$ of
  $G_n$, and \cref{lem:Lambda}\ref{it:Lam-row} gives $\Lambda(s\,R_0)\ge0$.

  \emph{Second and third group.} The $3$-graphs $G_n$ are $\Km$-free and the partitions $P_n$ are in
  the box. By \cref{prop:K-rows,prop:G-rows} and \cref{lem:Lambda}\ref{it:Lam-mean},
  $\Lambda(R)=\LimN\E_v\,R(v)$ is nonnegative, respectively zero.
\end{proof}

\begin{remark}\label{rem:rows}
  The rows of the first group carry more information than their means, because they may be multiplied
  by a fixed model, whose density is different at each vertex, before the mean over the vertices is
  taken; this is the role of the factors $\varrho_k$ and $F$. The rows of the second and third group are consequences of
  counting in the whole $3$-graph, and no product with a model is available for them.
\end{remark}

\subsection{The certificate and the proof of
\texorpdfstring{\cref{thm:upper}}{the upper bound}}\label{sec:contraction-cert}

\begin{theorem}[contraction certificate]\label{thm:contraction}
  There are rational numbers $\lambda_k$, one for each of the $3{,}848$ rows $R_k(t)$ of
  \cref{tab:rows}, with $\lambda_k\ge0$ for the rows of the first two groups, and positive
  semidefinite rational matrices $Q_s$, one for each of $61$ pairs $(\sigma_s,x_s)$ of a type
  $\sigma_s$ of $\Tlink$ and a vector $x_s$ of $\sigma_s$-flags, with the following property. For a
  real number $t$ let $c_J(t)$, $J\in\cF^0_5[\Tlink]$, be the coefficients of the expansion on five
  points
  \begin{equation}\label{eq:contraction}
    \obj+\sum_k\lambda_kR_k(t)+\sum_s\dbr{x_s^{\mathsf T}Q_sx_s}_{\sigma_s}
    =\sum_{J\in\cF^0_5[\Tlink]}c_J(t)\,J,
  \end{equation}
  and for a picture $\omega\in\Omega$ let $\bar c_\omega(t)$ be the mean of $c_J(t)$ over
  $J\in\omega$. Then
  \[
    \bar c_\omega(t)=\bar a_\omega+\bar s_\omega\,t\qquad\text{with}\qquad
    \bar a_\omega\le0\quad\text{and}\quad\bar s_\omega\le\cslope
  \]
  for every $\omega\in\Omega$. In particular $\bar c_\omega(t)\le\cslope\,t$ for every picture
  $\omega$ and every $t\ge0$.
\end{theorem}

\begin{proof}
  The numbers $\lambda_k$ and the matrices $Q_s$ are the data of the certificate
  (\cref{app:link-certs}; for its availability see \cref{app:availability}). The types $\sigma_s$ are one labeling of each model of $\Tlink$ with at
  most three points, up to $\Dfive$; there are $1+2+10+48=61$ of them, two more than in
  \cref{thm:vertex-cert} because three points of color $0$ may form a triple of $E_0$. The vector
  $x_s$ lists all $\sigma_s$-flags with $\lfloor(5+|\sigma_s|)/2\rfloor$ points. Each matrix $Q_s$
  is given as $B_sZ_sB_s^{\mathsf T}$ with a rational matrix $B_s$ and a rational symmetric matrix
  $Z_s$ of order between $10$ and $134$, and the positive semidefiniteness of $Z_s$ is verified by
  an elimination in integer arithmetic (\cref{app:link-certs}). The rows depend on $t$ only through
  the terms
  $t\cdot1$ of $B_{\mathrm{hi}}(\frac27+t)$ and $t\,N_S$ of the heredity rows, so every $c_J(t)$ is
  affine in $t$. The $2\cdot4{,}069$ inequalities $\bar a_\omega\le0$ and
  $\bar s_\omega\le\cslope$ were verified in exact rational arithmetic by two independently written
  programs. The second program enumerates the pictures and evaluates every row from its definition
  in this paper. It finds $\max_\omega\bar a_\omega=0$ and
  \[
    \max_\omega\bar s_\omega=0.15959415639\ldots<\cslope ;
  \]
  the exact value of the last maximum is a rational number given in \cref{app:link-certs},
  where the format of the data and the verification are described.
\end{proof}

\begin{proof}[Proof of \cref{thm:upper}]
  Let $t:=\tstar$; then $t\ge0$ by \cref{prop:lower}. Apply each $g\in\Dfive$ to
  \eqref{eq:contraction} and take the mean of the ten identities. The element $\obj$ and the rows
  are invariant and do not change. A square $\dbr{x_s^{\mathsf T}Q_sx_s}_{\sigma_s}$ becomes the mean
  of the squares $\dbr{g(x_s)^{\mathsf T}Q_s\,g(x_s)}_{g(\sigma_s)}$, by \eqref{eq:g-average}. On the
  right, the coefficient
  of a model $J$ becomes $\bar c_{\omega(J)}(t)$, where $\omega(J)$ is the orbit of $J$. Hence
  \[
    \obj+\sum_k\lambda_kR_k(t)
    +\frac1{10}\sum_{g\in\Dfive}\sum_s\dbr{g(x_s)^{\mathsf T}Q_s\,g(x_s)}_{g(\sigma_s)}
    =\sum_{\omega\in\Omega}\bar c_\omega(t)\,\omega .
  \]
  We apply the linear functional $\Lambda$. By \cref{prop:rows}, $\lambda_k\Lambda(R_k(t))\ge0$ for
  the rows of the first two groups, where $\lambda_k\ge0$, and $\Lambda(R_k(t))=0$ for the rows of
  the third group. The squares are nonnegative under $\Lambda$ by
  \cref{lem:Lambda}\ref{it:Lam-psd}. By \cref{lem:Lambda}\ref{it:Lam-pos}, $\Lambda(\omega)\ge0$
  and $\sum_\omega\Lambda(\omega)=1$. Therefore, by \cref{thm:contraction},
  \[
    \Lambda(\obj)\le\sum_{\omega\in\Omega}\bar c_\omega(t)\,\Lambda(\omega)\le\cslope\,t .\qedhere
  \]
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{the main theorem}}\label{sec:proof-main}

The three results that the proof combines are \cref{thm:good} (good partitions exist),
\cref{thm:lower} (the lower bound) and \cref{thm:upper} (the upper bound).

\begin{proof}[Proof of \cref{thm:main}]
  The lower bound $\pi\ge\frac27$ is \cref{prop:lower}. For the upper bound let $n_0$ be as in
  \cref{thm:good}. For every $n\ge n_0$ choose an extremal $3$-graph $G_n$ on $n$ vertices and a
  good partition $P_n$ of $V(G_n)$. By \cref{lem:limits} there is an infinite set $N$ of integers
  such that $(G_n,P_n)_{n\in N}$ is a convergent partitioned extremal sequence. Let $\Lambda$ be its
  functional. The partitions $P_n$ are in the box, so \cref{thm:lower} gives
  $\frac16\tstar\le\Lambda(\obj)$, and \cref{thm:upper} gives $\Lambda(\obj)\le\cslope\,\tstar$.
  Hence
  \[
    (1-6\cslope)\,\tstar\le0 .
  \]
  Since $6\cslope<1$, this gives $\tstar\le0$, that is, $\pi\le\frac27$.
\end{proof}

\begin{remark}[where the starting bound is used]\label{rem:where-start}
  The contraction certificate holds for every $t\ge0$ and by itself assumes nothing on $\pi$. The
  upper bound $\pi\le\Uprem$ of \cref{sec:start} is needed before the certificate can be applied:
  it is used to obtain good partitions (\cref{sec:good}) and the row $\mathrm V$
  (\cref{sec:vertex}). Once these are available, the inequality
  $\tstar\le6\cslope\,\tstar$ closes the argument, whatever the value of the starting bound was.
  This is why we call the last certificate the contraction certificate.
\end{remark}

\section*{Acknowledgments}
We thank Seonghyuk Im, Taeyoung Kim, and Joonkyung Lee for helpful discussions on flag algebras
and hypergraph Tur\'an problems.
H. Yang was supported by a KIAS individual grant (CG109601) at the Korea Institute for Advanced
Study.
G. Jeong, S. Park, and H. Yang were supported by a National Research Foundation of Korea (NRF)
grant funded by the Korean Government (MSIT) (No.~RS-2023-00279680).

\phantomsection\label{sec:concurrent}
\section*{Concurrent work}
\Cref{thm:main} was also proved by Balogh, Lidick\'y, Pfender and Volec \cite{BLPV}, whose
preprint appeared while this paper was being written. The two works are independent (our first
complete formal proof of \cref{thm:main} in Lean~4 was committed to our private repository on
November~17, 2026). The two proofs share a common structure: an extremal $3$-graph is compared with a blow-up of $\Hsix$ on a
partition of the $3$-graph's vertices into six classes such that the partition cannot be improved by moving one vertex, and at the end, $\pi-\frac27$ is bounded by a multiple of itself with a factor less than $1$. However, they differ in two
respects. First, in \cite{BLPV}, the partition comes from five vertices that induce a tight
cycle, and here from six vertices that induce a copy of $\Hsix$. Second, and more importantly,
they differ in what is required of the partition. The central inequality of \cite{BLPV}, a tight
inequality between densities of $6$-colored $3$-graphs on six vertices that does not involve
$\pi$, requires of the
partition only that it cannot be improved in this way and that sufficiently many edges follow
the pattern of $\Hsix$. Here we first show that the extremal $3$-graph is close to a blow-up:
the cells have nearly equal size, and few edges neither follow the pattern nor lie inside a cell.
The central identities, which live in the flag algebras of the links of single vertices and
involve the unknown $\pi-\frac27$ as a parameter, are proved for such partitions only.

\section*{Declaration on the use of AI tools}
This work used the AI tools Claude Code (Anthropic) and Codex (OpenAI). They were used to write
and execute the programs that search for the certificates and the programs that check them, to
work out and to check steps of the proofs, to write the Lean code of the formalization, and to
write the text of this paper. The text of this version has not yet been checked line by line by the authors.
\Cref{thm:main} does not rest on the text or on these tools alone: its formal statement is
proved in Lean~4, which checks the proof (\cref{app:availability}).

\section*{Data and code availability}
The Lean formalization of the proof of \cref{thm:main} is public at \leanurl. The certificates in
the formats described in \cref{app:start,app:h6,app:pictures,app:link-certs}, the programs that
check them and the recorded outputs of the checks are not public yet, because of the size of the
data. They will be released with the version of this paper that the authors have reviewed.
\Cref{app:availability} gives the details.

\bibliographystyle{amsplain}
\bibliography{references}

\clearpage
\appendix
\crefalias{section}{appendix}
\section{The certificates and their verification}\label{app:certs}

Five statements of this paper are proved with the help of a computer. Each of them asserts that a
finite list of rational numbers, the \emph{certificate}, has a property that can be checked by a
finite computation in exact integer arithmetic: an expansion of an element of a flag algebra in a
finite basis has coefficients, or means of coefficients over the orbits of a group, below a given
number. \Cref{tab:certs} lists the five certificates.
The certificates were found by solving semidefinite programs numerically \cite{MOSEK} and rounding
the solutions. This search is not part of the proof, and nothing in the proof depends on how a
certificate was found. This appendix describes, for each certificate, the data, the property that
is checked, and the way in which it was checked. \Cref{app:availability} says what is public at
present: the formalization, in which all five certificates are checked again, but not yet the
data and the programs described here.

\begin{table}[t]
  \centering
  \caption{The certificates. ``Points'' is the number of vertices or points on which the
    identity is expanded, ``basis'' the number of elements of the basis on which the coefficients
    are checked, ``rows'' the number of rows with a multiplier, and ``squares'' the number of pairs
    of a type and a vector of flags with a positive semidefinite matrix. For the $\Hsix$
    certificate the two numbers in each column belong to its parts on seven and on eight vertices
    (\cref{app:h6}).}
  \label{tab:certs}
  \small
  \begin{tabularx}{\textwidth}{@{}Ylllll@{}}
    \toprule
    certificate & statement & theory, points & basis & rows & squares\\
    \midrule
    first starting certificate & \cref{prop:cert-one} & $\TK$, $7$ & $8{,}157$ & $37$ & $22$\\
    second starting certificate & \cref{prop:cert-two} & $\TK$, $7$ & $8{,}157$ & $85$ & $22$\\
    $\Hsix$ certificate & \cref{thm:h6cert} & $\TK$, $8$ & $8{,}157+7{,}068{,}428$ & $86+890$
      & $22+18$\\
    vertex certificate & \cref{thm:vertex-cert} & $\Tlinkm$, $5$ & $3{,}434$ & $3{,}787$ & $59$\\
    contraction certificate & \cref{thm:contraction} & $\Tlink$, $5$ & $4{,}069$
      & $3{,}848$ & $61$\\
    \bottomrule
  \end{tabularx}
\end{table}

Two conventions are common to all certificates. First, a positive semidefinite matrix is never
given by its entries alone. It is given in a form that shows that it is positive semidefinite: as a
sum of terms $\gamma\,vv^{\mathsf T}$ with $\gamma\ge0$, or as $BZB^{\mathsf T}$ with a matrix $Z$
whose positive semidefiniteness is verified by an elimination in integer arithmetic
(\cref{app:link-certs}). Second, all numbers are rational numbers with explicit numerators and
denominators, and no floating point number enters a check. Decimal values in this paper are rounded
values of these rational numbers, rounded in the direction that is safe for the statement in which
they occur.

Apart from the certificates, two kinds of finite computations enter the proof. The first are
enumerations: the elements of $\cF^0_7$ (\cref{app:start}), a list of elements of $\cF^0_8$
(\cref{app:h6}), and the pictures and the models with at most four points (\cref{app:pictures}).
The second are comparisons of explicit rational numbers: the rounded values of $\Uh$, $\Uone$ and
$\Uprem$ in \cref{sec:start}, \cref{lem:F-values}, the numerical steps in the proofs of
\cref{thm:box,cor:box,lem:choice,prop:b0,lem:cap,prop:b1}, the constant $\zeta$ of
\cref{sec:counting}, the numerical steps in the proof of \cref{cor:Vm}, and $6\cslope<1$ in
\cref{sec:contraction}. The comparisons can be checked by hand; a script that repeats all of them
in exact arithmetic will be released with the data (\cref{app:availability}).

\section{The two starting certificates}\label{app:start}

\subsection*{Data}
A starting certificate (\cref{def:start-cert}) is stored as follows.
\begin{itemize}
  \item The $24$ numbers $\beta_{\tau,F}$ with the pairs $(\tau,F)$ and, for the second
    certificate, the $48$ numbers $\delta^\pm_f$, as integers divided by
    $2^{40}$. A pair $(\tau,F)$ is stored as the integer $64\,a+b$, where the four bits of $a$ say
    which of the four triples of $[4]$ are edges of $\tau$ and the six bits of $b$ say which pairs
    $\{i,j\}\subseteq[4]$ form an edge with the unlabeled vertex of $F$.
  \item For each of the $13$ pairs $(f,f')\in\mathcal K$, where $f'$ is the first rooting of the
    graph, an integer $m_{f,f'}$ such that $\mu_{f,f'}=-105\,m_{f,f'}/2^{40}$. The sign and the
    factor $105$ come from the form in which $K_{f,f'}$ is used in the check: the integer vector
    $105\,K_{f,f'}$ is multiplied by $m_{f,f'}/2^{40}$ and subtracted.
  \item For the squares, a list of terms $(b,\gamma,v)$: an index $b\in\mathcal B$ of a pair
    $(\sigma,\ell)$ of \cref{tab:blocks}, an integer $\gamma\ge0$ and an integer vector $v$ of
    length $d_b$. The matrix of the pair $b$ is
    $Q_b=\sum\gamma\,2^{-40}\,(2^{-29}v)(2^{-29}v)^{\mathsf T}$, the sum over the terms with index
    $b$. The first certificate has $3{,}687$ terms and the second has $4{,}910$.
  \item The elements of $\cF^0_7$ are stored as $8{,}157$ integers, each the set of the edges of a
    $3$-graph on $\{0,\dots,6\}$ as a mask of $35$ bits.
\end{itemize}

\subsection*{The list of the elements of \texorpdfstring{$\cF^0_7$}{F07}}
All checks on seven vertices use the same stored list. That it contains every $\Km$-free
$3$-graph on seven vertices exactly once up to isomorphism was verified as follows. Every element
of the list is $\Km$-free, and the canonical forms of the elements, the smallest mask among the
$5040$ images under the permutations of the vertices, are pairwise different. An independent
enumeration finds the $106$ elements of $\cF^0_6$ by a search through all $2^{20}$ masks, extends
each of them by a seventh vertex in all ways that keep the $3$-graph $\Km$-free, and reduces the
$128{,}744$ extensions to canonical form. It finds $8{,}157$ canonical forms, and they are those of
the stored list. Every $\Km$-free $3$-graph on seven vertices arises as such an extension, so the
list is complete. Its elements represent $35{,}333{,}735$ $\Km$-free $3$-graphs on a fixed set of
seven vertices.

\subsection*{The property that is checked}
For every $g\in\cF^0_7$ the numbers $a_g$ and $b_g$ of \eqref{eq:affine} are computed as rational
numbers with a common denominator. The coefficient of $g$ in each term of \eqref{eq:start-cert} is
a count in the $3$-graph $g$:
\begin{itemize}
  \item for $\rho$, the number of edges of $g$ divided by $35$;
  \item for $\dbr{\pi'\,F^3-E_F}_\tau$, a sum over the $840$ injections
    $\theta\colon[4]\to V(g)$, divided by $840$: an injection that induces $\tau$ and for which
    each of the three other vertices induces $F$ contributes $\pi'$, and $1$ is subtracted if
    moreover the three other vertices form an edge;
  \item for $D^\pm_f$ and $K_{f,f'}$, sums over the $105$ choices of a vertex $x$ and a pair
    $\{y,z\}$ of other vertices, divided by $105$, according to the flag that $x$ induces with the
    four remaining vertices and to whether $xyz$ is an edge;
  \item for a square $\dbr{x_b^{\mathsf T}Q_bx_b}_\sigma$ with $b=(\sigma,\ell)$ and a type
    $\sigma$ of size $s$, the sum over all injections $\theta\colon[s]\to V(g)$ and all ordered
    pairs $(A,B)$ of disjoint sets of $\ell-s$ vertices outside the image of $\theta$ of the
    entry of $Q_b$ at the two flags induced on $\operatorname{im}\theta\cup A$ and
    $\operatorname{im}\theta\cup B$, where a configuration in which $\theta$ is not an embedding
    of $\sigma$ contributes $0$; the sum is divided by the number
    $\frac{7!}{(7-s)!}\binom{7-s}{\ell-s}\binom{7-\ell}{\ell-s}$ of the configurations.
\end{itemize}
These are the coefficients of the expansions on seven vertices by the definitions of the product
and of the averaging operator (\cref{lem:finite}\ref{it:avg}). The checks then verify, in integer
arithmetic, that all $\beta$, $\delta$ and $\gamma$ are nonnegative and that the inequalities of
\cref{prop:cert-one,prop:cert-two} hold for all $8{,}157$ elements $g$.

\subsection*{How it was checked}
Two programs evaluate $\max_g\lambda_g(\pi')$ at the rational number $\pi'$ with which the
certificate was computed. The first uses tables of the products of flags of the $22$ pairs,
expanded on seven vertices, and tables for the rows $K_{f,f'}$; these tables were recomputed
independently. The second uses no tables and evaluates the squares by the sum over the
configurations $(\theta,A,B)$ above. The two programs agree: for the first certificate, computed
with $\pi'=179303/625000$, the maximum is $\Uh$, and for the second, computed with
$\pi'=714373/2500000$, the maximum is $\Uone$. In both cases $\pi'$ is larger than the maximum.
Since $b_g\ge0$, these two results already give $a_g+b_g\,\Uh\le\Uh$ for the first certificate and
$a_g+b_g\,\Uone\le\Uone$ for the second. The other two statements of
\cref{prop:cert-one,prop:cert-two}, namely $b_g<1$ for the first certificate and the strict
inequality at $\Uh$ for the second, need the numbers $a_g$ and $b_g$ separately. A third program
computes them, with the counting code of the first, and checks all inequalities of the two
propositions. It finds:
\begin{itemize}
  \item for the first certificate, $0\le b_g<0.2948$ for all $g$, and
    $\max_ga_g/(1-b_g)=\Uh$ as an equality of rational numbers; this maximum is attained at an
    element $g$ with $b_g=0$, which is why it agrees with the maximum found by the first two
    programs;
  \item for the second certificate, $b_g>0$ for all $g$, and $b_g>1$ for exactly $21$ elements
    $g$, with $\max_gb_g<1.4999$; $a_g+b_g\,\Uone\le\Uone$ for all $g$; and
    $\max_g\,(a_g+b_g\,\Uh)<\Uh-2.2\cdot10^{-5}$.
\end{itemize}

\section{The \texorpdfstring{$\Hsix$}{H6} certificate}\label{app:h6}

The certificate of \cref{thm:h6cert} was computed with $\Uprem=\Upremexact$ and $\RH=\RHexact$. The
number $\vartheta$ of the theorem is
\[
  \vartheta=-\frac{98755447984866858896793602714081261053709910482327052919}
  {7039901390852676943083656655971732812248582842530922496000000000},
\]
which is $-1.40279\ldots\cdot10^{-8}$.

\subsection*{Two parts}
The element $X$ of the proof of \cref{thm:h6cert} is a sum $X=X_7+X_8$. Here $X_7$ consists of the
terms that live on at most seven vertices: $\frac{25}{64}\cdot12\,\dbr{\eta_1}_{\Hsix}-\RH\,\Hsix$,
the term $\nu\,(\rho-\frac27)$, the rows $K_{f,f'}$, $H_{\tau,F}(\Uprem)$, $D^-_f$, $D^+_f(\Uprem)$
with their multipliers ($1+13+24+48=86$ rows), and the $22$ squares of \cref{tab:blocks}. The
element $X_8$ consists of the terms that need eight vertices: $12\,\dbr{\eta_2}_{\Hsix}$, the $18$
squares $\dbr{{x'_\sigma}^{\mathsf T}Q'_\sigma x'_\sigma}_\sigma$, and the degree rows on eight
vertices with their multipliers. There are $890$ such rows: $36$ rows
$\dbr{\delta_i-\frac27}_\sigma$ for types $\sigma$ of size six, and $427$ rows of each of the two
kinds $\dbr{f\,(\delta_i-\frac27)}_\sigma$ and $\dbr{f\,(\Uprem-\delta_i)}_\sigma$ for the three
types of size four. The check uses a vector $r=(r_g)_{g\in\cF^0_7}$ of rational numbers with
denominator $2^{252}$, which is defined below, and consists of two parts.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item\label{it:h6-seven} \emph{Seven vertices.} Let $X_7=\sum_{g\in\cF^0_7}v_g\,g$. Then
    $v_g+r_g\le\vartheta$ for all $8{,}157$ elements $g$ of $\cF^0_7$.
  \item\label{it:h6-eight} \emph{Eight vertices.} Let $X_8=\sum_{J\in\cF^0_8}w_J\,J$. Then
    $w_J\le\sum_{g\in\cF^0_7}r_g\,p(g;J)$ for every $J\in\cF^0_8$.
\end{enumerate}
Since $g=\sum_Jp(g;J)\,J$ in $\cA^0$, the coefficient of $J$ in $X$ is
$c_J=\sum_gv_g\,p(g;J)+w_J\le\sum_g(v_g+r_g)\,p(g;J)\le\vartheta$, because $p(g;J)\ge0$ and
$\sum_gp(g;J)=1$. This is the property used in the proof of \cref{thm:h6cert}.

\subsection*{The list \texorpdfstring{$\mathcal J$}{J}}
The set $\cF^0_8$ is not enumerated, and the number of its elements is not used. Call the flags of
the $18$ lists $x'_\sigma$ the \emph{listed} flags; each list is invariant under the automorphisms
of its type. The check works with a list $\mathcal J$ of $7{,}068{,}428$ elements of $\cF^0_8$ that
has two properties.
\begin{enumerate}[label=\textup{(J\arabic*)}]
  \item\label{it:J-pairs} If $F$ and $F'$ are listed flags of the same type $\sigma$, then every
    element of $\cF^0_8$ with a nonzero coefficient in $\dbr{F\,F'}_\sigma$ belongs to
    $\mathcal J$.
  \item\label{it:J-eta} Every element of $\cF^0_8$ with a nonzero coefficient in
    $\dbr{\eta_2}_{\Hsix}$ belongs to $\mathcal J$.
\end{enumerate}
The $3$-graphs of \ref{it:J-pairs} arise from $F$ and $F'$ by a choice of the triples that contain
unlabeled vertices of both flags. There are $20$ such triples for a type of size four and $6$ for
a type of size six. For the three types of size four, a program goes through all pairs of listed
flags, up to the automorphisms of the type, and through all choices that give a $\Km$-free
$3$-graph, and reduces the results to canonical form. It finds that these $3$-graphs, together
with the part of the list that belongs to the types of size six, are exactly the elements of
$\mathcal J$. For the fifteen types of size six, a second program verifies that every choice that
gives a $\Km$-free $3$-graph, for every pair of listed flags, occurs in that part of the list.

For \ref{it:J-eta}, the definition of a marked flag shows that a $3$-graph in $\cF^0_8$ has a
nonzero coefficient in $\dbr{\eta_2}_{\Hsix}$ exactly if it has a reference copy $Z$ with respect to
which the two other vertices fit two different indices and form a dirty pair. Such a $3$-graph is
determined by the two indices and by the set of the indices $l$ for which the two vertices form an
edge with $z_l$. Of these $30\cdot64$ configurations, $180$ are $\Km$-free with a dirty pair. They
give four $3$-graphs up to isomorphism, with $20$, $21$, $21$ and $22$ edges. In each of the four,
the coefficient of $12\,\dbr{\eta_2}_{\Hsix}$ is $\frac1{28}$, and all four belong to $\mathcal J$.

\subsection*{The rows of the check}
The check does not expand the degree rows on eight vertices themselves. It works with $9{,}302$
elements of $\cA^0$, the \emph{rows of the check}, each with a multiplier $\lambda_T\ge0$. Every row
of the check has the form
\[
  T=\sum_{g\in\cF^0_7}a_{T,g}\,g-\sum_{J\in\mathcal J}b_{T,J}\,J
\]
with rational numbers $a_{T,g}$ and $b_{T,J}$. The two sums are its \emph{seven-vertex part} and
its \emph{eight-vertex part}. For one of the $18$ types $\sigma$ let $y_\sigma$ be the sum of the
listed flags of $\sigma$. The rows of the check are the following.
\begin{itemize}
  \item \emph{Degree rows for a type $\sigma$ of size four} ($427+427$ rows). For a listed flag
    $f$ and a label $i$,
    \[
      \tfrac57\,\dbr f_\sigma-\sum_{f'}\dbr{f\,f'}_\sigma
      \qquad\text{and}\qquad
      \Uprem\,\dbr f_\sigma-\sum_{f''}\dbr{f\,f''}_\sigma ,
    \]
    where $f'$ ranges over the listed flags in which the label $i$ and the two unlabeled vertices
    do not form an edge, and $f''$ over the listed flags in which they do. Here $\delta_i$ is the
    sum of all $\sigma$-flags with six vertices in which they form an edge, and $1_\sigma-\delta_i$
    is the sum of the others. So the two rows are $\dbr{f\,(\delta_i-\frac27)}_\sigma$ and
    $\dbr{f\,(\Uprem-\delta_i)}_\sigma$, each plus a sum of elements $\dbr{f\,f'}_\sigma$ over
    flags $f'$ that are not listed.
  \item \emph{Degree rows for a type $\sigma$ of size six} ($36$ rows). For a label $i$, the
    element $\frac57\,\dbr{1_\sigma}_\sigma-\dbr{z}_\sigma$, where $z$ is the sum of the
    $\sigma$-flags with eight vertices in which the label $i$ and the two unlabeled vertices do not
    form an edge and each unlabeled vertex induces a listed flag. This is
    $\dbr{\delta_i-\frac27}_\sigma$ plus the sum of the elements $\dbr F_\sigma$ over the other
    $\sigma$-flags $F$ with eight vertices without that edge.
  \item \emph{Auxiliary rows} ($8{,}151+243+18$ rows). For an element $g$ of $\cF^0_7$ that is
    obtained from an element of $\mathcal J$ by deleting a vertex, the
    element $g-\sum_{J\in\mathcal J}p(g;J)\,J=\sum_{J\notin\mathcal J}p(g;J)\,J$. For a type
    $\sigma$ and the sum $f$ of the listed flags in an orbit of the automorphisms of $\sigma$, the
    element $\dbr{f\,(1_\sigma-y_\sigma)}_\sigma$. For a type $\sigma$, the element
    $\dbr{(1_\sigma-y_\sigma)^2}_\sigma$. Here $1_\sigma-y_\sigma$ is the sum of the flags that are
    not listed.
\end{itemize}
In every case the terms with a product of two flags form the eight-vertex part; by
\ref{it:J-pairs} all their nonzero coefficients belong to elements of $\mathcal J$. The vector $r$
is the sum of the seven-vertex parts with the multipliers,
\[
  r_g:=\sum_T\lambda_T\,a_{T,g}\qquad(g\in\cF^0_7).
\]
Let $z_J$ and $s_J$ be the coefficients of $J$ in $12\,\dbr{\eta_2}_{\Hsix}$ and in the sum of the
$18$ squares. The property that is checked on eight vertices is
\begin{equation}\label{eq:h6-check}
  z_J+s_J\le\sum_T\lambda_T\,b_{T,J}\qquad\text{for every }J\in\mathcal J .
\end{equation}

\emph{\eqref{eq:h6-check} implies \ref{it:h6-eight}.} An auxiliary row is a combination of
elements of $\cF^0_8$ with nonnegative coefficients, and so is the difference between a degree row
of the check and the corresponding degree row on eight vertices. Hence
$X_8=12\,\dbr{\eta_2}_{\Hsix}+(\text{squares})+\sum_T\lambda_TT-N$, where $N$ is a combination of
elements of $\cF^0_8$ with nonnegative coefficients. Taking the coefficient of $J\in\cF^0_8$ we get
\[
  w_J\le z_J+s_J+\sum_gr_g\,p(g;J)-\sum_T\lambda_T\,b_{T,J},
\]
where $b_{T,J}:=0$ for $J\notin\mathcal J$. For $J\in\mathcal J$ this and \eqref{eq:h6-check} give
\ref{it:h6-eight}. For $J\notin\mathcal J$ we have $z_J=0$ by \ref{it:J-eta} and $s_J=0$ by
\ref{it:J-pairs}, which gives \ref{it:h6-eight} again.

\subsection*{Data}
The seven-vertex part is stored like a starting certificate (\cref{app:start}), with the exponents
$86$ and $48$ in the place of $40$ and $29$, together with
$\nu$. The eight-vertex part consists of the $18$ types with their lists of flags, the matrices
$Q'_\sigma$ in the form $\sum\gamma\,vv^{\mathsf T}$ with integers $\gamma\ge0$ and integer vectors
$v$, the multipliers of the rows of the check, and the list $\mathcal J$, in which a $3$-graph is
stored as a mask of $56$ bits. The multipliers are stored as integers. A weight $\gamma$ and a
multiplier are divided by $2^{140}$ and a vector $v$ by $2^{56}$, so that the common denominator is
$2^{252}$. These integers refer to tables of integer counts and not to densities. For example, the
auxiliary row of $g\in\cF^0_7$ is used in the form $8\,g-\sum_{J\in\mathcal J}8\,p(g;J)\,J$, so
that its multiplier $\lambda_T$ is $8$ times the stored integer divided by $2^{140}$.

\subsection*{How it was checked}
Part \ref{it:h6-seven} was checked by two programs that correspond to the two programs of
\cref{app:start}; the coefficient of $g$ in $12\,\dbr{\eta_1}_{\Hsix}$ and in $\Hsix$ is obtained
by a count over the seven sets of six vertices of $g$. They give the same $8{,}157$ values
$v_g+r_g$ and the same maximum $\vartheta$.

Part \ref{it:h6-eight} was checked by one program, which verifies \eqref{eq:h6-check}. It
verifies that the multipliers are nonnegative, recounts the seven-vertex parts of all rows from
the $8{,}157$ elements of $\cF^0_7$, and computes the vector $r$; this is the vector used in part
\ref{it:h6-seven}. It computes the numbers $p(g;J)$ for $J\in\mathcal J$ by deleting each of the
eight vertices of $J$. For every $J\in\mathcal J$ it recounts the eight-vertex parts and the
squares from the definitions: for the types of size four by a count over the $1{,}680$ sequences
of four vertices of $J$ and the six ways to split the other four vertices into a first and a
second pair, and for the types of size six by a count over the sets of six vertices of $J$. The
difference of the two sides of \eqref{eq:h6-check} is positive for every $J\in\mathcal J$; its
smallest value is about $6.78\cdot10^{-11}$, and about $4.96\cdot10^{-7}$ on the four $3$-graphs
with $z_J\ne0$. The formalization checks part \ref{it:h6-eight} in another way, without the list
$\mathcal J$ (\cref{app:availability}).

\section{Pictures}\label{app:pictures}

A model of $\Tlink$ with $k$ points is stored as a triangle-free graph on $\{0,\dots,k-1\}$, a
color in $\{0,\dots,5\}$ for every point, and a set of triples of points of color $0$ for $E_0$
that satisfies the axioms. The group that acts is the product of the symmetric group on the points
and of $\Dfive$ on the colors $1,\dots,5$, and a picture is stored by a canonical representative of
its orbit. The numbers used in this paper are
\[
  |\Omega|=4{,}069,\qquad|\Omega^-|=3{,}434,\qquad
  |\mathcal M_2|=10,\qquad|\mathcal M_3|=46,\qquad|\mathcal M_4|=355 .
\]
They were obtained by enumerating all graphs, all colorings and all sets of triples and reducing
each to its canonical form, by two programs. For $\Omega^-$ the number is confirmed by the lemma of
Burnside: there are $388$ triangle-free graphs on five labeled points, the group has order
$120\cdot10$, and the mean number of fixed pairs of a graph and a coloring is $3{,}434$. The same
enumeration, applied to the pairs of a model of $\Tlinkm$ with four points and a color, gives the
$1{,}822$ orbits $[F,j]$ of \cref{sec:vertex-products}.

\section{The certificates in the link algebras}\label{app:link-certs}

The vertex certificate and the contraction certificate are identities on five points, in
$\cA^0[\Tlinkm]$ and in $\cA^0[\Tlink]$. They are stored and checked in the same way.

\subsection*{Data}
\begin{itemize}
  \item The list of the pictures, each by a canonical model.
  \item The rows. A row is stored by the structures that define it: the name of an element of
    \cref{tab:elements} or of \cref{sec:vertex,sec:contraction}, a model $\varrho$ of $\mathcal M_2$ or
    $\mathcal M_3$ for a weighted row, a pair $(F,j)$ for a cell row, a type and a list of flags
    for a heredity row, and a $3$-graph $U$ with two of its vertices $u,u'$ for a row
    $\mathrm X_{U,u,u'}$. Each row has a rational multiplier.
  \item The squares. For each of them a type, a list of flags, and the matrix in one of the two
    forms described in \cref{app:certs}: a sum of terms $w\,yy^{\mathsf T}$ with integers $w\ge0$
    and integer vectors $y$, divided by a power of two (vertex certificate), or a product
    $B_sZ_sB_s^{\mathsf T}$ (contraction certificate).
\end{itemize}

\subsection*{The property that is checked}
For every picture $\omega$ the mean $\bar c_\omega$ over the models of $\omega$ of the
coefficients of the left side is computed as a rational number. The coefficient of a model $J$
with five points in an element $r$ that lives on $k$ points is the density $p(r;J)$, a count over
the sets of $k$ points of $J$; for a product of two elements it is a count over the ordered pairs
of disjoint sets of points, and for a term $\dbr\cdot_\sigma$ a count over the injections of the
labels of $\sigma$ into the points of $J$, as in \cref{app:start}. The checks verify that the
multipliers are nonnegative where this is required, the positive semidefiniteness of the
matrices, and the inequalities for the means. All multipliers of the vertex certificate are
required to be nonnegative. In the contraction certificate this holds for the multipliers of the
first two groups of \cref{tab:rows}; the multipliers of the third group, whose rows vanish in the
mean, may have either sign. The inequalities are
\begin{itemize}
  \item for the vertex certificate, $\bar c_\omega\le\beta_{\mathrm V}$ for all $\omega\in\Omega^-$;
    the maximum is equal to $\beta_{\mathrm V}$;
  \item for the contraction certificate, where $\bar c_\omega(t)=\bar a_\omega+\bar s_\omega\,t$:
    $\bar a_\omega\le0$ and $\bar s_\omega\le\cslope$ for all $\omega\in\Omega$. The maximum of
    $\bar a_\omega$ is $0$, and $\max_{\omega\in\Omega}\bar s_\omega=N_s/D_s$ with
    \begin{align*}
      N_s&=244047285833657799928967390978658711356923553209\\[-2pt]
         &\phantom{{}={}}39336064845189663571473217559236448210506201,\\
      D_s&=1529174321593799381796184137511513158826378906921\\[-2pt]
         &\phantom{{}={}}23307870959723280581861705745275289600000000.
    \end{align*}
\end{itemize}

\subsection*{How it was checked}
Each of the two certificates was checked by two programs. The first is the program that produced
the rational certificate from the numerical solution; it uses tables of products of flags on five
points. The second was written independently of the first and uses no tables: it enumerates the
pictures, compares its list with the stored one, and evaluates every row and every square from
the definitions in this paper by the counts described above.

For the contraction certificate the positive semidefiniteness of the matrices $Z_s$, of order
between $10$ and $134$, is verified as follows. The matrix is multiplied by a common denominator of
its entries, which gives a symmetric integer matrix $A$. As long as $A$ has a nonzero diagonal
entry, one such entry $A_{pp}$ is chosen. If $A_{pp}<0$, the matrix is not positive semidefinite.
If $A_{pp}>0$, the row and the column $p$ are removed and every other entry $A_{ij}$ is replaced by
$A_{pp}A_{ij}-A_{ip}A_{pj}$, divided by the entry chosen in the previous step; this division is
exact. The new matrix is a positive multiple of the Schur complement of $A_{pp}$ in $A$, so it is
positive semidefinite if and only if $A$ is. When no nonzero diagonal entry is left, the matrix is
positive semidefinite if and only if it is zero, because a positive semidefinite matrix with a zero
diagonal entry has a zero row there. For every matrix $Z_s$ all chosen entries are positive, and
the procedure ends with a zero matrix or with no row left.

\section{Availability}\label{app:availability}

At present the formalization is public. The data and the programs described in
\cref{app:start,app:h6,app:pictures,app:link-certs} are not public yet.

\subsection*{The data and the checking programs}
The certificates in the formats described above, the programs that check them and the recorded
outputs of the checks will be released together, with the version of this paper that the authors
have reviewed. The reason is the size of the data: the eight-vertex part of the check of the
$\Hsix$ certificate needs the list $\mathcal J$ of \cref{app:h6}, which is stored together with
tables of counts for its $3$-graphs in a file of about $15$ gigabytes; the check reads the list
from it and recounts the tables. All other checks use files of at most a few tens of megabytes
and take minutes on a personal computer. The release will contain, for each certificate of
\cref{tab:certs},
\begin{itemize}
  \item the data in the form described above, with a hash of every file;
  \item the programs that check it, and the recorded output of each check;
  \item a description of how to repeat the check, with the time and memory it needs.
\end{itemize}
It will also contain the script for the comparisons of rational numbers and the programs for the
enumerations mentioned in \cref{app:certs}. Until then a reader cannot repeat the checks of
\cref{app:start,app:h6,app:link-certs} in the form described there. What a reader can repeat is
the formalization, which checks all five certificates again and contains their data in the form
in which Lean reads them.

\subsection*{The formalization}
The Lean formalization is in a public repository:
\begin{center}
  \leanurl
\end{center}
It uses Lean~4 \cite{Lean4} (version 4.27.0) and Mathlib \cite{mathlib} (commit
\texttt{a3a10db}). The final theorem is
\begin{center}
  \small\texttt{theorem K4Minus.NS.k4mTuranDensity\_eq\_two\_sevenths\_ns : k4mTuranDensity = 2 / 7}
\end{center}
in the file \texttt{K4Minus/NS/Final.lean}. A $3$-graph on $n$ vertices is a set of
$3$-element subsets of $\{0,\dots,n-1\}$, $\ex(n)$ is the largest number of edges of such a
$3$-graph in which no four vertices span three or more edges, and \texttt{k4mTuranDensity} is the
limit of $\ex(n)/\binom n3$; that this limit exists is also proved. The command
\texttt{\#print axioms} lists the axioms \texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}, \texttt{Lean.ofReduceBool} and \texttt{Lean.trustCompiler}, and no
\texttt{sorryAx}. The last two come from \texttt{native\_decide}: each certificate check is a
function that returns a Boolean value, it is evaluated by compiled code, and a theorem proved in
the logic of Lean shows that the value \texttt{true} implies the inequality used in the proof. The
trusted base is therefore the kernel of Lean, the Lean compiler, and the compiled check functions.

The formalization contains the lower bound (\cref{prop:lower}), the starting bound
(\cref{thm:start}, with the two starting certificates), the $\Hsix$ certificate
(\cref{thm:h6cert}), the good partitions and the box (\cref{thm:good,thm:box,cor:box}), the vertex
certificate (\cref{thm:vertex-cert,cor:Vm}), and the contraction certificate together with the
conclusion (\cref{thm:contraction,thm:lower,thm:upper}). It checks the certificates of
\cref{tab:certs} with the same constants $\Uprem$, $\RH$, $\bgood$, the same box and the same
slope $\cslope$. Some intermediate statements have another form: the vertex certificate is
stored with its multipliers and weights scaled by $16965/16988$, the $\Hsix$ certificate is checked
in a normalization of its own, and the numerical steps of \cref{sec:good} are proved with other
intermediate rational numbers. The eight-vertex part of the $\Hsix$ certificate is checked in Lean
without the list $\mathcal J$: the check goes through all extensions of the $8{,}157$ elements of
$\cF^0_7$ by an eighth vertex and evaluates the certificate on each of them. This is a second check
of part \ref{it:h6-eight}, independent of the program of \cref{app:h6}.

A full build of the formalization took $84$ minutes on a computer with $20$ cores; the build
steps took about $11$ hours in total, and the longest single step is the check of the
eight-vertex part of the $\Hsix$ certificate, about $33$ minutes.

\end{document}